\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs,longtable,array}
\usepackage[margin=1.12in]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Topology of amplituhedra},pdfauthor={Hernandez Juan}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\title{Topology of amplituhedra}
\author{Hernandez Juan}
\date{November 27, 2026}
\begin{document}
\begin{abstract}
We prove that every amplituhedron with $m=2$ is a closed ball, that its
source fibers are closed balls, and that its open face strata are open
balls. We also prove the closed-ball theorem when $m$ is even and
$n-k-m=3$. For $m=4$, intersections with projective linear spaces contained in
the target Grassmannian are convex polytopes, and the boundary is homotopy
equivalent to a sphere. The closed images for $m=3,4$ are contractible.
We obtain local linear Pl\"ucker estimates and uniform Lipschitz lifting
and center estimates over each fixed nonnegative lower plane.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let $\Gr(k,n)$ be the real Grassmannian of $k$-dimensional subspaces of
$\R^n$. Its totally nonnegative part $\Gr_{\geq0}(k,n)$ consists of the
planes whose ordered Pl\"ucker coordinates have a common nonnegative
orientation; $\Gr_{>0}(k,n)$ is defined by strict positivity. For
$k,m\geq1$ and $n\geq k+m$, a positive external matrix is a real
$n\times(k+m)$ matrix $Z$ with all ordered maximal minors positive.
Writing $C$ for a row frame of a source plane, set
\[
 \pi_Z(C)=\row(CZ),\qquad
 \A_{n,k,m}(Z)=\pi_Z\bigl(\Gr_{\geq0}(k,n)\bigr)
              \subset\Gr(k,k+m).
\]
The rank of $CZ$ is $k$ for every nonnegative source
(Lemma~\ref{lem:positive-projection}). The image is therefore compact.
We call $q=n-k-m=\dim\ker Z^{\mathsf T}$ the corank of the external
data. Interior and boundary are taken in the target real
Grassmannian.

Arkani-Hamed and Trnka introduced the amplituhedron in their study of
scattering amplitudes in planar supersymmetric Yang--Mills theory
\cite{AT14}. The construction includes cyclic polytopes when $k=1$
and the totally nonnegative Grassmannian when $n=k+m$. Lam placed
these images in the broader setting of Grassmann polytopes, obtained
by projecting closed positroid cells \cite{Lam16}. The closed-ball
conjecture asks whether $\A_{n,k,m}(Z)$ is homeomorphic to a closed
$km$-ball for every positive $Z$.

The topology of the source provides an earlier model for this question.
Postnikov described its positroid cells by planar networks and gave
positive coordinates on each cell \cite{Post06}. Rietsch and Williams
proved that closures of cells in totally nonnegative flag varieties
are contractible and that their boundaries have the homotopy type of
spheres \cite{RW10}. Galashin, Karp, and Lam proved that the totally
nonnegative Grassmannian is a closed ball \cite{GKL22}. Their
regularity theorem subsequently established the regular CW structure
for totally nonnegative flag varieties; in particular, every closed
positroid cell is a ball \cite{GKLReg22}. These results describe the
source cells and their attaching maps. The amplituhedron projection
identifies source points, so its topology also involves the geometry
of the projection fibers.

Several families of amplituhedra admit explicit topological models.
Karp and Williams identified the $m=1$ amplituhedron with the bounded
complex of a cyclic hyperplane arrangement and deduced the closed-ball
property \cite[Theorem 6.16 and Corollary 6.18]{KW19}.
Blagojevi\'c, Galashin, Pali\'c, and Ziegler proved contractibility of
corank-one Grassmann polytopes and of the fibers of the projection
restricted to closed positroid cells. They also proved the
closed-ball theorem for positive external data of corank one and
even $m$ \cite[Theorems 1.3, 1.7, and 1.8]{BGPZ19}.

A second approach uses flows that strictly improve positivity.
Galashin, Karp, and Lam constructed such a flow for the cyclically
symmetric amplituhedron with even $m$ \cite[Theorem 1.2]{GKL22}.
Positive pairing places the whole compact image in one bounded
Grassmannian chart, where the induced flow is a contraction. Bloch
and Karp developed this method through gradient flows on adjoint
orbits. They proved the closed-ball theorem for twisted Vandermonde
data and, in particular, for every positive external matrix with
$q\leq2$ \cite[Theorem 1.7]{BK23}. Their Remark~7.19 identifies
corank three as a further possible range for a tridiagonal flow
construction.

For $m=2$, triangulations and sign descriptions give additional
information. Bao and He constructed a triangulation by a
Britto--Cachazo--Feng--Witten (BCFW) recursion \cite{BH19}.
Parisi, Sherman-Bennett, and Williams related the amplituhedron to
the hypersimplex through sign patterns, cluster coordinates, and
tilings \cite{PSBW23}. \L{}ukowski studied its boundaries
recursively, gave a graphical enumeration, and conjectured the
Eulerian structure of the face poset \cite{Luk22}. Lam defined the
face stratification through the embedding
\[
 Y\longmapsto Z(Y^\perp)\in\Gr(2,n)
\]
and the rank-two positroid strata. He determined the nonempty
strata, their closure relations, and their rank-generating function
\cite{Lam24}. Here $Y^\perp$ is the Euclidean orthogonal complement
of the row plane $Y$, regarded as a column subspace. Lam's
Conjecture~24 asks for open-ball strata, closed-ball stratum closures,
a regular CW structure, the closed-ball property of the whole image,
and positive geometry. The same conjecture is numbered 4.7 in the
published article. Koefler, Pavlov, and Sinn proved the
positive-geometry assertion for generic positive external data
\cite[Theorem B]{KPS26}.

For $m=4$, Even-Zohar, Lakrec, and Tessler proved the BCFW
triangulation conjecture. They identified the topological boundary
by physical four-bracket hyperplanes and proved that the interior
is an open $4k$-ball for every positive external matrix
\cite[Corollary 8.8 and Theorem 9.2]{ELT25}. Their continuous source
section over the interior will also be used below. Convexity in
Pl\"ucker space gives another approach: Mazzucchelli and Pratt
proved an extendable-convexity theorem for $k=m=2$ and formulated
the corresponding question in other parameters
\cite[Theorem 6.12 and Question 6.2]{MP25}.

We prove the following results.

\begin{theorem}\label{thm:main-m2}
For every $1\leq k\leq n-2$ and every positive $n\times(k+2)$ matrix $Z$,
$\A_{n,k,2}(Z)$ is homeomorphic to a closed $2k$-ball. Every fiber of
$\pi_Z:\Gr_{\geq0}(k,n)\to\A_{n,k,2}(Z)$ is a closed ball.
Every nonempty open Lam stratum is an open ball of dimension
\[
 2k-2|L|-\sum_j(|B_j|-1),
\]
where $L$ is its twistor loop set and the $B_j$ are its nontrivial
cyclic parallel blocks after the loops are removed. The family over
$\Gr_{>0}(k+2,n)$ is locally topologically trivial, preserving these
strata.
\end{theorem}

For the source fibers, a symmetric cyclic three-term operator
preserves the two-plane $Z(Y^\perp)$. A zero adjacent minor forces a
common nonnegative adjacent line in every source lift. A shear and
a positive quotient remove that line. Repeated deletion reduces the
full fiber to a section with a strict contracting flow. For the
whole image, we prove transversality at every image point: the
conormal support of a rank-two positroid stratum lies in every
source lift, and positive projection is injective on that lift.
Explicit source coordinates and a Whitney calculation then give a
proper stratified family. The isotopy lemma identifies its fibers
with a spectral closed-ball model. A global product over the
positive block-ratio parameters gives the open-stratum assertion.

\begin{theorem}\label{thm:main-corank3}
Suppose $m\geq2$ is even and $n=k+m+3$. For every positive
$n\times(k+m)$ matrix $Z$, the pair
\[
 \bigl(\A_{n,k,m}(Z),\Int\A_{n,k,m}(Z)\bigr)
\]
is homeomorphic to the closed $km$-ball and its interior. The interior
is exactly the image of $\Gr_{>0}(k,n)$.
\end{theorem}

A positive three-plane admits an affine convex-polygon representation.
Three-term barycentric identities give a cyclic tridiagonal operator,
and explicit positive diagonal weights make it symmetric. Its
spectrum consists of $1$, two zeros, and strictly negative
eigenvalues. Alternating duality and reciprocal source/external
rescaling give a positivity-improving operator preserving the
external plane. The induced flow is a strict contraction in one
chart containing the whole image. The construction also gives local
topological triviality as the positive external data vary.

\begin{theorem}\label{thm:main-sections}
Let $Z$ be positive of size $n\times(k+4)$. If a projective linear
space $L$ is contained in $\Gr(k,k+4)$ under the Pl\"ucker embedding,
then every nonempty intersection $L\cap\A_{n,k,4}(Z)$ is a compact
convex polytope in a common positive affine Pl\"ucker chart.
\end{theorem}

On a section meeting the interior, the physical boundary equations
of \cite{ELT25} give the defining halfspaces. An inverse heat flow in
the external data places the original closed image strictly inside a
nearby expanded image. The section polytopes have uniformly bounded
numbers of vertices, and their Hausdorff limit gives the theorem
also for sections contained in the boundary.

If a boundary point and an interior point share a $(k-1)$-plane,
the segment in their common pencil increases every active physical
form strictly. The implicit-function theorem then gives a local
Lipschitz epigraph, so the amplituhedron germ at that boundary point
is bi-Lipschitz equivalent to a half-space (Theorem~\ref{thm:strict-pencil}). Complete pencils
over the open domain with an interior completion form a local
bundle of closed four-balls
(Proposition~\ref{prop:strict-pencil-bundle}).

A compact subset of a manifold is called cellular if it is the
intersection of nested embedded closed balls, each contained in the
interior of its predecessor.

\begin{theorem}\label{thm:main-topology}
For every positive external matrix, the closed amplituhedra with
$m=3$ or $m=4$ are contractible. For $m=4$, the image is cellular in
its ambient real Grassmannian, and
\[
 \partial\A_{n,k,4}(Z)\simeq S^{4k-1}.
\]
\end{theorem}

For $m=4$, strict external expansion
and the open-ball interior supply such neighborhoods. A semialgebraic
neighborhood retraction gives a contraction of the image. A second
retraction and van Kampen's theorem prove simple connectivity of
the boundary; the relative homology sequence then gives the stated
homotopy equivalence. For $m=3$, positive extension of the external
plane gives a projection from an $m=4$ amplituhedron whose fibers
are the polytopes of Theorem~\ref{thm:main-sections}. The cell-like
mapping theorem transfers contractibility.

We also prove a local estimate on the nonnegative Grassmannian.
Normalize its Pl\"ucker coordinates by $\sum_Ip_I=1$.

\begin{theorem}\label{thm:main-estimate}
Let $C_0\in\Gr_{\geq0}(k,n)$, let
$G=\sum_I b_Ip_I$ with $b_I\geq0$, and let $N=\sum_I c_Ip_I$ with
$c_I\in\R$. If $N\geq0$ on the germ of $\{G=0\}$ at $C_0$, then
there are a neighborhood $V$ of $C_0$ in $\Gr_{\geq0}(k,n)$ and
$K<\infty$ such that
\[
 \max\{0,-N(C)\}\leq K G(C)\qquad(C\in V).
\]
If $F$ is a nonnegative linear Pl\"ucker form and
$\{G=0\}\subset\{F=0\}$ locally, then $F\leq KG$ locally.
\end{theorem}

The planar bipartite matching formula of \cite{Post06,PSW09} has
squarefree monomials. Linear programming duality gives a compact
cover by coordinate cube faces on which the parametrizing
polynomials have no common zero. Multiaffine interpolation proves
the estimate on each face, and compactness of the entire fiber
allows it to descend to the Grassmannian. An anchored decomposition
gives the corresponding two-sided bound for smooth functions
vanishing on the full zero germ
(Theorem~\ref{thm:smooth-vanishing-bound}).

Two further constructions concern source lifts. Let $\mathcal R_C$
be the span of the vectors in $\ker C$ supported on at most $k$
coordinates, and put $s=\dim\mathcal R_C$. For even $m$, cyclic
interval support sums give
\[
 \dim(\mathcal R_C\cap\col Z)=\max\{0,s-q\}.
\]
The condition $s\leq q$ consequently gives a strictly positive lift
with the same numerical image; for odd $m$, the bound $s\leq q-1$
is sufficient (Theorem~\ref{thm:automatic-short-transversality}).

For each fixed nonnegative lower plane, ordered simultaneous
extension rays give a Hausdorff--Lipschitz bound for all one-row
extension fibers, with a constant depending only on $Z$
(Theorem~\ref{thm:fixed-lower-lifting}). This uniformity follows
from a positive-projection singular-value bound. Boundary outputs
have unique lifts, and the fiber diameter is bounded by the
distance to the output boundary. Weighted logarithmic centers give
Lipschitz sections on the entire closed output cone
(Theorem~\ref{thm:fixed-lower-center}). The proof uses the classical
weighted least-squares basis formula \cite{BenTalTeboulle90}, whose
Cauchy--Binet derivation is included.

The appendix gives a rational corank-three example with all maximal
minors, the characteristic polynomial, and the entries of the two
additive compounds printed explicitly.

\section{Positive projection and contractive flows}\label{sec:prelim}

\subsection{Conventions and positive projection}

All vector spaces are real and carry their standard Euclidean inner
products. We identify row and column realizations of a subspace by
transpose, denoted $^{\mathsf T}$ or $^T$. Write $E^\perp$ for the
orthogonal complement of $E$, $e_i$ for the standard coordinate
vectors, $e_i^*$ for their dual covectors, and $E_{ij}$ for the matrix
with its only nonzero entry equal to $1$ in position $(i,j)$.
The symbols $I_r$ and $I$ denote identity matrices of the indicated
or ambient size. For a vector $v$, $\supp(v)=\{i:v_i\ne0\}$.
The notation $\Mat_{a\times b}(\R)$ denotes real $a\times b$ matrices.
A matrix is totally nonnegative if all its minors of every size are
nonnegative, and totally positive if all are positive.
Vector norms are Euclidean and norms of linear
maps are induced operator norms. On a matrix space we use the
Frobenius inner product $\langle X,Y\rangle=\tr(X^T Y)$ and its
associated norm when specified. For a nonempty subset $S$,
$\operatorname{dist}(x,S)=\inf_{s\in S}\|x-s\|$.
The open and closed unit balls in $\R^D$ are $B^D$ and
$\overline B^D$; $S^{D-1}=\partial\overline B^D$ for $D\geq1$.

A $k$-plane is represented by a full-rank $k\times n$ row matrix $C$.
For an increasing $k$-subset $I\subset[n]=\{1,\ldots,n\}$, let
$\Delta_I(C)$ be the determinant of its columns indexed by $I$.
For an $n\times k$ column frame $U$, the same notation denotes the
determinant of its rows indexed by $I$. The conditions $C\geq0$
and $C>0$ mean that all these maximal minors are nonnegative and
positive, respectively, after one common orientation choice.
The corresponding spaces are $\Gr_{\geq0}(k,n)$ and
$\Gr_{>0}(k,n)$. At rank zero both spaces are a point and the empty
determinant is $1$. A positive external $n\times d$ matrix has all
increasing $d$-row minors positive. For a row plane $Y$, its
annihilator $\ker Y$ means $Y^\perp$ as a column subspace.
For a row subspace $V$, write $VZ=\{vZ:v\in V\}$ for its image.
Products of explicitly specified matrices are numerical matrix
products; the image of a row frame $C$ is written $\row(CZ)$.

The source positroid of $C\in\Gr_{\geq0}(k,n)$ is its set of bases
\[
 M_C=\{I\subset[n]:|I|=k,\ \Delta_I(C)>0\}.
\]
A positroid is any basis set obtained in this way. Its positive cell
is $\Pi_{M,>0}=\{C\in\Gr_{\geq0}(k,n):M_C=M\}$.
For positroids of the same rank, $M\leq M'$ means inclusion of their
basis sets. The dual matroid has bases $[n]\setminus I$ for $I\in M$.
A loop belongs to no basis, and a coloop belongs to every basis.
The rank of $S\subset[n]$ is $r_M(S)=\max_{I\in M}|I\cap S|$.
A circuit is a minimal set $S$ with $r_M(S)<|S|$.
The closure of $S$ is $\operatorname{cl}_M(S)=\{i:r_M(S\cup\{i\})=r_M(S)\}$,
and a flat is a set equal to its closure. The restriction $M|U$
has rank function $r_{M|U}(S)=r_M(S)$ for $S\subset U$; the
contraction $M/F$ has rank function
$r_{M/F}(S)=r_M(S\cup F)-r_M(F)$ on $[n]\setminus F$.
Components are the equivalence classes generated by pairs in a
common circuit; a matroid is connected if it has one component.
A direct sum on disjoint ground sets has the sum of their rank
functions.

A positive plane admits a complete positive flag
\cite[Lemma 3.4]{BKFlag23}: for $E\in\Gr_{>0}(d,n)$ and $0\leq r\leq d$
there is $W\in\Gr_{>0}(r,n)$ with $W\subset E$, and for $d<n$
there is a positive $(d+1)$-plane containing $E$.
Alternating orthogonal duality is the identity
\begin{equation}\label{eq:alternating-dual}
 E\longmapsto A_nE^\perp,\qquad
 A_n=\diag(1,-1,1,-1,\ldots),
\end{equation}
which sends positive and nonnegative planes to positive and nonnegative
planes of complementary dimension. Indeed, complementary minors of
an orthogonal complement differ by the sign of the permutation
listing $I$ and $I^c$; multiplying the rows indexed by $I$ by their
alternating signs makes this sign independent of $I$. A single
orientation choice removes the remaining common sign.

For a covector $\alpha$, exterior contraction is defined by
\[
 \iota_\alpha(v_1\wedge\cdots\wedge v_d)
 =\sum_{j=1}^d(-1)^{j-1}\alpha(v_j)
   v_1\wedge\cdots\wedge\widehat v_j\wedge\cdots\wedge v_d,
\]
where the hat means that the indicated factor is omitted.
The positive-subflag assertion has the following finite proof. Let $p$ be a positively oriented decomposable $d$-vector for $E$,
with smallest and largest coordinates $p_{\min}>0$ and $p_{\max}$.
For $d\geq2$ put
\[
 \epsilon=\frac{p_{\min}}{2p_{\max}+p_{\min}},\qquad
 \alpha_\epsilon=\sum_{j=1}^n(-\epsilon)^{j-1}e_j^*.
\]
For a $(d-1)$-set $I$, let $j_0$ be its least missing index.
In the $I$-coordinate of $\iota_{\alpha_\epsilon}p$, the term
indexed by $j_0$ is
$\epsilon^{j_0-1}p_{I\cup\{j_0\}}>0$: all $j_0-1$ earlier
indices lie in $I$, so the contraction and coefficient signs cancel.
The absolute sum of the later terms is at most
\[
 p_{\max}\frac{\epsilon^{j_0}}{1-\epsilon}
 =\frac{p_{\min}}2\epsilon^{j_0-1}.
\]
Every coordinate of this contraction is therefore strictly positive.
A nonzero contraction of a decomposable $d$-vector is a decomposable
$(d-1)$-vector for a subspace of $E$: choose a basis of $E$ whose last
$d-1$ vectors are in $\ker\alpha_\epsilon$. This proves one-step
descent, and iteration gives every lower positive rank. Applying
descent to $A_nE^\perp$ and then alternating duality gives a positive
one-step extension of $E$. Descent from rank one ends at the zero
plane; under duality this is the extension from rank $n-1$ to
$\R^n$. Thus the flag facts used below include the endpoint cases.

\begin{lemma}\label{lem:positive-projection}
Let $Z$ be positive of size $n\times d$. For every
$C\in\Gr_{\geq0}(k,n)$ with $k\leq d$, the matrix $CZ$ has rank $k$.
The induced map is continuous on the whole nonnegative Grassmannian,
and is a smooth submersion on the open ambient locus where $CZ$ has
rank $k$. Its positive-source image is open in $\Gr(k,d)$.
\end{lemma}
\begin{proof}
Choose a positive $k$-plane in $\col Z$ and a positive frame $U=ZT$
for it, with $T$ of size $d\times k$. Cauchy--Binet gives
\begin{equation}\label{eq:positive-pairing}
 \det(CU)=\sum_{|I|=k}\Delta_I(C)\Delta_I(U)>0.
\end{equation}
Every summand is nonnegative, and at least one source minor is
nonzero. Hence $CZ$ has rank $k$. Continuity follows from the
Grassmannian construction on this transverse locus.

For a surjective linear map $a:\R^n\to\R^d$, the derivative of its
Grassmannian map at a plane $V$ on which it is injective is
\[
 \Hom(V,\R^n/V)\longrightarrow
 \Hom(aV,\R^d/aV).
\]
It is induced by the isomorphism $a|_V$ and the surjection on quotient
spaces, and is therefore surjective. The positive Grassmannian is
open in the real Grassmannian, so its image under this submersion is
open.
\end{proof}

In the setting of the lemma, all target points lie in the affine
Pl\"ucker chart
\begin{equation}\label{eq:positive-chart}
 \ell(Y)=\det(YT)>0.
\end{equation}
Normalizing a target Pl\"ucker vector by $\ell=1$ makes the closed
image compact in this chart. This follows either from continuity on
the compact source or directly from \eqref{eq:positive-pairing},
after normalizing the source minors to have sum one.

The coherent cyclic shift of a $k$-plane moves the last coordinate to
the first and multiplies it by $(-1)^{k-1}$. Moving that coordinate
past the other $k-1$ indices shows that every ordered maximal minor
retains its sign. If $d-k$ is even, the coherent cyclic signs for
source rank $k$ and external rank $d$ agree.

\subsection{Additive compounds}

For an $n\times n$ matrix $M$, let $M^{[r]}$ denote its additive
$r$th compound: the operator on $\bigwedge^r\R^n$ defined by
\[
 M^{[r]}(v_1\wedge\cdots\wedge v_r)
 =\sum_{a=1}^r v_1\wedge\cdots\wedge Mv_a
                    \wedge\cdots\wedge v_r.
\]
Differentiating both sides at zero, or using uniqueness for the
resulting linear differential equation, gives
\begin{equation}\label{eq:compound-exponential}
 \bigwedge^r e^{tM}=e^{tM^{[r]}}.
\end{equation}
The entries on the left are precisely the ordered $r$-minors of
$e^{tM}$.

A real square matrix is Metzler if its off-diagonal entries are
nonnegative. It is irreducible if the directed graph of its nonzero
off-diagonal entries is strongly connected.

\begin{lemma}[Compound positivity]\label{lem:compound-positivity}
Let $1\leq r<n$. Suppose that $M$ has positive entries in both
directions between every pair $i,i+1$, and zero entries outside the
diagonal, these neighboring positions, and the two corners.
Suppose the corner entries are either both zero or both have sign
$(-1)^{r-1}$ and positive absolute value. Then $M^{[r]}$ is an irreducible Metzler matrix.
Consequently every ordered $r$-minor of $e^{tM}$ is positive for
$t>0$. If $M$ is symmetric, its eigenvalues
$\lambda_1\geq\cdots\geq\lambda_n$ satisfy
$\lambda_r>\lambda_{r+1}$, and its highest $r$-dimensional spectral
space is positive.
\end{lemma}
\begin{proof}
Use increasing wedges indexed by $r$-subsets of $[n]$. An
off-diagonal compound entry replaces one occupied index by an
unoccupied neighbor. An ordinary neighboring move requires no
permutation. A move across the corner permutes the moved index past
$r-1$ other indices, and its sign is canceled by the assumed corner
sign. All such entries are positive. The graph is connected even
using only the ordinary path edges: successively slide occupied
indices to the left until the set is $\{1,\ldots,r\}$.

Choose $c$ large enough that $M^{[r]}+cI$ is entrywise
nonnegative. For any two vertices, a path between them gives a
positive entry in some power of this nonnegative matrix. The
exponential series is therefore entrywise positive for positive
time. Equation~\eqref{eq:compound-exponential} proves the minor
assertion.

When $M$ is symmetric, the eigenvalues of $M^{[r]}$ are the
sums $\lambda_{i_1}+\cdots+\lambda_{i_r}$ over
$1\leq i_1<\cdots<i_r\leq n$, counted with multiplicity.
Perron--Frobenius applied to the positive exponential shows that
the largest such sum is simple and has a strictly positive
eigenvector. If $\lambda_r=\lambda_{r+1}$, there would be two
linearly independent highest wedges, a contradiction. The wedge
of an oriented orthonormal basis of the highest $r$-space is its
Perron vector and has all coordinates positive.
\end{proof}

For $r=n$, the only compound minor is
$\det(e^{tM})=e^{t\tr M}>0$. In particular, for the ordinary path
matrix
\begin{equation}\label{eq:path-operator}
 H_n=\sum_{i=1}^{n-1}(E_{i,i+1}+E_{i+1,i}),
\end{equation}
for $t>0$, $e^{tH_n}$ has all minors positive. Right multiplication by it
sends every nonnegative $k$-plane to a positive $k$-plane.
Letting $t\downarrow0$ proves the density of $\Gr_{>0}(k,n)$ in
$\Gr_{\geq0}(k,n)$. The latter is compact, since it is a closed
subset of the real Grassmannian.

\subsection{The flow-ball lemma}

The following is the diagonal linear version of the contractive-flow
lemma of \cite[Lemma 2.3]{GKL22}.

\begin{lemma}[A compact set entered strictly by a contraction]
\label{lem:flow-ball}
Let
\[f_t(x_1,\ldots,x_D)=(e^{-a_1t}x_1,\ldots,e^{-a_Dt}x_D),\]
where every $a_i>0$. Let $K\subset\R^D$ be compact, let
$0\in\Int K$, and suppose
\[
 f_t(K)\subset\Int K\qquad(t>0).
\]
Then $(K,\Int K)$ is homeomorphic to
$(\overline B^D,B^D)$. The conclusion for $D=0$ means that $K$
is a point.
\end{lemma}
\begin{proof}
Assume $D>0$. Choose $\eps>0$ such that the closed
$\eps$-ball lies in $\Int K$, and write
$\Sigma=\{u:\|u\|=\eps\}$. Every nonzero orbit meets $\Sigma$
once: its norm is continuous, strictly decreases with time, and
tends to infinity and zero at the two ends of time. For
$u\in\Sigma$, put
\[
 \tau(u)=\sup\{s\geq0:f_{-s}(u)\in K\}.
\]
This number is finite by boundedness and positive by the choice
of $\eps$. The set of such $s$ is the interval $[0,\tau(u)]$.
Indeed, if $s$ is allowed then every smaller nonnegative time is
allowed by forward invariance. Closedness gives its endpoint.
The strict-entry hypothesis shows that all earlier points on
the orbit are interior, so the endpoint is its unique boundary
point.

For any $\eta>0$ smaller than $\tau(u)$,
$f_{-\tau(u)+\eta}(u)$ is interior to $K$, whereas
$f_{-\tau(u)-\eta}(u)$ is outside $K$. Both properties persist
for nearby $u'$. The interval property then puts $\tau(u')$
between $\tau(u)-\eta$ and $\tau(u)+\eta$. Thus $\tau$ is
continuous, and in particular bounded on $\Sigma$.

Identify a point of the punctured unit ball with $(r,u)$ where
$0<r\leq1$ and $u\in\Sigma$. Define
\begin{equation}\label{eq:radial-flow-homeomorphism}
 h(r,u)=f_{-\tau(u)-\log r}(u),\qquad h(0)=0.
\end{equation}
Uniform contraction and boundedness of $\tau$ prove continuity
at zero. The unique orbit intersection with $\Sigma$ and with
the boundary proves bijectivity. A continuous bijection from a
compact space to a Hausdorff space is a homeomorphism. Formula
\eqref{eq:radial-flow-homeomorphism} sends $r=1$ exactly to
$\partial K$.
\end{proof}

\begin{proposition}[Spectral model]\label{prop:spectral-model}
Let $S$ be real symmetric, with eigenvalues
$\mu_1\geq\cdots\geq\mu_n$ counted with multiplicity.
Suppose its highest $k$-dimensional
spectral space $F$ is positive, $\mu_k>\mu_{k+1}$, and
$e^{tS}$ has positive $k$-minors for every $t>0$. Let $E$ be an
invariant $d$-plane containing $F$, spanned by eigenvectors of
$S$, with $k<d\leq n$. If a positive external matrix $Z$ spans
$E$, then $\A_{n,k,d-k}(Z)$ is a closed $k(d-k)$-ball and
its positive-source image is its interior.
\end{proposition}
\begin{proof}
Choose an orthonormal eigenbasis beginning with a positive
oriented frame $U_F$ of $F$. For every nonnegative $C$,
\eqref{eq:positive-pairing} gives $\det(CU_F)>0$. Thus the
whole source lies in the single graph chart
$\row(I_k,X)$ relative to $F\oplus F^\perp$. Compactness
makes its chart image bounded. The condition that $E$ is
spanned by eigenvectors means that, after an invertible target
coordinate change, projection to $E$ discards exactly the graph
columns outside $E$.

The row flow $C\mapsto Ce^{tS}$ induces
\[
 X_{ab}\longmapsto e^{t(\mu_b-\mu_a)}X_{ab},
 \qquad a\leq k<b,
\]
and the same formula on retained target columns. Every exponent
is negative. Let $K$ be the full image in this target chart and
$U$ the image of $\Gr_{>0}(k,n)$. Cauchy--Binet gives
$f_t(K)\subset U$ for $t>0$. The set $U$ is open by
Lemma~\ref{lem:positive-projection}, contains the fixed point $F$,
and is dense in $K$ by density of the positive source.
If $x\in\Int K$,
then $f_{-t}(x)\in K$ for sufficiently small $t>0$;
hence $x\in U$. Thus $U=\Int K$, and
Lemma~\ref{lem:flow-ball} applies.
\end{proof}

The ordinary path matrix \eqref{eq:path-operator} supplies such
a model for every $k<d\leq n$: its highest $d$-plane is
positive by Lemma~\ref{lem:compound-positivity}, and all the
required spectral gaps are strict. For $d=n$, the target is
the source Grassmannian itself. This proves, in the form used
below, both the existence of a positive-data closed-ball model
and the closed-ball theorem for $\Gr_{\geq0}(k,n)$.

\subsection{A criterion for a positive lift}

For a full-rank $k\times n$ source matrix $C$, define its short-relation
space by
\[
 \mathcal R_C=
 \Span\{v\in\ker C:|\supp(v)|\leq k\}\subset\R^n.
\]
This space depends only on the source plane.  The support condition
includes all relations witnessing the vanishing of a maximal minor.

\begin{proposition}[A short-relation criterion]
\label{prop:short-relations}
Let $Z$ be a positive $n\times d$ matrix, where $d=k+m$, and let
$C$ represent a point of $\Gr_{\geq0}(k,n)$.  If
\[
 \mathcal R_C\cap\col Z=0,
\]
then there is a smooth family of full-rank matrices $C_t$, defined
for $0\leq t<\epsilon$, such that
\[
 C_0=C,\qquad C_tZ=CZ,\qquad
 \row(C_t)\in\Gr_{>0}(k,n)\quad(0<t<\epsilon).
\]
Consequently, $\row(CZ)$ is an ambient interior point of the
amplituhedron.  If $Y$ is a boundary point, then
$\mathcal R_C\cap\col Z\ne0$ for every nonnegative lift $C$ of $Y$.
\end{proposition}

\begin{proof}
Choose a matrix $B$ whose rows form a basis of $\mathcal R_C^\perp$,
and write $C=U_0B$.  This is possible because every row of $C$
annihilates $\mathcal R_C$.  We first check that, for all $U$
sufficiently close to $U_0$, the matrix $UB$ is nonnegative and has
exactly the same vanishing maximal minors as $C$.

If $\Delta_I(C)=0$ for a $k$-element set $I$, the square submatrix
$C_I$ has a nonzero kernel vector.  Extend this vector by zero
outside $I$ to obtain $v\in\mathcal R_C$.  Since $Bv=0$, the
same nonzero vector is in the kernel of $(UB)_I$ for every $U$.
Thus $\Delta_I(UB)=0$ identically.  Each of the remaining maximal
minors is strictly positive at $U_0$, after fixing the nonnegative
orientation of $C$.  There are finitely many such minors, so they
remain strictly positive in one neighborhood of $U_0$.  At least
one is positive, which also proves full rank in that neighborhood.

Put $G_t=\exp(tH_n)$, with $H_n$ as in
\eqref{eq:path-operator}.  Lemma~\ref{lem:compound-positivity}
shows that every ordered minor of $G_t$ is strictly positive for
$t>0$.  Set
\[
 M_t=BG_tZ.
\]
The matrix $M_0=BZ$ has full column rank.  Indeed, $BZx=0$
would put $Zx$ in
$\ker B\cap\col Z=\mathcal R_C\cap\col Z=0$, and then $x=0$
because $Z$ has full column rank.  Consequently, for $|t|$
sufficiently small, the smooth matrix
\[
 L_t=(M_t^{\mathsf T}M_t)^{-1}M_t^{\mathsf T}
\]
is defined and satisfies $L_tM_t=I_d$.  Define
\begin{equation}
\label{eq:short-relation-corrector}
 U_t=U_0+(CZ-U_0M_t)L_t,
 \qquad C_t=U_tBG_t.
\end{equation}
At $t=0$ the correction vanishes, and direct multiplication gives
\[
 C_tZ=U_tM_t
     =U_0M_t+(CZ-U_0M_t)L_tM_t=CZ.
\]
Moreover $U_t\to U_0$, so the first part of the proof makes $U_tB$
nonnegative and of rank $k$ for all sufficiently small $t$.
For every $k$-element set $J$, Cauchy--Binet now gives
\[
 \Delta_J(C_t)
 =\sum_{|I|=k}\Delta_I(U_tB)\det(G_t)_{I,J}>0
 \qquad(t>0).
\]
All summands are nonnegative, at least one first factor is
positive, and every second factor is positive.  This proves all
the assertions about the family.

The image of any strictly positive source is an ambient interior
point by Lemma~\ref{lem:positive-projection}.  Applying this to
$C_t$ proves the interior assertion.  Its contrapositive, applied
to each source in a boundary fiber, is the final assertion.
\end{proof}

\subsection{Cyclic support sums and automatic transversality}

For $I\subset[n]$, write $\R^I$ for its coordinate subspace and
$H_I=H\cap\R^I$.  A cyclic interval consists of consecutive coordinates
in the circular order; the empty and full sets are allowed.

\begin{lemma}[Ordinary interval restrictions and absorption]
\label{lem:interval-absorption}
Let $H\in\Gr_{\geq0}(h,n)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $I$ is an ordinary interval, $H_I$ is nonnegative in its own
dimension.
\item Suppose $J=[a,b]$ and $H_J=\R v$, where $v_a,v_b>0$ and
$v_i\geq0$ on $J$.  Every internal index $a<i<b$ for which $v_i=0$
is a zero coordinate of the whole space $H$.
\item Under the hypotheses of \textup{(ii)}, if $v_i>0$ for every
$i\in J$, put
\[
 T=I_n-\sum_{i=a}^{b-1}\frac{v_{i+1}}{v_i}E_{i,i+1}.
\]
Then $HT$ is nonnegative, $vT=v_a e_a$, and $T^{-1}$ is an
invertible totally nonnegative matrix.  Within the $J$ block,
\[
 (T^{-1})_{ij}=\frac{v_j}{v_i}\quad(a\leq i\leq j\leq b),
\]
and the other entries are those of the identity outside that block
and zero between the block and its complement.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), let $f=\dim H_I$ and choose $h-f$ columns outside $I$ which
form a basis of the outside projection.  Use a row basis of $H$ whose
first $f$ rows span $H_I$.  A maximal minor on these fixed outside
columns and any $f$ columns of $I$ factors into the corresponding
$f$-minor of $H_I$ and one fixed nonzero outside determinant.  Because
$I$ is an interval, the sorting sign is independent of the $f$
selected indices.  All these minors therefore have one common
nonnegative orientation, proving (i).

For (ii), write $H_j$ for column $j$ of a row frame of $H$, and
choose an $(h-1)$-element column basis $K$ of the outside projection.
A linear functional on the column space which produces
the row $v$ annihilates these columns.  If $v_i=0$, write
$H_i=\sum_{j\in K}\gamma_jH_j$ in any row matrix for $H$.
For $j\in K$ put $K'=K\setminus\{j\}$.  All indices in $K'$ lie
outside $[a,b]$.  Expanding modulo their span gives the exact identity
\[
 \Delta_{K'\cup\{i,b\}}(H)
 =-\frac{v_b}{v_a}\Delta_{K'\cup\{a,i\}}(H).
\]
The two interval columns occupy the same consecutive positions in
the two ordered determinants.  Both minors are nonnegative, so both
vanish.  Since $K\cup\{a\}$ is a basis, this forces
$\gamma_j=0$.  This holds for every $j$, so $H_i=0$.
For $h=1$ the conclusion follows directly from $H=\R v$.

For a nonnegative plane, its bounded affine permutation is
\[
 f_H(i)=\min\{j\geq i:H_i\in
             \Span(H_{i+1},\ldots,H_j)\},
\]
where columns are extended periodically for this span calculation.
For each cyclic starting index $a$, let $I_a$ be the greedy column
basis: scan $a,a+1,\ldots,a+n-1$, keeping a column exactly when it
increases the span of those already kept, and reduce the retained
indices modulo $n$.  These bases form the Grassmann necklace.
Use the coherent cyclic orientation for their minors.
Lam's bridge-removal theorem
\cite[Proposition~7.10 and Lemma~7.11]{Lam16} states that if
\[
 i+1\leq f_H(i)<f_H(i+1)\leq i+n,
\]
then $H(I_n-tE_{i,i+1})$ is nonnegative for
\[
 t=\frac{\Delta_{I_{i+1}}(H)}
          {\Delta_{(I_{i+1}\setminus\{i+1\})\cup\{i\}}(H)}>0.
\]
Suppose the current positive line is supported on $[a,\ell]$,
where $\ell>a$.  The outside columns span a hyperplane.  Every column
from $\ell+1$ through $a-1$ in cyclic order lies in that hyperplane,
whereas column $a$ is outside it.  Thus
\[
 f_H(\ell)=n+a,
 \qquad
 \ell\leq f_H(\ell-1)\leq n+a-1<n+a\leq n+\ell-1.
\]
These are exactly the bridge inequalities at $i=\ell-1$.
The greedy basis starting at $\ell$ consists of $\ell$ and a basis
of the outside columns: they already span the whole column space
before the cyclic scan reaches $a$.  Expanding the two necklace
minors along the row $v$ shows that their ratio is
$v_\ell/v_{\ell-1}$.  There is no sorting-sign change between two
adjacent columns with all other chosen columns outside the interval.
The bridge removes coordinate $\ell$ from $v$ and preserves
nonnegativity.  The new outside projection still has rank $h-1$:
it contains the old outside basis and is annihilated by the new
nonzero supported row.  The same argument can therefore be repeated.

Perform these removals for $\ell=b,b-1,\ldots,a+1$.  The matrix
units in this decreasing order have zero pairwise forward products,
so their product is precisely $T$.  Each inverse factor is an
ordinary adjacent positive elementary matrix, hence totally
nonnegative.  Their product is $T^{-1}$, and multiplication of the
factors gives the displayed entries.  The singleton interval case
has $T=I_n$ and needs no bridge.
\end{proof}

\begin{theorem}[Cyclic support sums]\label{thm:cyclic-support-sums}
Let $H\in\Gr_{\geq0}(h,n)$ and let
\[
 V=\sum_{I\in\mathcal I}H_I,\qquad s=\dim V,
\]
where $\mathcal I$ is a family of cyclic intervals.  If $h-s$ is
even, then $V\in\Gr_{\geq0}(s,n)$.
\end{theorem}

\begin{proof}
We induct on $s$, allowing all values of $h$ and $n$.  The zero space
is immediate, as is $s=h$, when $V=H$.  We may assume $0<s<h$.
Remove zero summands.  No remaining support can become the full
coordinate set after deleting zero coordinates of $H$, since its
supported space would then be $H$ and would force $s=h$.
Rotate one nonzero interval $I_0$ to an ordinary
interval using the rank-$h$ coherent cyclic shift.  Its seam sign
$(-1)^{h-1}$ agrees with the rank-$s$ seam sign, so proving
nonnegativity in this order suffices for the original order.

By Lemma~\ref{lem:interval-absorption}(i), $F=H_{I_0}$ is
nonnegative.  Let $p_1<\cdots<p_f$ be its lexicographically first
column basis and normalize those columns to the identity.  The last
pivot row $v$ is zero before $a=p_f$: a column encountered earlier
lies in the span of the earlier greedy columns.  For $j>a$ its
entry is
\[
 v_j=\frac{\Delta_{\{p_1,\ldots,p_{f-1},j\}}(F)}
           {\Delta_{\{p_1,\ldots,p_f\}}(F)}\geq0.
\]
Let $b$ be its last nonzero index and $J=[a,b]$.  The other pivots
are outside $J$, so $F_J=\R v$; since $J\subset I_0$, also
$H_J=\R v$.  Any internal zero of $v$ is a zero coordinate of the
whole $H$ by Lemma~\ref{lem:interval-absorption}(ii).  Delete these
coordinates.  The intervals remain cyclic intervals in the inherited
order, and the dimensions $h,s$ do not change.  Thus $v$ is positive
on $J$.  Obtain $T$ from part (iii).

A surviving interval $I$ cannot be a proper subset of $J$, because
$H_J=\R v$ and every coordinate of $v$ on $J$ is nonzero.  Write
$c$ for the cyclic right endpoint of $I$ and set
\[
 I^+=
 \begin{cases}
 I\cup\{c+1\},&a\leq c<b,\\
 I,&\text{otherwise}.
 \end{cases}
\]
Then
\begin{equation}\label{eq:absorbed-cyclic-support}
 (\R^I+\R v)T=\R^{I^+}+\R e_a.
\end{equation}
Indeed, a coordinate can leave $I$ under $T$ only across its right
endpoint $c$, and only when $a\leq c<b$.  In that case $a\in I$:
an interval ending at $c$ and avoiding $a$ would be a proper
subinterval of $J$.  Also $c+1\notin I$, so $v\notin\R^I$.
The left side of \eqref{eq:absorbed-cyclic-support} is contained
in $\R^{I^+}$, contains $e_a$, and has dimension
$|I|+1=|I^+|$, proving equality.  This includes a wrapping interval
whose omitted gap is inside $J$.  In the other case $T$ preserves
$\R^I$, and the identity follows directly from $vT=v_a e_a$.

Because $v\in H$, we have
\[
 H\cap(\R^I+\R v)=H_I+\R v.
\]
Intersect \eqref{eq:absorbed-cyclic-support} with $HT$ and quotient
by $\R e_a$.  Intersection commutes with this quotient because both
spaces contain $e_a$.  Delete coordinate $a$ and multiply every
remaining coordinate before $a$ by $-1$.  This common signed
quotient makes $\overline H$ nonnegative of rank $h-1$, and sends
$VT$ to
\[
 \overline V=
 \sum_{I\in\mathcal I}
 \bigl(\overline H\cap\R^{I^+\setminus\{a\}}\bigr),
 \qquad\dim\overline V=s-1.
\]
Every displayed support is a cyclic interval in the smaller order.
The parity difference is unchanged.  Induction gives
$\overline V\geq0$.  Reinserting the coordinate coloop and undoing
the prefix signs makes $VT$ nonnegative: for a maximal minor
containing $a$, the prefix sign cancels its Laplace-expansion sign,
independently of the rank.  All other maximal minors are zero.
Now $V=(VT)T^{-1}$ is nonnegative by Cauchy--Binet.  Reinsert the
deleted zero coordinates and undo the cyclic shift.  This completes
the induction.
\end{proof}

\begin{lemma}[Interval generation of short relations]
\label{lem:short-relation-intervals}
For $C\in\Gr_{\geq0}(k,n)$, let $C_J$ denote the columns indexed
by $J$ in any row frame of $C$. Then
\[
 \mathcal R_C=
 \sum_{\substack{J\text{ cyclic interval}\\\rank C_J<k}}
       (\ker C\cap\R^J).
\]
For each cyclic starting index, it suffices to use the longest
interval of rank less than $k$ starting there.  Thus at most $n$
explicit matrix kernels generate $\mathcal R_C$.
\end{lemma}

\begin{proof}
If $\rank C_J=p<k$, its kernel is generated by circuit relations
supported on at most $p+1\leq k$ columns.  This gives one inclusion.
For the converse, a relation supported on at most $k$ columns is a
sum of circuit relations supported on subsets of those columns:
subtract a suitable multiple of a minimal-support relation to cancel
one nonzero coordinate, and induct on the support size.
Coordinate loops give singleton intervals, so delete them first.

Let $n_0$ be the number of remaining columns and $M$ their loopless
column positroid. For a circuit $S$ with $|S|\leq k$, the flat
$F=\operatorname{cl}_M(S)$ is proper, since $r_M(S)=|S|-1<k$,
and its restriction is connected.
The circuit restriction is connected, and adding
an element in its closure creates no new component: that element
has a circuit with a subset of $S$.  Bonin's characterization
\cite[Theorem~3.2(3)]{Bonin24} states that, for a connected flat
with $2\leq|F|\leq n_0-2$, the contraction $M/F$ is the direct sum
of its restrictions to the maximal cyclic gaps $U_j$ disjoint from
$F$.  If $|F|=n_0-1$, the same assertion has only one summand and
is immediate.  These cases cover $F$, since a circuit of a loopless
matroid has at least two elements.

Some gap has positive contracted rank $q_j=r_{M/F}(U_j)$, because $F$ is
proper.  Its complement $J$ is a cyclic interval containing $S$,
and the direct-sum rank formula gives
\[
 \rank C_J=r_M(F)+\sum_{i\ne j}r_{M/F}(U_i)
           =k-q_j<k.
\]
The original circuit vector therefore belongs to the indicated
supported kernel with its original coefficients.  Inserting
the deleted loops turns intervals back into intervals and does not
increase their ranks.  This proves the equality.

Every deficient interval starting at a fixed index is contained in
the longest such interval.  Their supported kernels are correspondingly
nested.  Taking one maximal interval for each start proves the final
assertion.  Empty intervals contribute zero.
\end{proof}

\begin{theorem}[Automatic transversality of the relation space]
\label{thm:automatic-short-transversality}
Let $C\in\Gr_{\geq0}(k,n)$, let $Z$ be positive of size $n\times d$,
where $d=k+m$, and put $s=\dim\mathcal R_C$ and $q=n-d$.
If $m$ is even, then
\begin{equation}\label{eq:short-relation-exact-rank}
 \dim(\mathcal R_C\cap\col Z)=\max\{0,s-q\}.
\end{equation}
In particular, $s\leq q$ gives the exact same-output strictly
positive deformation of Proposition~\ref{prop:short-relations}.
For odd $m$, the sufficient condition $s\leq q-1$ gives the same
deformation.  Thus, for every $m$, a sufficient condition is
\[
 \dim\mathcal R_C\leq n-k-m-(m\bmod2).
\]
\end{theorem}

\begin{proof}
Use alternating duality \eqref{eq:alternating-dual} and set
\[
 H=A_n(\ker C),\quad h=n-k,\quad
 V=A_n\mathcal R_C,\quad r=n-s,\quad
 B=\mathcal R_C^\perp.
\]
Then $H$ is nonnegative, and
Lemma~\ref{lem:short-relation-intervals} expresses $V$ as a sum
of cyclic interval restrictions of $H$.  If $h-s=r-k$ is even,
Theorem~\ref{thm:cyclic-support-sums} and alternating duality
make $B$ a nonnegative $r$-plane.

If $h-s$ is odd, $V$ is proper in $H$.  Choose an inclusion-minimal
cyclic interval $I$ for which $H_I\not\subset V$.  Removing one
endpoint lowers $\dim H_I$ by at most one and gives a space
contained in $V$, by minimality.  Hence $V+H_I$ has dimension
$s+1$; this also holds for a singleton $I$.  Its dimension has the
parity of $h$, so its alternating orthogonal complement is a
nonnegative $(r-1)$-plane contained in $B$.

Every nonnegative $p$-plane $W$ contains nonnegative subplanes of each
rank $0\leq d'\leq p$.  Indeed,
$\dim(W\cap\R^{[1,j]})$ increases from $0$ to $p$ in steps of
at most one, and each such prefix restriction is nonnegative by
Lemma~\ref{lem:interval-absorption}(i).
It follows that $B$ contains a nonnegative $d$-plane whenever
$r\geq d$ and $m$ is even.  In the opposite-parity case $r-d$ is
then a positive odd integer, so $r-1\geq d$.  For odd $m$ the
same conclusion holds under $r\geq d+1$.  Pairing that subplane
with $Z$ and applying Cauchy--Binet shows $\rank(BZ)=d$, where
$B$ in this expression denotes any row basis.  Equivalently,
$\mathcal R_C\cap\col Z=0$.  This proves both sufficient
conditions and the case $r\geq d$ of
\eqref{eq:short-relation-exact-rank}.

Suppose $m$ is even and $r<d$.  If $r-k$ is
even, $B$ is itself nonnegative, and
Lemma~\ref{lem:positive-projection} makes its projection injective.
If $r-k$ is odd, $V$ has a cyclic interval subsum of dimension
$s-1$.  To construct it, grow each of
its generating intervals one endpoint at a time and add the resulting
supported spaces to the accumulated sum.  Each dimension increase
is at most one, all intermediate sums lie in $V$, and the final
sum is $V$.  Thus every intermediate dimension occurs.
The chosen $(s-1)$-dimensional sum has the parity of $h$, so its
alternating orthogonal complement is a nonnegative $(r+1)$-plane
containing $B$.  Here $r+1\leq d$.  Positive projection is injective
on that whole plane, hence also on $B$.  We have proved
\[
 \rank(BZ)=\min\{r,d\}.
\]
The kernel of the pairing map from $\col Z$ to $B^*$ is exactly
$\mathcal R_C\cap\col Z$.  Its nullity is
$d-\min\{r,d\}=\max\{0,s-q\}$, proving the formula.
The argument includes $d=n$, when projection is invertible.
Finally apply Proposition~\ref{prop:short-relations} to obtain
the stated deformation.
\end{proof}

\begin{corollary}\label{cor:boundary-short-relation-dimension}
For even $m$, every nonnegative lift $C$ of an amplituhedron
boundary point satisfies
$\dim\mathcal R_C>n-k-m$.  A target has a strictly positive
lift if and only if it has a nonnegative lift satisfying
$\dim\mathcal R_C\leq n-k-m$.
\end{corollary}
\begin{proof}
The first assertion follows from the interior conclusion of
Proposition~\ref{prop:short-relations}.  For the second assertion,
a strictly positive source has no nonzero relation supported on
at most $k$ coordinates, so its relation space is zero.  The
converse is the preceding theorem.
\end{proof}

\begin{example}[The odd-$m$ equality case]
Take $k=2$, $n=4$, $d=3$, and
\[
 C=\begin{pmatrix}1&0&-1&-1\\0&1&1&0\end{pmatrix},
 \qquad
 Z=\begin{pmatrix}1&1&1\\1&2&4\\1&3&9\\1&4&16\end{pmatrix}.
\]
In lexicographic order the six maximal minors of $C$ are
$(1,1,0,1,1,1)$, and the four maximal minors of $Z$ are
$(2,6,6,2)$.  Thus $C\geq0$, $Z>0$, and the only short circuit
is supported on $\{1,4\}$.  Consequently
\[
 \mathcal R_C=\R(1,0,0,1),\qquad s=q=1.
\]
But
\[
 Z\begin{pmatrix}3\\-5/2\\1/2\end{pmatrix}
  =\begin{pmatrix}1\\0\\0\\1\end{pmatrix},
\]
so $\mathcal R_C\subset\col Z$ and
$\dim(\mathcal R_C\cap\col Z)=1$ although $s=q$.
\end{example}

\section{The case \texorpdfstring{$m=2$}{m=2}: arbitrary positive external data}
\label{sec:m2}

Throughout this section, $1\leq k\leq n-2$ and $Z$ is an
$n\times(k+2)$ matrix with all ordered maximal minors strictly positive.
Write $E=\operatorname{col}(Z)\in\operatorname{Gr}_{>0}(k+2,n)$ and
$X=\operatorname{Gr}_{\geq0}(k,n)$. We use the twistor realization
\[
 \mathcal A(E)=\{E\cap C^\perp:C\in X\}
 \subset\operatorname{Gr}(2,E).
\]
Indeed, Lemma~\ref{lem:positive-projection} makes positive
projection injective on every $C\in X$, so
$E\cap C^\perp$ has dimension two and equals $Z\ker(CZ)$.
Consequently this realization is homeomorphic to the usual closed
amplituhedron. Row vectors of an $n\times2$ frame of a twistor plane
will be denoted by $r_i$. A coherent cyclic extension means
$r_{i+n}=(-1)^{k-1}r_i$. The same twist preserves source positivity and
external positivity because $(-1)^{k-1}=(-1)^{k+1}$.

For an oriented $k\times(k+2)$ row frame $Y$, define the twistor bracket
\[
 \langle Y,i,j\rangle
 =\det\begin{pmatrix}Y\\Z_i\\Z_j\end{pmatrix},
\]
where $Z_i$ is the $i$th row of $Z$. If $Y$ is orthonormal, choose
an orthonormal column frame $K$ of $\ker Y$ with
$\det[\,Y;K^{\mathsf T}\,]=1$, and put $R=ZK$. Then
\[
 \begin{pmatrix}Y\\Z_i\\Z_j\end{pmatrix}
 \begin{pmatrix}Y^{\mathsf T}&K\end{pmatrix}
 =\begin{pmatrix}
 I_k&0\\ Z_iY^{\mathsf T}&r_i\\ Z_jY^{\mathsf T}&r_j
 \end{pmatrix}.
\]
The second factor has determinant one, so
$\langle Y,i,j\rangle=\det(r_i,r_j)$. An orientation-preserving
change from a general frame $Y$ to an orthonormal frame multiplies
all these brackets by one positive factor. This fixes their common
orientation for the Cauchy--Binet calculations below.

\subsection{A ball theorem for a fixed two-plane}

\begin{theorem}[A nonnegative section by a two-plane]
\label{thm:m2-fixed-section}
Let $1\leq h\leq N-2$, and let $R$ be an $N\times2$ matrix of rank
two. Extend its rows by $r_{i+N}=\epsilon r_i$, where
$\epsilon=(-1)^{h-1}$, and suppose
\[
 d_i=\det(r_i,r_{i+1})>0\qquad(1\leq i\leq N).
\]
If
\[
 S_R=\{C\in\operatorname{Gr}_{\geq0}(h,N):CR=0\}
\]
is nonempty, it is homeomorphic to a closed ball of dimension
$h(N-h-2)$. Its intrinsic interior is precisely
$S_R\cap\operatorname{Gr}_{>0}(h,N)$.
\end{theorem}

\begin{proof}
Define a symmetric cyclic Jacobi matrix $Q$ by
\begin{equation}
\label{eq:m2-jacobi}
 (Qs)_i=\frac{s_{i-1}}{d_{i-1}}
 -\frac{\det(r_{i-1},r_{i+1})}{d_{i-1}d_i}s_i
 +\frac{s_{i+1}}{d_i},
 \qquad s_{i+N}=\epsilon s_i.
\end{equation}
Its ordinary adjacent entries are $1/d_i>0$, and its two corner
entries are $\epsilon/d_N$. The two-dimensional determinant identity
\[
 d_i r_{i-1}-\det(r_{i-1},r_{i+1})r_i+d_{i-1}r_{i+1}=0
\]
proves $QR=0$ row by row.

In the ordered wedge basis indexed by $h$-subsets of $[N]$, every
off-diagonal entry of the additive compound $Q^{[h]}$ is nonnegative.
An ordinary adjacent move has positive coefficient. A move across
the cyclic cut changes wedge order by $(-1)^{h-1}$, which cancels
the corner sign $\epsilon$. The graph of allowed adjacent exclusion
moves is connected: ordinary path moves alone connect every
$h$-subset to $\{1,\ldots,h\}$. Thus $Q^{[h]}$ is irreducible
Metzler. Equivalently, after adding a sufficiently large scalar
matrix, it is a nonnegative irreducible matrix; the exponential
series and paths in its graph show that
$\exp(tQ^{[h]})$ has every entry strictly positive for $t>0$.
Since
\[
 \bigwedge^h\exp(tQ)=\exp(tQ^{[h]}),
\]
every positive time sends a nonnegative $h$-plane to a strictly
positive one. Moreover $\exp(tQ)R=R$, so right multiplication of
source frames by $\exp(tQ)$ preserves the exact equation $CR=0$.

Order the eigenvalues of the symmetric matrix $Q$ as
$\lambda_1\geq\cdots\geq\lambda_N$.
Perron--Frobenius applied to the symmetric irreducible compound
shows that its largest eigenvalue is simple and has a strictly
positive eigenvector. Its eigenvalues are the sums
$\lambda_{i_1}+\cdots+\lambda_{i_h}$ over
$1\leq i_1<\cdots<i_h\leq N$, counted with multiplicity.
If $\lambda_h=\lambda_{h+1}$, the largest sum
would have at least two linearly independent wedge eigenvectors.
Hence
\begin{equation}
\label{eq:m2-gap}
 \lambda_h>\lambda_{h+1}.
\end{equation}
Let $C_*$ be the top $h$-dimensional eigenspace of $Q$. Its wedge
is the positive compound eigenvector, after orientation, so
$C_*\in\operatorname{Gr}_{>0}(h,N)$.

Every nonnegative source has positive wedge inner product with
$C_*$. More explicitly, for coherently oriented orthonormal frames
$M_C,M_*$, Cauchy--Binet gives
\begin{equation}
\label{eq:m2-positive-overlap}
 \det(M_C M_*^T)
 =\sum_{|I|=h}\Delta_I(M_C)\Delta_I(M_*)>0.
\end{equation}
The spectral gap therefore implies $C\exp(tQ)\longrightarrow C_*$
for every nonnegative $C$. Applying this to one point of $S_R$ and
using its closedness yields $C_*R=0$.

Equation \eqref{eq:m2-positive-overlap} also places every nonnegative
source in the graph chart over $C_*$. Choose an orthonormal
eigenbasis $v_1,\ldots,v_N$ with $v_1,\ldots,v_h$ spanning $C_*$.
Since the two-plane $\operatorname{col}(R)$ is a zero-eigenspace
orthogonal to $C_*$, two of the remaining basis vectors can be
chosen to span it. In the graph chart
\[
 C(A)=\operatorname{span}
 \left\{v_i+\sum_{j>h}A_{ij}v_j:1\leq i\leq h\right\},
\]
the condition $C(A)R=0$ says precisely that the two corresponding
columns of $A$ vanish. It cuts out a linear space $V$ of dimension
$h(N-h-2)$. The compact set $S_R$ has compact, hence bounded, image
in this chart.

The source flow becomes the linear flow
\begin{equation}
\label{eq:m2-chart-flow}
 A_{ij}\longmapsto e^{t(\lambda_j-\lambda_i)}A_{ij},
 \qquad i\leq h<j,
\end{equation}
with the two constrained columns omitted. All exponents are
strictly negative by \eqref{eq:m2-gap}. Thus it is a strict
contraction for the Euclidean norm on $V$.
Let $O$ be the chart image of
$S_R\cap\operatorname{Gr}_{>0}(h,N)$. It is an open smooth subset
of $V$, contains the origin, and the positive-time flow sends the
whole chart image of $S_R$ into $O$. Letting time decrease to zero
shows that $\overline O$ is exactly that compact image.
Lemma~\ref{lem:flow-ball} therefore identifies $\overline O$ with a
closed ball of dimension $h(N-h-2)$.

The set $O$ is exactly the interior in $V$ of
$\overline O$. One inclusion follows because $O$ is open. If
$x\in\operatorname{int}_V\overline O$, a sufficiently small
negative flow time keeps $x$ in $\overline O$. Applying the
corresponding positive time gives $x\in O$. The ball
homeomorphism thus has the asserted interior. When $\dim V=0$,
the same chart says directly that $S_R=\{C_*\}$.
\end{proof}

\subsection{Positive deletion, including zero rows}

\begin{lemma}[One internal positive deletion]
\label{lem:m2-deletion}
Suppose that a source plane contains
$f=e_i+t e_{i+1}$, where $i<n$ and $t\geq0$. There is an exact
homeomorphism between the nonnegative source planes containing
$f$ and $\operatorname{Gr}_{\geq0}(k-1,n-1)$. Quotienting the
external target by $Z_i+tZ_{i+1}$ gives strictly positive external
data for $(n-1,k-1,2)$, with the same homeomorphism respecting
projection and source fibers. Coordinate-coloop deletion has the
same conclusion, including a coloop in the last position.
\end{lemma}

\begin{proof}
Put $T=I-tE_{i,i+1}$ and $C'=CT$. Then $fT=e_i$, so $C'$ contains
$e_i$. A maximal minor containing $i$ is unchanged: either it
also contains $i+1$, in which case the column operation has zero
extra determinant, or none of its columns changes. Every maximal
minor avoiding $i$ vanishes, since the row plane contains $e_i$.
Thus $C'$ is nonnegative.

Choose a positively oriented frame of $C'$ whose first row is $e_i$ and whose other
rows vanish in column $i$. Delete that row and column to obtain
$B$. On the surviving coordinates let $s_j=-1$ for $j<i$ and
$s_j=1$ for $j>i$, and set $D=B\operatorname{diag}(s_j)$. If $J$
is an ordered $(k-1)$-subset avoiding $i$, expansion in column $i$
gives
\begin{equation}
\label{eq:m2-source-deletion-minor}
 \Delta_{\{i\}\cup J}(C')
 =(-1)^{|J\cap[1,i-1]|}\Delta_J(B)=\Delta_J(D).
\end{equation}
Hence $D$ is nonnegative. Conversely, reverse this formula,
insert the coloop, and multiply by $T^{-1}=I+tE_{i,i+1}$.
This adjacent elementary matrix is totally nonnegative, so
Cauchy--Binet preserves nonnegativity. The constructions are
inverse continuous maps of Grassmannians, and are smooth in
their stated coordinates.

Let $v=Z_i+tZ_{i+1}$. In the quotient vector space
$\mathbb R^{k+2}/\mathbb Rv$, discard row $i$ and multiply the
remaining external rows by the same signs $s_j$. Give the quotient
the orientation obtained by putting $v$ first. For an ordered
$(k+1)$-subset $J$ avoiding $i$, write
$s=|J\cap[1,i-1]|$. Its quotient minor has, up to one common
positive normalization, numerator
\begin{align}
\label{eq:m2-external-deletion-minor}
 \det[v;s_jZ_j\ (j\in J)]
 &=(-1)^s\bigl(\det[Z_i;Z_J]
                   +t\det[Z_{i+1};Z_J]\bigr)\notag\\
 &=\Delta_{\{i\}\cup J}(Z)
      +t\Delta_{\{i+1\}\cup J}(Z)>0.
\end{align}
If $i+1\in J$, the second term is zero; otherwise both insertions
have sorting sign $(-1)^s$. The first term is always strictly
positive. These are all quotient maximal minors.

The identity $CZ=C'T^{-1}Z$ now shows that, after quotienting the
target by $v$, its image is $D\widehat Z$. Conversely, the unique
$k$-plane containing $v$ with a specified $(k-1)$-dimensional
quotient is the original target. This proves the asserted
compatibility with every full source fiber.

For a coordinate coloop set $t=0$. The expansion and prefix-sign
formula remains valid when $i=n$. A line with only its second
coefficient nonzero is simply deletion of that coordinate. For
a cyclic wrap pair, first make a coherent cyclic cut. The source
and external twists agree for $m=2$, so this change preserves
every required positivity statement.
\end{proof}

\begin{lemma}[A zero adjacent bracket forces a common positive line]
\label{lem:m2-zero-edge}
Let $R\in\mathcal A(E)$, and suppose the pair
$(r_i,r_{i+1})$ has rank one and determinant zero. Its kernel is
a line $\mathbb Rf$ in the corresponding source coordinates.
Every source lift of $R$ contains this same line, and its
coefficients have the same weak sign in the coherent convention.
They are both nonzero if both twistor rows are nonzero.
\end{lemma}

\begin{proof}
Make a coherent cut putting the pair first, and choose a nonnegative
source frame $C$. With the target frame $Y=CZ$, Cauchy--Binet gives
\begin{equation}
\label{eq:m2-adjacent-cb}
 \langle Y,1,2\rangle
 =\sum_{\substack{|I|=k\\I\cap\{1,2\}=\varnothing}}
       \Delta_I(C)\Delta_{I\cup\{1,2\}}(Z).
\end{equation}
Every summand is nonnegative and every external coefficient is
strictly positive. Vanishing therefore forces the restriction of
$C$ to the outside coordinates to have rank at most $k-1$.
Thus $C\cap\operatorname{span}(e_1,e_2)\ne0$. Since $CR=0$ and
the pair has rank one, this intersection is exactly its
one-dimensional kernel, independently of $C$.

Write its generator as $f=ae_1+be_2$. The outside restriction has
rank exactly $k-1$, so choose $k-1$ outside columns $J$ on which
the remaining rows of a frame beginning with $f$ have nonzero
minor $\delta$. The two source minors are $a\delta$ and
$b\delta$; their common nonnegative orientation forces $a,b$ to
have the same weak sign. Orient $f$ with $a,b\geq0$. If both
twistor rows are nonzero, neither coefficient can vanish.
\end{proof}

A zero adjacent bracket always supplies a rank-one zero pair
after possibly moving along a string of zero rows. A rank-two
frame cannot consist entirely of zero rows. The preceding lemma
and positive deletion therefore treat such strings as well as
nonzero parallel pairs.

\subsection{Patterns, maximal lifts, and all source fibers}

We use the numbering of \cite[arXiv version~3]{Lam24}. A rank-two
positroid pattern $N$ has a loop set $L$ and disjoint maximal
cyclic parallel blocks $B_1,\ldots,B_s$ after the loop indices
are deleted; only blocks of size at least two are listed.
Equivalently, in Lam's interval notation,
$B_j=[a_j,b_j]\setminus L$. This convention matters when zero
rows separate two nonzero parallel rows. Nonconsecutive
accidental parallelisms are not imposed as additional equations
in an open positroid stratum.
Set
\begin{equation}
\label{eq:m2-pattern-counts}
 b=\sum_{j=1}^s(|B_j|-1),\qquad a=|L|+b,\qquad r=k-a.
\end{equation}
Let $\mathring\Pi_N$ be the real open positroid stratum, and put
$\mathcal A_N(E)=\mathcal A(E)\cap\mathring\Pi_N$.

For every strictly positive $Z$, Lam's Definition~14 constructs the
maximal source positroid $N^{\uparrow k}$: its dual has loops
$L$, parallel classes $B_j$, and uniform matroid after these
classes are collapsed. Theorem~16 says the feasible patterns
are precisely $a\leq k$, with dimension count
\begin{equation}
\label{eq:m2-pattern-dimension}
 d(N)=2k-2|L|-b=b+2r.
\end{equation}
Proposition~19 and Corollary~20 determine the exact open twistor
stratum of each positive source cell. Theorem~23 gives
nonemptiness of all feasible actual strata and
\begin{equation}
\label{eq:m2-lam-frontier}
 \overline{\mathcal A_N(E)}
 =\coprod_{N'\leq N}\mathcal A_{N'}(E).
\end{equation}

\begin{lemma}[The common forced subspace]
\label{lem:m2-forced-subspace}
For $R\in\mathcal A_N(E)$, define
\begin{equation}
\label{eq:m2-forced-subspace}
 F_R=\operatorname{span}\{e_i:i\in L\}
 \oplus\bigoplus_{j=1}^s
 \{v:\operatorname{supp}(v)\subset B_j,\ vR=0\}.
\end{equation}
Then $\dim F_R=a$ and $F_R$ is contained in every nonnegative
source lift of $R$.
\end{lemma}

\begin{proof}
For the positroid $M_C$ of a lift $C$,
\cite[Corollary~20 and the proof of Theorem~16]{Lam24} gives
$M_C\leq N^{\uparrow k}$. By the description in Definition~14,
every $i\in L$ is a coloop of $M_C$, giving $e_i\in C$, and
\[
 \operatorname{rank}(C|_{[n]\setminus B_j})\leq k-|B_j|+1.
\]
It follows that $\dim(C\cap\mathbb R^{B_j})\geq |B_j|-1$.
But $CR=0$ and $R_{B_j}$ has rank one, so
\[
 C\cap\mathbb R^{B_j}
 \subset\{v:\operatorname{supp}(v)\subset B_j,\ vR=0\},
\]
whose dimension is exactly $|B_j|-1$. Equality follows. The
supports of the displayed summands are disjoint, proving the
claim and its dimension. In particular $a\leq k$ also follows
directly from this containment.
\end{proof}

\begin{lemma}[Complete compression and its inverse]
\label{lem:m2-compression}
For a fixed feasible pattern, choose a coherent cut between two
distinct surviving blocks and a deterministic deletion order.
Delete every loop and then all but one row from each nontrivial
parallel block. At each stage use Lemma~\ref{lem:m2-deletion}
and its prefix reorientation. For an actual point these are
exactly $a$ positive deletions. They produce strictly positive
external data for $(n-a,r,2)$ and a residual actual twistor frame
with no zero row and no zero coherent adjacent determinant.
The nontrivial line ratios give global parameters
$\alpha\in(\mathbb R_{>0})^b$. Moreover
\begin{equation}
\label{eq:m2-max-source-product}
 \Pi_{N^{\uparrow k},>0}
 \cong (\mathbb R_{>0})^b
         \times\operatorname{Gr}_{>0}(r,n-a)
\end{equation}
smoothly, with inverse given by the prescribed insertions.
\end{lemma}

\begin{proof}
First delete the forced coloops at $L$. The remaining members of
each $B_j$ are consecutive after this deletion. Each nonzero
parallel adjacent pair has its common positive kernel line by
Lemma~\ref{lem:m2-zero-edge}; delete it with its strictly positive
ratio. Repeat in the fixed order. The common-subspace lemma
ensures that these operations apply to every source lift, and
Lemma~\ref{lem:m2-deletion} preserves strict external positivity
at every stage.

To track the twistor frame, at an internal step the equation
$r_i+t r_{i+1}=0$ gives
\[
 (T^{-1}R)_i=r_i+t r_{i+1}=0.
\]
All other rows of $T^{-1}R$ are the old rows. Passing to the
quotient deletes row $i$ and multiplies the survivors by the
prefix signs $s_j$. Thus surviving zero rows and projective
parallel relations are preserved exactly. After the $a$
deletions, maximality of the original compressed blocks leaves
no zero row and no parallel cyclic neighboring pair. The
residual data are still actual and positive, so
\eqref{eq:m2-adjacent-cb} makes their coherent adjacent brackets
nonnegative. Their nonvanishing makes every one strictly positive.

The positive ratios are intrinsic: a rank-one adjacent pair with
both rows nonzero determines its kernel line and hence its
ratio uniquely. The successive row insertions reverse these
relations. They are defined for every list of positive ratios;
pure loop insertions have no parameter. Since the cut and order
depend only on the pattern, these parameters are global.

We verify the exact source cell in
\eqref{eq:m2-max-source-product}. Alternating-sign orthogonal
duality takes nonnegative $k$-planes to nonnegative
$(n-k)$-planes. The dual matroid of $N^{\uparrow k}$ has precisely
the zero columns $L$ and the consecutive parallel classes $B_j$.
In a nonnegative point of its open cell, parallel columns within
one such class have positive ratios: extend a class column to
a basis and replace it by another column of the same class.
No other basis column lies between them outside the class, so
the ordered determinant sign does not change. Normalize one
column in each class. After deletion of loops and duplicate
class columns, the remaining rank-$(n-k)$ plane on $n-a$
coordinates is strictly positive, since the collapsed matroid
is uniform.

Conversely, any such strictly positive collapsed plane and any
positive class ratios give a nonnegative expanded plane. Its
minor is zero exactly when the chosen set uses a loop or two
members of a parallel class. Every other maximal minor is the
corresponding positive collapsed minor times a product of
positive ratios. Thus no unrecorded vanishing occurs. Applying
alternating duality again gives a residual strictly positive
$r$-plane and exactly the cell in
\eqref{eq:m2-max-source-product}. The class ratios and the fixed
successive-deletion ratios are mutually smooth coordinates:
each step takes a ratio of nonzero proportional columns, and
the inverse insertions recover them. This proves the claimed
global product and all assertions about its inverse.
\end{proof}

\begin{theorem}[Source fibers]
\label{thm:m2-all-fibers}
For every strictly positive $Z$ and every
$Y\in\mathcal A_{n,k,2}(Z)$, the entire fiber
\[
 \{C\in\operatorname{Gr}_{\geq0}(k,n):\row(CZ)=Y\}
\]
is a closed ball. If the twistor pattern of $Y$ has count $a$ in
\eqref{eq:m2-pattern-counts}, its dimension is
$(k-a)(n-k-2)$.
\end{theorem}

\begin{proof}
For $R=Z\ker Y$, positive projection has full source rank, so
$CR=0$ is equivalent to $\row(CZ)=Y$. Complete compression is an
exact homeomorphism of this whole fiber with
\[
 \{D\in\operatorname{Gr}_{\geq0}(r,n-a):D\widehat R=0\}.
\]
If $r=0$, this is a point. Otherwise all coherent adjacent
minors of $\widehat R$ are strictly positive, and
Theorem~\ref{thm:m2-fixed-section} applies. Its dimension is
$r((n-a)-r-2)=(k-a)(n-k-2)$.
\end{proof}

\begin{proposition}[Maximal-cell lifts]
\label{prop:m2-maximal-lift}
For every positive external plane $E$ and every feasible $N$,
\begin{equation}
\label{eq:m2-maximal-image}
 \pi_E(\Pi_{N^{\uparrow k},>0})=\mathcal A_N(E),
\end{equation}
where $\pi_E(C)=E\cap C^\perp$.
\end{proposition}

\begin{proof}
One inclusion is Lam's exact image-stratum theorem. For the
other, compress any source lift of an actual point. If $r>0$,
apply the flow of Theorem~\ref{thm:m2-fixed-section} for a positive
time to its residual source. This makes the residual source
strictly positive while preserving its twistor kernel exactly.
If $r=0$, no flow is needed. Undo the fixed deletions. By
\eqref{eq:m2-max-source-product}, the recovered source belongs
to $\Pi_{N^{\uparrow k},>0}$, and compatibility of every quotient
preserves the original target. This constructs the required
lift.
\end{proof}

\subsection{Transversality and Whitney regularity}

\begin{proposition}[Transversality along the image]
\label{prop:m2-transversality}
For every positive $E$ and $R\in\mathcal A_N(E)$,
$\operatorname{Gr}(2,E)$ is transverse to $\mathring\Pi_N$ at
$R$. The local intersection dimension is $d(N)$.
\end{proposition}

\begin{proof}
Work on the open manifold of full-rank $n\times2$ frames. The
pattern equations are zero rows on $L$ and rank one on each
disjoint block $B_j$. All other requirements defining the open
stratum are open nonvanishing conditions. Write
$r_i=\lambda_i u$ on one block, with $u\ne0$ and every
$\lambda_i\ne0$, and let $u^\perp=(-u_2,u_1)$. Its conormal
matrices have exactly the rows
\begin{equation}
\label{eq:m2-conormal}
 M_i=w_i u^\perp,\qquad \sum_{i\in B_j}w_i\lambda_i=0.
\end{equation}
To see that these are all conormals, a tangent variation has
form $\dot\lambda_i u+\lambda_i\dot u$. Pairing with it vanishes
precisely under the displayed conditions. At a loop row a
conormal row is arbitrary, and on every other row it is zero.
The total conormal dimension is therefore $2|L|+b$.

Both columns of every such $M$ lie in $F_R$. If $M$ additionally
annihilates the tangent space of the frames lying in $E$, each
column lies in $E^\perp$. Choose any source lift $C$.
Lemma~\ref{lem:m2-forced-subspace} and injectivity of positive
projection put each column of $M$ in
\[
 F_R\cap E^\perp
 \subset C\cap E^\perp=0.
\]
Thus $M=0$, proving transversality. Vertical frame variations
$RH$, with $H\in\Mat_{2\times2}(\R)$, are already tangential
to the pattern, so this conormal
calculation descends to the Grassmannian. Subtracting the
codimension $2|L|+b$ from $\dim\operatorname{Gr}(2,E)=2k$ gives
\eqref{eq:m2-pattern-dimension}.
\end{proof}

\begin{lemma}[Whitney regularity of the rank-two pattern strata]
\label{lem:m2-whitney}
The real open rank-two positroid strata satisfy the frontier condition and
Whitney conditions A and B.
\end{lemma}

\begin{proof}
Again work on full-rank frames. The closure of one pattern
stratum is obtained by retaining its zero rows and allowing
rank at most one on each of its disjoint parallel blocks.
Indeed, this is a product of rank-at-most-one cones, zero
factors, and free row factors, intersected with the open
full-rank locus. A small generic perturbation in these factors
makes every prescribed nonloop nonzero and removes additional
cyclic dependences, proving density of the pattern stratum.

If another pattern meets this closure, its loops contain the
upper loops. On each upper block its surviving rows belong to
one lower parallel block, or at most one row survives. This
follows because the upper block is a cyclic interval after its
loops are removed, and lower loops can only delete more rows.
It is a condition on the lower pattern alone. Hence the entire
lower stratum lies in the closure. This proves the frontier
condition. There are finitely many patterns.

Let $S$ be an upper pattern and $T$ a lower pattern. Suppose
$p_\nu\in S$ tends to $q\in T$. We first prove Whitney A by
testing limiting conormals. Upper loop rows have zero lower
tangent rows. If an upper block $B$ vanishes completely at $q$,
all its rows are loops throughout $T$, so it too has zero lower
tangent contribution. Otherwise fix $j\in B$ with $q_j\ne0$,
and use that row as a pivot. Write
\[
 (p_\nu)_i=\lambda_{\nu,i}u_\nu,\quad
 u_\nu=(p_\nu)_j,\quad\lambda_{\nu,j}=1.
\]
A bounded conormal has the form
$(M_\nu)_i=w_{\nu,i}u_\nu^\perp$ with
$\sum_iw_{\nu,i}\lambda_{\nu,i}=0$.
Because the pivot stays nonzero, all coefficient maps are smooth
and the weights of bounded conormals stay bounded. Pass to
limits $u,\lambda,w$. A lower tangent restricted to $B$ has the
form $\dot q_i=\dot\lambda_i u+\lambda_i\dot u$, including zero
rows at lower loops. The first term pairs to zero with
$w_i u^\perp$, and the second sums to zero by
$\sum_iw_i\lambda_i=0$. Every limiting upper conormal therefore
annihilates $T_qT$, which is Whitney A.

For Whitney B, take also $q_\nu\in T$ tending to the same $q$,
with $\delta_\nu=\|q_\nu-p_\nu\|>0$. For every unit conormal
$M_\nu$ to $S$ we claim
\begin{equation}
\label{eq:m2-whitney-bound}
 |\langle M_\nu,q_\nu-p_\nu\rangle|
 \leq K\delta_\nu^2
\end{equation}
near $q$, with $K$ independent of the conormal. Upper loop rows
contribute zero. If an upper block vanishes at $q$, the lower
frame is identically zero on it, while its conormal annihilates
the radial vector of the upper block. Its contribution is
again exactly zero.

On a block with the fixed nonzero pivot, write
\[
 (p_\nu)_i=\lambda^p_{\nu,i}u_\nu,\qquad
 (q_\nu)_i=\lambda^q_{\nu,i}v_\nu.
\]
The lower restriction has rank at most one and the pivot is
nonzero, so these expressions remain valid when some lower
rows are zero. Smoothness of the normalized coefficients gives
$\lambda^q_\nu-\lambda^p_\nu=O(\delta_\nu)$ and
$v_\nu-u_\nu=O(\delta_\nu)$. The exact pairing is
\begin{align*}
 &\sum_i w_{\nu,i}u_\nu^\perp\cdot
       (\lambda^q_{\nu,i}v_\nu-\lambda^p_{\nu,i}u_\nu)\\
 &\qquad=
 \left(\sum_iw_{\nu,i}
            (\lambda^q_{\nu,i}-\lambda^p_{\nu,i})\right)
        u_\nu^\perp\cdot(v_\nu-u_\nu).
\end{align*}
The bounded pivot and weights make this $O(\delta_\nu^2)$.
Summing over the finitely many disjoint blocks proves
\eqref{eq:m2-whitney-bound}. Dividing by $\delta_\nu$ shows
that every limiting secant line is annihilated by every
limiting conormal, hence lies in the limiting upper tangent
space. This is Whitney B.

Finally, the frame map to the Grassmannian is a smooth
principal $\operatorname{GL}_2$ bundle and locally a product.
Whitney A, Whitney B, and the preceding frontier statements
descend through such a product. The calculations hold for arbitrary
nonzero real parallel-row coefficients and hence for the full real
open positroid strata.
\end{proof}

\subsection{The proper universal family}

Let $P=\operatorname{Gr}_{>0}(k+2,n)$, and form the smooth flag
incidence manifold
\[
 \mathcal I=\{(E,R):E\in P,\ R\in\operatorname{Gr}(2,E)\}.
\]
Its projection $\rho(E,R)=R$ is a submersion: the unrestricted
flag projection is a Grassmann bundle, and restricting $E$ to
the positive open set preserves submersiveness. Write
\[
 \mathcal I_N=\rho^{-1}(\mathring\Pi_N),\qquad
 \mathcal A=\{(E,R):E\in P,\ R\in\mathcal A(E)\},\qquad
 \mathcal A_N=\mathcal A\cap\mathcal I_N.
\]
Let $p$ denote projection to $P$.

\begin{lemma}[Openness in each incidence stratum]
\label{lem:m2-incidence-open}
Each $\mathcal A_N$ is open and closed in $\mathcal I_N$.
Its projection to $P$ is a smooth submersion.
\end{lemma}

\begin{proof}
The family $\mathcal A$ is closed relative to $\mathcal I$.
Indeed, for a convergent sequence $(E_\nu,R_\nu)\in\mathcal A$,
choose source lifts $C_\nu$. Compactness of $X$ supplies
a convergent subsequence with limit $C\in X$. The equations
$R_\nu\subset E_\nu$ and $C_\nu R_\nu=0$ pass to the limit;
positive projection gives exactly the limiting two-plane.
This also proves closedness in each $\mathcal I_N$.

Fix $(E,R)\in\mathcal A_N$. Its pattern fixes all signs of the
nonzero line ratios in a small incidence neighborhood. Use
the positive parameters $\alpha$ from complete compression,
and put $F=F(\alpha)$. Projection by $Z$ is injective on $F$:
extend it by any residual positive source in
\eqref{eq:m2-max-source-product} and use positive projection
on the resulting source. Therefore the external quotient by
$FZ$ has dimension $r+2$ and supplies positive data
$\widehat Z(E,\alpha)$, smoothly after choosing local quotient
frames.

A target with these parameters contains $FZ$. It is uniquely
recovered from its residual $r$-plane
$\widehat Y=Y/FZ$. Thus $(E,\alpha,\widehat Y)$ are local
coordinates on $\mathcal I_N$ near $(E,R)$: absence
of any further zero or parallel relation is an open
condition, and the inverse is the unique $k$-plane containing
$FZ$ with the prescribed quotient. In these coordinates the
maximal source map is
\begin{equation}
\label{eq:m2-universal-source-map}
 (E,\alpha,D)\longmapsto
       (E,\alpha,D\widehat Z(E,\alpha)).
\end{equation}
Its derivative in $D$ is surjective by the tangent-map calculation
in Lemma~\ref{lem:positive-projection}, applied to the positive
$(n-a)\times(r+2)$ matrix $\widehat Z$ and the positive $r$-plane
$D$. For $r=0$, both residual Grassmannians are points, and the
same conclusion holds. Thus \eqref{eq:m2-universal-source-map}
is a submersion.

Proposition~\ref{prop:m2-maximal-lift} supplies such a positive
maximal-cell preimage for every point of $\mathcal A_N$. The submersion
theorem applied to \eqref{eq:m2-universal-source-map} makes
its image a neighborhood in $\mathcal I_N$. This proves
openness of $\mathcal A_N$.
Finally, Proposition~\ref{prop:m2-transversality} says precisely
that an arbitrary infinitesimal variation of $E$ can be lifted
inside the incidence stratum; hence $p|_{\mathcal A_N}$ is a
submersion. The local coordinates above give the same conclusion.
\end{proof}

\begin{theorem}[The \texorpdfstring{$m=2$}{m=2} amplituhedron]
\label{thm:m2-closed-ball}
For every strictly positive external matrix $Z$,
$\mathcal A_{n,k,2}(Z)$ is homeomorphic to a closed ball of
dimension $2k$. The family over positive external planes is
locally topologically trivial by homeomorphisms preserving
the Lam strata.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:m2-whitney} and submersiveness of $\rho$, the
$\mathcal I_N$ form a Whitney stratification of $\mathcal I$.
The strata $\mathcal A_N$ are open and closed subsets of these
strata by Lemma~\ref{lem:m2-incidence-open}. Their Whitney A
and B conditions therefore restrict from those of the
incidence strata. Their frontier is exactly
\begin{equation}
\label{eq:m2-total-frontier}
 \overline{\mathcal A_N}^{\,\mathcal A}
 =\coprod_{N'\leq N}\mathcal A_{N'}.
\end{equation}
Containment from left to right follows from the ambient
pattern closure. The reverse containment holds already
with $E$ fixed by \eqref{eq:m2-lam-frontier}. Each
$\mathcal A_N$ is connected: by
\eqref{eq:m2-maximal-image}, $\mathcal A_N$ is the continuous
image of $P\times\Pi_{N^{\uparrow k},>0}$, whose two factors
are connected. Thus this is a finite Whitney stratification
of the closed subset $\mathcal A\subset\mathcal I$.

The restriction $p:\mathcal A\to P$ is proper. For a compact
$K\subset P$, the positive external planes admit continuous
normalized frames: the first maximal-minor chart contains all
of $P$. Hence $p^{-1}(K)$ is the continuous image of the
compact space $K\times X$ under the twistor map. It is compact.
The map $p$ is smooth on the ambient incidence manifold,
and its restriction to each $\mathcal A_N$ is a submersion
by Lemma~\ref{lem:m2-incidence-open}.

Mather's first isotopy lemma \cite[Proposition~11.1]{Mather}
states that a smooth ambient
map restricted properly to a closed Whitney-stratified set,
submersively on each stratum, is locally topologically
trivial by stratum-preserving homeomorphisms. Applying it to $p$
gives the stated local triviality.

The positive Grassmannian $P$ is connected, so all these
fibers are homeomorphic. The ordinary-path spectral model of Proposition~\ref{prop:spectral-model}
has a closed $2k$-ball as its amplituhedron. Transporting
this fiber through local trivializations proves the claim
for every positive external plane, and hence for every
strictly positive external matrix.
\end{proof}

\begin{corollary}[The top stratum]
\label{cor:m2-top-interior}
For every positive $E$, the top Lam stratum is the
intrinsic interior of the closed ball $\mathcal A(E)$ and is
homeomorphic to $\mathbb R^{2k}$.
\end{corollary}

\begin{proof}
For the top pattern there are no loops or nontrivial blocks,
so Proposition~\ref{prop:m2-maximal-lift} identifies its image
with that of the positive source Grassmannian. In the spectral
model of Proposition~\ref{prop:spectral-model}, the graph-chart
construction projects this positive source locus to an open set
$O\subset\mathbb R^{2k}$
with compact closure equal to the closed amplituhedron. It
also gives a continuous flow on the target chart for which
$f_t(\overline O)\subset O$ whenever $t>0$. If a point of
$\overline O$ is interior, a sufficiently small negative
flow time keeps it in $\overline O$, and the corresponding
positive time puts it in $O$. Thus $O$ is exactly the
interior. This argument uses the explicit projected flow
in Proposition~\ref{prop:spectral-model}.

The stratum-preserving trivializations of
Theorem~\ref{thm:m2-closed-ball} identify each top stratum
with that one. A homeomorphism of closed balls preserves
their intrinsic interior, for instance by invariance of
domain in local charts. The conclusion follows. For
residual rank zero, used below, the corresponding assertion
is the convention that the unique point is the interior of
a zero-dimensional ball.
\end{proof}

\subsection{Open Lam strata}

\begin{theorem}[Open Lam strata]
\label{thm:m2-open-strata}
Let $N$ be any feasible rank-two positroid pattern and let
$E$ be any strictly positive external plane. With
$a,b,r$ as in \eqref{eq:m2-pattern-counts},
\[
 \mathcal A_N(E)\ \cong\ \mathbb R^{b+2r}
 =\mathbb R^{2k-2|L|-b}.
\]
In particular every open Lam stratum is an open ball
of its prescribed dimension.
\end{theorem}

\begin{proof}
Fix the cut and deletion order of
Lemma~\ref{lem:m2-compression} once for the entire pattern.
Its positive line parameters range over the whole orthant
$U=(\mathbb R_{>0})^b$. For any $\alpha\in U$, choose
a positive residual source and perform the inverse
insertions. Equation \eqref{eq:m2-max-source-product} gives a
source in the maximal open cell for the original pattern.
Its image belongs to $\mathcal A_N(E)$ by Lam's image-stratum
statement. Thus every
$\alpha$ occurs for the fixed external datum.

Let $J(\alpha):\mathbb R^{n-a}\to\mathbb R^n$ be the linear
map reversing all twistor row deletions and prefix signs.
At a positive-line insertion it inserts the deleted row
as the prescribed negative positive multiple of its
neighbor; at a loop insertion it inserts a zero row.
This map is injective, depends smoothly on $\alpha$, and
has image $F(\alpha)^\perp$. Define
\begin{equation}
\label{eq:m2-global-compressed-plane}
 \widehat E(\alpha)
 =J(\alpha)^{-1}\bigl(E\cap F(\alpha)^\perp\bigr)
 \subset\mathbb R^{n-a}.
\end{equation}
The restriction of the external map to $F(\alpha)$ is
injective, because $F(\alpha)$ is contained in a source
constructed by \eqref{eq:m2-max-source-product}. It follows
that $E\cap F(\alpha)^\perp$ has dimension $k+2-a=r+2$.
This constant-rank construction is smooth in $\alpha$.
The positive quotient-minor formula
\eqref{eq:m2-external-deletion-minor}, applied at every
step, says that
\[
 \widehat E(\alpha)\in\operatorname{Gr}_{>0}(r+2,n-a).
\]
Thus \eqref{eq:m2-global-compressed-plane} defines a global
smooth map to the lower positive external Grassmannian.

If $r=0$, the residual source Grassmannian is a point and its
unique twistor plane is $\widehat E(\alpha)$. Compression and
reinsertion therefore identify $\mathcal A_N(E)$ with
$U=(\R_{>0})^b\cong\R^b$, which has dimension $b+2r$.
We henceforth assume $r>0$.

Write $\mathcal A_{\mathrm{top}}(\widehat E)$ for the lower
top Lam stratum. Complete compression and its explicit
inverse give a homeomorphism
\begin{equation}
\label{eq:m2-open-stratum-pullback}
 \mathcal A_N(E)\longrightarrow
 \left\{(\alpha,\widehat R):\alpha\in U,
       \widehat R\in\mathcal A_{\mathrm{top}}
                       (\widehat E(\alpha))\right\}.
\end{equation}
Here $R$ recovers its line ratios intrinsically and its
residual frame by row deletion; conversely
$R=J(\alpha)\widehat R$. These operations are continuous
and independent of the chosen two-column frame. The
residual pattern is top precisely because compression
removed all the original loops and maximal parallel
blocks. Conversely a residual top point has a positive
source lift by Proposition~\ref{prop:m2-maximal-lift};
inverse insertion puts that source in the original
maximal cell, giving a point of $\mathcal A_N(E)$. This proves
both directions and the exact image in
\eqref{eq:m2-open-stratum-pullback}.

It remains to globalize the varying lower fiber.
Use logarithmic coordinates $u_i=\log\alpha_i$ on $U$,
and pull back the \emph{whole closed} lower universal
family along the smooth map
$u\mapsto\widehat E(e^u)$. Denote the pullback by
$q:\mathcal B\to\mathbb R^b$.
Its ambient pullback incidence space is smooth, since the
ambient lower incidence projection is a submersion.
It inherits the pulled-back Whitney stratification:
the graph of the parameter map is transverse to every
stratum, because the lower universal projection is
submersive on that stratum. Transverse intersection
preserves Whitney A and B. The total pullback is closed
and $q$ is proper. Indeed, above a compact parameter set
its image in the lower external base is compact, and
the pullback is closed inside the product of that
compact set with the compact inverse image in the lower
family. Projection to $\mathbb R^b$ is submersive on
every pulled-back stratum.

The compatible control data in the first isotopy lemma give controlled
lifts $V_i$ of the coordinate fields $\partial/\partial u_i$.
Their flows $\Phi_i^t$ preserve all strata and satisfy
\[
 q(\Phi_i^t z)=q(z)+t e_i.
\]
These flows exist for all real times. Otherwise a
maximal finite trajectory would lie over a compact line
segment; properness confines it to a compact subset,
and the continuation property of controlled flows
extends it, a contradiction. This is the global
Euclidean-base construction of
\cite[Corollaries~10.2--10.3]{Mather}.

Let $\mathcal B_0=q^{-1}(0)$. The formulas
\begin{align*}
 H:\mathcal B_0\times\mathbb R^b&\longrightarrow\mathcal B,
 &H(x,u)&=\Phi_b^{u_b}\circ\cdots\circ\Phi_1^{u_1}(x),\\
 H^{-1}(z)&=
 \bigl(\Phi_1^{-u_1}\circ\cdots\circ\Phi_b^{-u_b}(z),u\bigr),
 &&u=q(z),
\end{align*}
are continuous inverses. Each flow changes only its own
base coordinate, so the second expression lands in
$\mathcal B_0$. The reverse order makes the compositions
cancel. These maps preserve every stratum.

Restricting this global product to the lower top
stratum and using Corollary~\ref{cor:m2-top-interior}
identifies the right-hand side of
\eqref{eq:m2-open-stratum-pullback} with
\[
 \mathbb R^b\times\mathcal A_{\mathrm{top}}
                     (\widehat E(1,\ldots,1))
 \cong\mathbb R^b\times\mathbb R^{2r}.
\]
For $b=0$, the parameter space is a point and the same formula
holds with the identity in place of the parameter flows.
\end{proof}

\section{External data of corank three}\label{sec:corank3}

Throughout this section, $k\geq1$, $m\geq2$ is even,
$d=k+m$, and $n=d+3$. We construct a positivity-improving
operator for every positive $n\times d$ external matrix. The
construction begins with its alternating dual three-plane.

\subsection{A balanced operator on a positive three-plane}

All indices in the next two lemmas are read modulo $n$.
The cyclic ordering of three indices has positive sign, so
cyclically ordered triples of distinct rows of a positive
three-plane have positive determinant.

\begin{lemma}[Affine normalization]\label{lem:corank3-affine}
Let $n\geq4$, and let $P\in\Gr_{>0}(3,n)$ be represented as
a column space. There are a positive diagonal matrix
$L=\diag(q_1,\ldots,q_n)$ and an $n\times3$ matrix $R_0$
with rows
\[
 r_i^0=(1,x_i,y_i)
\]
such that every ordered three-row minor of $R_0$ is positive
and $P=\col(LR_0)$. These matrices can be chosen smoothly
as $P$ varies in the positive Grassmannian.
\end{lemma}
\begin{proof}
Choose the unique frame $\widehat R$ of $P$ whose first
three rows form $I_3$. Indeed, the leading three-row minor
of every positive frame is positive, so multiplication on
the right by its inverse preserves positivity and produces
this frame. Its entries are smooth Grassmannian chart
coordinates. Denote its rows by $\widehat r_i$ and define
the linear functional
\begin{equation}\label{eq:corank3-positive-functional}
 \ell(v)=\sum_{j=1}^n
       \det(\widehat r_j,\widehat r_{j+1},v),
 \qquad \widehat r_{n+1}=\widehat r_1.
\end{equation}
For each $i$, every summand of $q_i:=\ell(\widehat r_i)$
is zero if a row is repeated, and is positive otherwise.
For example, the wraparound triple $(n,1,i)$ with
$1<i<n$ is a cyclic permutation of $(1,i,n)$, and its
determinant is positive. The same reasoning applies to
every edge. There is at least one edge not incident to
$i$, so $q_i>0$.

Write $\ell(v)=vh$ for a column vector $h\in\R^3$.
Then $q=\widehat Rh$, and the normalization of the first
three rows gives $h=(q_1,q_2,q_3)^T$. In particular
$h_1>0$. Let
\[
 B=(h,e_2,e_3),\qquad R=\widehat RB,
 \qquad L=\diag(q_1,\ldots,q_n),\qquad R_0=L^{-1}R.
\]
The determinant of $B$ is $h_1>0$, and its first column
is $h$. Thus $R$ has positive ordered three-row minors
and first column $q$. Positive row scaling by $L^{-1}$
makes the first column the all-ones vector
$\one=(1,\ldots,1)^T\in\R^n$ and preserves positivity. This proves the assertion. All operations
are smooth, and all divisors are strictly positive.
\end{proof}

\begin{lemma}[A symmetric cyclic realization]
\label{lem:corank3-balance}
Let $n\geq4$, and let $R_0$ be as in
Lemma~\ref{lem:corank3-affine}. There is a real symmetric
cyclic tridiagonal matrix $H$, with positive entries at
every cyclic neighboring pair, and a positive diagonal
matrix $D_0$ such that
\[
 H(D_0^{-1}R_0)=(D_0^{-1}R_0)\Lambda,
 \qquad \spec\Lambda=\{1,0,0\}.
\]
The eigenvalues of $H$ are $1$, two zeros, and $n-3$
strictly negative numbers. In particular,
$\col(D_0^{-1}R_0)$ is its highest three-dimensional
spectral subspace.
\end{lemma}
\begin{proof}
Set
\begin{equation}\label{eq:corank3-barycenter}
 p=\frac1n\sum_{j=1}^n r_j^0,
 \qquad
 E_i=\det(r_i^0,r_{i+1}^0,p),
 \qquad
 T_i=\det(r_{i-1}^0,r_i^0,r_{i+1}^0).
\end{equation}
The first coordinate of $p$ is one. Each $T_i$ is a
positive ordered minor after a cyclic permutation.
Also
\[
 E_i=\frac1n\sum_{j=1}^n
       \det(r_i^0,r_{i+1}^0,r_j^0)>0,
\]
because the nonzero terms are positive and at least one
term is nonzero. Define
\begin{equation}\label{eq:corank3-coefficients}
 a_i=\frac{E_i}{T_i},\qquad
 b_i=\frac{E_{i-1}}{T_i},\qquad
 c_i=1-a_i-b_i.
\end{equation}
Cramer's rule in the basis
$(r_{i-1}^0,r_i^0,r_{i+1}^0)$ gives
\begin{equation}\label{eq:corank3-barycentric-identity}
 a_i r_{i-1}^0+c_i r_i^0+b_i r_{i+1}^0=p.
\end{equation}
Indeed, the coefficients of the first and third rows
are respectively
\[
 \frac{\det(p,r_i^0,r_{i+1}^0)}{T_i}
      =\frac{E_i}{T_i},\qquad
 \frac{\det(r_{i-1}^0,r_i^0,p)}{T_i}
      =\frac{E_{i-1}}{T_i},
\]
and the first coordinate forces their sum with the
middle coefficient to be one.

Let $Q_0$ be the cyclic tridiagonal matrix defined by
\begin{equation}\label{eq:corank3-Q0}
 (Q_0)_{i,i-1}=a_i,\qquad (Q_0)_{ii}=c_i,
 \qquad (Q_0)_{i,i+1}=b_i,
\end{equation}
with all other entries zero. The two off-diagonal coefficients are
positive. Put $\Lambda=e_1p$. Then
\begin{equation}\label{eq:corank3-invariance}
 Q_0R_0=R_0\Lambda.
\end{equation}
Here $R_0e_1=\one$, so the right-hand side has every
row equal to $p$. Since $pe_1=1$, the matrix
$\Lambda$ satisfies $\Lambda^2=\Lambda$ and has rank
one. Its eigenvalues are therefore $1,0,0$.

The required diagonal weights are explicit:
\begin{equation}\label{eq:corank3-weights}
 \delta_i^2=\frac{E_{i-1}E_i}{T_i},\qquad
 \delta_i>0,\qquad D_0=\diag(\delta_1,\ldots,\delta_n).
\end{equation}
For every cyclic edge, including the edge from $n$ to
$1$, one has
\begin{align*}
 b_i\delta_{i+1}^2
 &=\frac{E_{i-1}}{T_i}
   \frac{E_iE_{i+1}}{T_{i+1}}\\
 &=\frac{E_{i+1}}{T_{i+1}}
   \frac{E_{i-1}E_i}{T_i}
 =a_{i+1}\delta_i^2.
\end{align*}
Consequently
\begin{equation}\label{eq:corank3-detailed-balance}
 Q_0D_0^2=D_0^2Q_0^T,
 \qquad H=D_0^{-1}Q_0D_0=H^T.
\end{equation}
The cyclic neighboring entries of $H$ are positive.
Putting $R'=D_0^{-1}R_0$ in
\eqref{eq:corank3-invariance} gives $HR'=R'\Lambda$.
All ordered three-row minors of $R'$ remain positive.

It remains to locate this invariant three-plane in
the full spectrum. The third additive compound
$H^{[3]}$ is irreducible Metzler by
Lemma~\ref{lem:compound-positivity}; its corner sign
is positive because $(-1)^{3-1}=1$. If $v_1,v_2,v_3$
are the columns of $R'$, their wedge has all its
coordinates positive and satisfies
\[
 H^{[3]}(v_1\wedge v_2\wedge v_3)
 =\tr(\Lambda)(v_1\wedge v_2\wedge v_3)
 =v_1\wedge v_2\wedge v_3.
\]
Perron--Frobenius applied to $e^{tH^{[3]}}$, $t>0$,
shows that $1$ is the largest eigenvalue of $H^{[3]}$
and is simple. On the other hand, $H$ is symmetric
and its restriction to $\col R'$ already has one
eigenvalue $1$ and two eigenvalues $0$. Any additional
positive eigenvalue $\lambda$ would give the compound
eigenvalue $1+\lambda+0>1$. Any additional zero
eigenvector would give more than one independent
wedge of eigenvalue $1$, by wedging an eigenvector
of eigenvalue $1$ with two independent zero
eigenvectors. Both conclusions contradict the
Perron assertion. Every remaining eigenvalue of
$H$ is therefore strictly negative.
\end{proof}

\subsection{The positivity-improving external flow}

\begin{proposition}\label{prop:corank3-operator}
Let $Z$ be a positive $n\times d$ matrix, where
$d=n-3=k+m$ and $m\geq2$ is even. There are a
positive diagonal matrix $D$ and a symmetric matrix
$S$ with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E=\col(DZ)$ is the highest $d$-dimensional
spectral subspace of $S$, and all the eigenvalues
of $S|_E$ are positive. The remaining eigenvalues
are $0,0,-1$.
\item Every ordered $k$-minor and every ordered
$d$-minor of $e^{tS}$ is positive for $t>0$.
\item If $\mu_1\geq\cdots\geq\mu_n$ are the
eigenvalues of $S$, then $\mu_k>\mu_{k+1}$ and
its highest $k$-dimensional spectral subspace
$F$ is positive.
\end{enumerate}
The corresponding generator acting on row
representatives for the original external data is
$J=D^{-1}SD$, and $J\col Z\subset\col Z$.
\end{proposition}
\begin{proof}
Put $K=\ker Z^T$. Alternating orthogonal duality
\eqref{eq:alternating-dual} makes $P=A_nK$ a positive
three-plane. Apply Lemma~\ref{lem:corank3-affine}
and write $P=\col R$, with $R=LR_0$. Use the
matrices $Q_0,D_0,H,\Lambda$ constructed in
Lemma~\ref{lem:corank3-balance}, and put
\begin{equation}\label{eq:corank3-unscaled-data}
 Q=LQ_0L^{-1},\qquad D=LD_0.
\end{equation}
The diagonal factors commute, and hence
\begin{equation}\label{eq:corank3-unscaled-identities}
 QR=R\Lambda,\qquad
 D^{-1}QD=H,\qquad
 D^{-1}R=D_0^{-1}R_0=R'.
\end{equation}
In particular $QD^2=D^2Q^T$. Define
\begin{equation}\label{eq:corank3-SJ}
 S=-A_nHA_n,
 \qquad
 J=(-A_nQA_n)^T=D^{-1}SD.
\end{equation}
The matrix $S$ is symmetric. The transpose in the
definition of $J$ is determined by the row
convention: since $K=\col(A_nR)$,
\[
 J^T(A_nR)=-A_nQA_n(A_nR)=-A_nQR=-(A_nR)\Lambda.
\]
Thus $J^TK\subset K$, which implies
$J(K^\perp)\subset K^\perp$, or
$J\col Z\subset\col Z$.

Let $Z'=DZ$. Positive diagonal scaling preserves
the positivity of every ordered maximal minor of
$Z$. Moreover
\begin{equation}\label{eq:corank3-bottom-space}
 \ker(Z')^T=D^{-1}K=\col(A_nR').
\end{equation}
The equality $HR'=R'\Lambda$ gives
$S(A_nR')=-(A_nR')\Lambda$. By the complete spectral
description of $H$ in
Lemma~\ref{lem:corank3-balance}, the space in
\eqref{eq:corank3-bottom-space} is the whole
nonpositive spectral subspace of $S$, with
eigenvalues $-1,0,0$. Its orthogonal complement
$E=\col Z'$ is the highest $d$-dimensional
spectral subspace, with strictly positive
eigenvalues. This proves \textup{(i)}.

For $1\leq i<n$, the neighboring entry
$S_{i,i+1}$ is positive, because adjacent entries
of the alternating diagonal $A_n$ have opposite
signs. The corner entry $S_{1n}$ has sign
$(-1)^n$ and positive absolute value. Since
$n=k+m+3$ and $m$ is even,
\begin{equation}\label{eq:corank3-parity}
 (-1)^n=(-1)^{k-1}=(-1)^{d-1}.
\end{equation}
The assumptions of
Lemma~\ref{lem:compound-positivity} therefore hold
for $S$ in both ranks $k$ and $d$. This proves
\textup{(ii)}, and the spectral conclusion of
that lemma in rank $k$ proves \textup{(iii)}.

Finally, the positive source rescaling
$C'=CD^{-1}$ preserves the image, since
\begin{equation}\label{eq:corank3-source-rescaling}
 C'Z'=CD^{-1}DZ=CZ,
 \qquad
 Ce^{tJ}D^{-1}=C'e^{tS}.
\end{equation}
It bijects both the nonnegative and the positive
Grassmannians to themselves. Thus the symmetric
flow for $Z'$ and the row flow for $Z$ describe
the same target dynamics in these coordinates.
\end{proof}

\subsection{One chart for the complete closed image}

\begin{proof}[Proof of Theorem~\ref{thm:main-corank3}]
Use $D,S,Z'=DZ,E,F$ from
Proposition~\ref{prop:corank3-operator}. Equation
\eqref{eq:corank3-source-rescaling} gives
$\A_{n,k,m}(Z)=\A_{n,k,m}(Z')$, with the same
equality for the positive-source images.

Choose an orthonormal eigenbasis
$u_1,\ldots,u_n$ for $S$, ordered so that the
corresponding eigenvalues satisfy
$\mu_1\geq\cdots\geq\mu_n$. The first $k$
vectors span $F$, and the first $d$ vectors span
$E$. Orient
$U_F=(u_1,\ldots,u_k)$ so that all of its
ordered $k$-row minors are positive. Complete it
to
\[
 U=(U_F,U_G,U_K),\qquad
 U_G=(u_{k+1},\ldots,u_d),\qquad
 U_K=(u_{d+1},u_{d+2},u_n).
\]
For every nonnegative source representative $C$,
Cauchy--Binet gives
\begin{equation}\label{eq:corank3-global-chart}
 \det(CU_F)=
 \sum_{|I|=k}\Delta_I(C)\Delta_I(U_F)>0.
\end{equation}
The nonnegative minors of $C$ are not all zero,
whereas every minor of $U_F$ is strictly positive.
Thus the entire nonnegative Grassmannian lies
in the graph chart over $F$. Its normalized
representatives in this eigenbasis have the
form
\begin{equation}\label{eq:corank3-source-graph}
 (CU_F)^{-1}CU=(I_k,X,W),
 \qquad X\in\Mat_{k\times m}(\R),\quad
 W\in\Mat_{k\times3}(\R).
\end{equation}

Write $U_E=(U_F,U_G)$. Since $Z'$ and $U_E$
span the same $d$-plane, there is an invertible
$d\times d$ matrix $T$ such that $Z'=U_ET$.
Equation~\eqref{eq:corank3-source-graph} yields
\begin{equation}\label{eq:corank3-target-graph}
 CZ'=(CU_F)(I_k,X)T.
\end{equation}
In particular, this matrix has rank $k$ at
every source point. After the target coordinate
change by $T^{-1}$, the entire image lies in
the usual graph chart of $\Gr(k,d)$ and its
graph coordinate is exactly $X$; the three
columns of $W$ are discarded.

Let $K_Z\subset\Mat_{k\times m}(\R)$ be the
complete target image in this chart, and let
$P_Z$ be the image of $\Gr_{>0}(k,n)$. The
graph-coordinate map is continuous on the
compact nonnegative Grassmannian by
\eqref{eq:corank3-global-chart}. Hence $K_Z$
is compact and bounded. The strictly positive
Grassmannian is open in the ambient
Grassmannian. In source graph coordinates
the target map is the coordinate projection
$(X,W)\mapsto X$, so $P_Z$ is open in
$\Mat_{k\times m}(\R)$. It contains the
origin, because $F$ is strictly positive and
has source graph coordinates $(X,W)=(0,0)$.

The right action by $e^{tS}$ gives the source
graph flow
\[
 X_{ab}\longmapsto
 e^{t(\mu_{k+b}-\mu_a)}X_{ab},
 \qquad 1\leq a\leq k,\quad1\leq b\leq m.
\]
Indeed, in the eigenbasis the first $k$
columns are multiplied by
$\diag(e^{t\mu_1},\ldots,e^{t\mu_k})$;
renormalizing these columns to $I_k$ gives
the displayed formula. It depends only on $X$ and induces a
well-defined flow $f_t$ of the whole target chart.
Every exponent is negative, since
\[
 \mu_a-\mu_{k+b}\geq\mu_k-\mu_{k+1}>0.
\]

For $t>0$, every ordered $k$-minor of
$e^{tS}$ is positive. Another application of
Cauchy--Binet shows that right multiplication
by $e^{tS}$ sends each nonnegative source
plane into the positive Grassmannian. Thus
\begin{equation}\label{eq:corank3-strict-entry}
 f_t(K_Z)\subset P_Z\qquad(t>0).
\end{equation}
As $t\downarrow0$, this also gives
$K_Z=\overline{P_Z}$. Since $P_Z$ is open,
$P_Z\subset\Int K_Z$. Conversely, if
$x\in\Int K_Z$, continuity at $t=0$ gives
$f_{-t}(x)\in K_Z$ for all sufficiently small
positive $t$. Applying
\eqref{eq:corank3-strict-entry} to that point
gives $x\in P_Z$. Therefore
\begin{equation}\label{eq:corank3-positive-interior}
 P_Z=\Int K_Z.
\end{equation}

The compact set $K_Z$ contains the origin
in its interior, and its positive-time
image under the diagonal contraction $f_t$
is contained in that interior. Applying
Lemma~\ref{lem:flow-ball} with dimension
$km$ proves that $(K_Z,P_Z)$ is homeomorphic
to $(\overline B^{km},B^{km})$. The target
Grassmannian chart is an ambient
homeomorphism, so it carries this assertion
to the original amplituhedron and its
ambient interior. In particular, its
boundary is homeomorphic to $S^{km-1}$.
\end{proof}

\subsection{Continuous external parameters}

\begin{corollary}\label{cor:corank3-family}
Let $\mathcal Z^+_{n,d}$ be the open set of
real $n\times d$ matrices with positive
ordered maximal minors, where $n=d+3$ and
$d=k+m$ with $k\geq1$ and $m\geq2$ even.
Set
\[
 \mathcal A=\{(Z,Y):Z\in\mathcal Z^+_{n,d},\quad
                    Y\in\A_{n,k,m}(Z)\}.
\]
The projection $\mathcal A\to\mathcal Z^+_{n,d}$
is locally topologically trivial with fiber
$\overline B^{km}$. The local trivializations
simultaneously identify the positive-source
images with $B^{km}$ and the boundaries with
$S^{km-1}$.
\end{corollary}
\begin{proof}
Fix $Z_0\in\mathcal Z^+_{n,d}$.

\emph{Continuous linear data.}
The alternating kernel $A_n\ker Z^T$ varies
smoothly with $Z$. Its frame with first
three rows $I_3$ is smooth: it can be found
by solving the orthogonality equations
against $A_nZ$ using the invertible last
$d\times d$ row block of $A_nZ$. The
normalization in
Lemma~\ref{lem:corank3-affine} is given by
the explicit functional
\eqref{eq:corank3-positive-functional} and
the matrix $(h,e_2,e_3)$ with determinant
$h_1>0$. Thus the matrices
$L_Z,D_{0,Z},D_Z,Q_Z,H_Z,S_Z$ constructed
above vary smoothly near $Z_0$; their
formulas only use determinants, division
by positive numbers, and positive square
roots.

Let $F_Z$ and $E_Z$ be the highest $k$- and
$d$-dimensional spectral subspaces of
$S_Z$, and put $G_Z=E_Z\cap F_Z^\perp$.
The gaps at $k$ and $d$ are strict at
every parameter by
Proposition~\ref{prop:corank3-operator}.
On a sufficiently small neighborhood of
$Z_0$, the orthogonal spectral projectors
onto $F_Z$ and $E_Z$ are smooth. For
example, the formula
\[
 \frac{1}{2\pi\mathrm i}
 \int_\Gamma(zI-S_Z)^{-1}\,dz
\]
where $\mathrm i^2=-1$ and $\Gamma$ is a fixed positively oriented
closed contour in the complex plane enclosing the selected spectral cluster
and excluding the remaining eigenvalues, gives the projector and its
smooth dependence.
Projecting reference bases at $Z_0$ and
applying Gram--Schmidt gives continuous
orthonormal frames $U_{F,Z},U_{G,Z},U_{K,Z}$
of $F_Z,G_Z,E_Z^\perp$, respectively.
Orient $U_{F,Z}$ positively at $Z_0$;
this orientation remains positive after
shrinking the neighborhood. Spectral projectors remain smooth
across eigenvalue crossings within the selected clusters.

In these frames let
\[
 A_Z=U_{F,Z}^TS_ZU_{F,Z},\qquad
 B_Z=U_{G,Z}^TS_ZU_{G,Z}.
\]
Both matrices are symmetric. The induced
target graph flow is now
\begin{equation}\label{eq:corank3-family-flow}
 f_Z(t)X=e^{-tA_Z}Xe^{tB_Z},
 \qquad
 \mathcal L_Z(X)=-A_ZX+XB_Z.
\end{equation}
The generator $\mathcal L_Z$ is self-adjoint for
the Frobenius inner product. Take a
small compact closed Euclidean ball
$\mathcal B$ around $Z_0$ contained in
the parameter neighborhood. Write $\lambda_{\min}$ and
$\lambda_{\max}$ for the smallest and largest eigenvalues.
Continuity of the eigenvalues and the strict gap
give a number $\gamma>0$ such that
\begin{equation}\label{eq:corank3-uniform-gap}
 \lambda_{\min}(A_Z)-\lambda_{\max}(B_Z)
 \geq\gamma\qquad(Z\in\mathcal B).
\end{equation}
It follows that
\begin{equation}\label{eq:corank3-uniform-contraction}
 \langle X,\mathcal L_Z(X)\rangle
 \leq-\gamma\|X\|^2,\qquad
 \|f_Z(t)X\|\leq e^{-\gamma t}\|X\|
 \quad(t\geq0),
\end{equation}
and backward flow satisfies
$\|f_Z(-t)X\|\geq e^{\gamma t}\|X\|$.
All norms here are Frobenius norms.

\emph{Closed and open total images.}
For the fixed compact source
$\Gr_{\geq0}(k,n)$, define
\begin{equation}\label{eq:corank3-family-chart}
 \Phi(Z,C)=(CU_{F,Z})^{-1}CU_{G,Z}.
\end{equation}
This expression is independent of the
matrix representative of $C$ and is
continuous. The denominator is invertible
at every nonnegative source point by
Cauchy--Binet, exactly as in
\eqref{eq:corank3-global-chart}. Let
$K_Z=\Phi(Z,\Gr_{\geq0}(k,n))$ and
$P_Z=\Phi(Z,\Gr_{>0}(k,n))$. Over
$\mathcal B$, the total graph image
\[
 \mathcal K_{\mathcal B}
 =\{(Z,X):Z\in\mathcal B,\ X\in K_Z\}
\]
is the continuous image of a compact
product and hence is compact and closed.
In particular, the sets $K_Z$ have a
common bound $\|X\|\leq M$.

The total strict image
\[
 \mathcal P_{\mathcal B}
 =\{(Z,X):Z\in\mathcal B,\ X\in P_Z\}
\]
is relatively open in
$\mathcal B\times\Mat_{k\times m}(\R)$.
To see this, concatenate the continuous
orthonormal frames into
$U_Z=(U_{F,Z},U_{G,Z},U_{K,Z})$.
The condition
\[
 \row\bigl((I_k,X,W)U_Z^T\bigr)
       \in\Gr_{>0}(k,n)
\]
defines an open subset of the product
of parameter space and the two matrix
spaces for $(X,W)$. Its projection
$(Z,X,W)\mapsto(Z,X)$ is open, and is
exactly the total strict image. Every
$(Z,0)$ belongs to this image because
$F_Z$ is positive. Compactness of
$\mathcal B$ therefore gives a common
$\eps>0$ such that the closed ball of
radius $2\eps$ lies in every $P_Z$.
Enlarge $M$ if necessary so that
$M>2\eps$.

For each parameter, the previous proof
gives
\begin{equation}\label{eq:corank3-family-entry}
 P_Z=\Int K_Z,\qquad
 f_Z(t)K_Z\subset P_Z\quad(t>0).
\end{equation}
These assertions are unchanged by the
orthogonal block frames used in
\eqref{eq:corank3-family-flow}.

\emph{A jointly continuous boundary time.}
Let $\Sigma_\eps$ be the sphere of
radius $\eps$ in $\Mat_{k\times m}(\R)$.
For $u\in\Sigma_\eps$, put
\begin{equation}\label{eq:corank3-family-exit}
 \tau(Z,u)=\sup\{t\geq0:
                  f_Z(-t)u\in K_Z\}.
\end{equation}
The allowed times form a closed interval
$[0,\tau(Z,u)]$. Indeed, if a time is
allowed, every smaller nonnegative time
is allowed by forward invariance; the
endpoint is included by closedness. The
common interior ball and the uniform
backward growth give
\begin{equation}\label{eq:corank3-family-exit-bound}
 0<\tau(Z,u)\leq
 \gamma^{-1}\log(M/\eps).
\end{equation}
Every earlier point of the backward
orbit is interior by
\eqref{eq:corank3-family-entry}; the
endpoint is on the boundary, since
otherwise the backward orbit could be
continued inside $K_Z$.

The function $\tau$ is jointly
continuous. Fix $(Z,u)$ and take
$0<\eta<\tau(Z,u)$. The point
\[
 \bigl(Z,f_Z(-\tau(Z,u)+\eta)u\bigr)
\]
lies in the open set
$\mathcal P_{\mathcal B}$, whereas
\[
 \bigl(Z,f_Z(-\tau(Z,u)-\eta)u\bigr)
\]
lies outside the closed set
$\mathcal K_{\mathcal B}$. By continuous
dependence of the flow, these properties
persist for nearby $(Z',u')$, with the
two fixed times $\tau(Z,u)-\eta$ and
$\tau(Z,u)+\eta$. The interval property
then places $\tau(Z',u')$ between these
two numbers. This proves joint
continuity, including at the boundary
of $\mathcal B$ in the relative
topology.

\emph{The local product.}
Write a nonzero point of the closed unit
ball in $\R^{km}=\Mat_{k\times m}(\R)$
as $r\omega$, where $0<r\leq1$ and
$\|\omega\|=1$. Define
\begin{equation}\label{eq:corank3-family-homeomorphism}
 h_Z(r\omega)=
 f_Z\bigl(-\tau(Z,\eps\omega)-\log r\bigr)
                (\eps\omega),\qquad h_Z(0)=0.
\end{equation}
This is continuous for $r>0$. If $T_*$
is the upper bound in
\eqref{eq:corank3-family-exit-bound}, then
for $r\leq e^{-T_*}$ the time in
\eqref{eq:corank3-family-homeomorphism}
is nonnegative, and
\[
 \|h_Z(r\omega)\|
 \leq\eps e^{\gamma T_*}r^\gamma.
\]
Hence continuity at zero holds uniformly
in $Z$ and $\omega$.

Every nonzero orbit meets
$\Sigma_\eps$ exactly once, because its
norm strictly decreases from infinity
to zero with forward time, by
\eqref{eq:corank3-uniform-contraction}
and its backward version. It also
meets the boundary of $K_Z$ exactly
once, at the time in
\eqref{eq:corank3-family-exit}. Thus
$h_Z$ is a bijection from
$\overline B^{km}$ to $K_Z$, taking
the unit sphere onto $\partial K_Z$
and the open ball onto $P_Z$. It
follows that
\[
 (Z,v)\longmapsto(Z,h_Z(v))
\]
is a continuous bijection from the
compact space
$\mathcal B\times\overline B^{km}$
onto the Hausdorff space
$\mathcal K_{\mathcal B}$. It is
therefore a homeomorphism.

To return to the original target
Grassmannian, set
\[
 U_{E,Z}=(U_{F,Z},U_{G,Z}),\qquad
 T_Z=U_{E,Z}^TD_ZZ.
\]
The matrix $T_Z$ is continuous and
invertible, and $D_ZZ=U_{E,Z}T_Z$.
The chart
\[
 X\longmapsto\row\bigl((I_k,X)T_Z\bigr)
\]
therefore identifies $K_Z$ with
$\A_{n,k,m}(Z)$ continuously in $Z$,
with continuous inverse on the total
graph family. Composing this chart
with the preceding product
homeomorphism and restricting to the
interior of $\mathcal B$ proves the
corollary.
\end{proof}

\section{Convex sections and the topology for \texorpdfstring{$m=3,4$}{m=3,4}}
\label{sec:sections-topology}

Throughout this section, \(k\geq 1\), \(n\geq k+m\), and
\(Z\in\mathbb R^{n\times(k+m)}\) has all its ordered maximal minors
strictly positive.  We write
\[
 X=\operatorname{Gr}_{\geq0}(k,n),\qquad
 \A(Z)=\A_{n,k,m}(Z)=\{\row(CZ):C\in X\}.
\]

\subsection{A common affine chart and strict external expansion}

The following deformation varies the external matrix in a fixed target
vector space.

\begin{lemma}[Common affine chart]\label{lem:section-common-chart}
There is a linear functional \(\ell\) on
\(\bigwedge^k\mathbb R^{k+m}\) which is strictly positive on the naturally
oriented Pl\"ucker rays of \(\A(Z)\).  Consequently \(\A(Z)\) is a compact
subset of the affine Pl\"ucker chart \(\ell=1\).
The same functional works, with uniform boundedness in this chart, for
all sufficiently small perturbations of \(Z\).
\end{lemma}

\begin{proof}
The positive subflag construction in Section~\ref{sec:prelim},
applied to \(\operatorname{col}(Z)\), provides an \(n\times k\)
matrix \(Q\) with positive ordered maximal
minors and \(\operatorname{col}(Q)\subseteq\operatorname{col}(Z)\).
Write \(Q=ZR\), where \(R\) has \(k\) columns.  Define \(\ell\) by
\[
 \ell(y_1\wedge\cdots\wedge y_k)
 =\det\begin{pmatrix}y_1R\\ \vdots\\y_kR\end{pmatrix}.
\]
For a source representative whose ordered maximal minors are
nonnegative, the Cauchy--Binet formula gives
\begin{equation}\label{eq:section-chart-cb}
 \det(CQ)=
 \sum_{\substack{I\subseteq[n]\\ |I|=k}}
       \Delta_I(C)\Delta_I(Q)>0.
\end{equation}
At least one \(\Delta_I(C)\) is positive.  In particular, \(CZ\) has
rank \(k\), and its Pl\"ucker ray has positive \(\ell\)-coordinate.

For uniformity, normalize the source Pl\"ucker vector \(p(C)\) by
\(\sum_Ip_I(C)=1\).  If \(Z'\) is sufficiently close to \(Z\), all
\(\Delta_I(Z'R)\) remain positive, and on a sufficiently small compact
parameter neighborhood they have a common positive lower bound \(a\).
The normalized target vector is
\[
 \frac{(\bigwedge^k Z')p(C)}
      {\sum_I p_I(C)\Delta_I(Z'R)}.
\]
Its denominator is at least \(a\), and its numerator is uniformly
bounded because the source and the parameter neighborhood are compact.
This proves the asserted compactness and uniform boundedness.  Here
\(\bigwedge^kZ'\) denotes the exterior map induced by right
multiplication by \(Z'\).
\end{proof}

\begin{lemma}[Strict external expansion]\label{lem:strict-external-expansion}
With \(H_n\) as in \eqref{eq:path-operator}, put
\[
 P_t=e^{tH_n},\qquad Z_t=e^{-tH_n}Z.
\]
For some \(\epsilon>0\), all \(Z_t\), \(|t|\leq\epsilon\), are
strictly positive external matrices.  Put \(\A_t=\A(Z_t)\).  In the
fixed target Grassmannian,
\begin{equation}\label{eq:strict-external-nesting}
 \A_s\subseteq\operatorname{int}(\A_t)\qquad(-\epsilon\leq s<t\leq\epsilon).
\end{equation}
The sets \(\A_t\) vary continuously in Hausdorff distance, are uniformly
bounded in one affine Pl\"ucker chart, and satisfy
\(\A_t=\overline{\operatorname{int}(\A_t)}\).
\end{lemma}

\begin{proof}
Lemma~\ref{lem:compound-positivity} shows that every minor of
\(P_t\) is strictly positive for \(t>0\); its determinant is
\(e^{t\operatorname{tr}H_n}=1\).

The required positivity of \(Z_t\) for small \(|t|\) follows by
continuity of its finitely many maximal minors.  If \(s<t\), then
\[
 CZ_s=(CP_{t-s})Z_t.
\]
For every \(k\)-subset \(I\), Cauchy--Binet gives
\[
 \Delta_I(CP_{t-s})
 =\sum_{\substack{K\subseteq[n]\\ |K|=k}}
       \Delta_K(C)\det(P_{t-s})_{K,I}>0.
\]
Hence every point of \(\A_s\) has a strictly positive source
representative for the external matrix \(Z_t\).

Lemma~\ref{lem:positive-projection} makes this positive-source image
open in the target Grassmannian.  This proves
\eqref{eq:strict-external-nesting}.

The same heat action shows that the positive source is dense in \(X\).
Consequently the image of the positive source is dense in \(\A_t\).
Since that image is contained in the interior, the final density
assertion follows.  The normalized target formula in the proof of
Lemma~\ref{lem:section-common-chart} is jointly continuous in the
compact source and the parameter \(t\).  Uniform continuity gives
Hausdorff continuity.  Finally, \(Z_tR=e^{-tH_n}Q\) remains positive
for small \(|t|\), so Lemma~\ref{lem:section-common-chart} supplies
the uniform chart and the uniform boundedness.
\end{proof}

\subsection{Positive lifts over the interior}

Write $\pi_Z(C)=\row(CZ)$.

\begin{proposition}\label{prop:m4-positive-interior}
For every strictly positive $n\times(k+4)$ matrix $Z$,
\[
 \pi_Z\bigl(\Gr_{>0}(k,n)\bigr)
   =\Int\A_{n,k,4}(Z).
\]
Every point of this interior has a neighborhood on which
$\pi_Z$ has a smooth local section with values in
$\Gr_{>0}(k,n)$.
\end{proposition}

\begin{proof}
The forward inclusion follows from positive projection and
openness of the Grassmannian submersion in
Lemma~\ref{lem:positive-projection}.
For the reverse inclusion, \cite[Lemma 9.3]{ELT25} provides
a subset $M\subset\Gr_{\geq0}(k,n)$, with its Grassmannian
subspace topology, on which $\pi_Z$ is a homeomorphism onto
the entire interior.  Its inverse is a continuous section
\[
 \sigma:\Int\A_{n,k,4}(Z)\longrightarrow\Gr_{\geq0}(k,n).
\]
Fix an interior target $Y_0$.  Choose a smooth target chart
placing $Y_0$ at $0$ and containing a closed Euclidean ball
$D=\{y:\|y\|\leq r\}$ in the interior.  Let
$g_t(C)=Ce^{tH_n}$, with $H_n$ as in \eqref{eq:path-operator}.
For $t>0$, the source $g_t(C)$ is strictly positive for every
nonnegative $C$.  The maps
\[
 F_t(y)=\pi_Z\bigl(g_t(\sigma(y))\bigr),\qquad y\in D,
\]
converge uniformly to the identity on $D$ as $t\downarrow0$:
the section has compact image on $D$, and the heat and
projection maps are jointly continuous there.
For sufficiently small $t>0$, every $F_t(y)$ stays in the
chosen target chart and
\[
 \sup_{y\in D}\|F_t(y)-y\|<r/2.
\]
The continuous map $y\mapsto y-F_t(y)$ consequently maps
$D$ into itself.  By the Brouwer fixed-point theorem, it
has a fixed point $y_t$, and the fixed-point equation is
$F_t(y_t)=0$.  Therefore $g_t(\sigma(y_t))$ is a strictly
positive source lifting $Y_0$.

At this strictly positive source, $\pi_Z$ is a smooth
submersion on an open source neighborhood.  The submersion
coordinate theorem gives a smooth local section.  Shrinking
its neighborhood keeps its values strictly positive and
proves the last assertion.
\end{proof}

\subsection{Complete projective linear sections for \texorpdfstring{$m=4$}{m=4}}

We use two published facts for \(m=4\).
Even-Zohar, Lakrec, and Tessler prove that the topological boundary
is exactly the union of the physical four-bracket zero sets
\cite[Corollary~8.8]{ELT25}, and that
\begin{equation}\label{eq:elt-interior}
 \operatorname{int}\A(Z)\cong\mathbb R^{4k}
\end{equation}
for every strictly positive \(Z\)
\cite[Theorem~9.2]{ELT25}.

Here are the signs of the physical forms used below.  Let
\(\mathcal S\) consist of the four-element subsets of \([n]\) which
are unions of two disjoint adjacent pairs in the cyclic order.
For \(S=\{s_1<s_2<s_3<s_4\}\in\mathcal S\), set
\[
 \varepsilon_S=
 \begin{cases}
  1,&\text{if the adjacent pairs do not use \(\{n,1\}\)},\\
  (-1)^k,&\text{if one pair is \(\{n,1\}\)}.
 \end{cases}
\]
Define a linear functional on target \(k\)-vectors by
\[
 \beta_{S,Z}(y_1\wedge\cdots\wedge y_k)
 =\varepsilon_S
   \det\begin{pmatrix}
        y_1\\ \vdots\\ y_k\\ Z_{s_1}\\Z_{s_2}\\Z_{s_3}\\Z_{s_4}
       \end{pmatrix}.
\]
This definition uses the rows \(Z_i\) of \(Z\).
The sign is independent of the complementary \(k\)-subset:
for \(i\notin S\), the number of elements of \(S\) less than \(i\)
is even in the nonwrapping case and odd in the wrapping case.
Thus the shuffle which orders \((I,S)\) has sign \(1\) or
\((-1)^k\), respectively.  Exterior multilinearity consequently gives
the exact identity
\begin{equation}\label{eq:physical-positive-expansion}
 \beta_{S,Z}(CZ)=
 \sum_{\substack{I\subseteq[n]\setminus S\\|I|=k}}
       \Delta_I(C)\Delta_{I\cup S}(Z).
\end{equation}
On normalized target vectors both sides are divided by the same
positive chart normalization.  In particular these forms are
nonnegative on \(\A(Z)\).  The boundary theorem states
\begin{equation}\label{eq:physical-boundary}
 \partial \A(Z)=
 \bigcup_{S\in\mathcal S}
       \bigl(\A(Z)\cap\{\beta_{S,Z}=0\}\bigr).
\end{equation}
It follows that all the forms are strictly positive at an interior
point of \(\A(Z)\).

\begin{theorem}[Complete Grassmannian linear sections]
\label{thm:complete-linear-sections}
Let \(Z\in\mathbb R^{n\times(k+4)}\) have positive ordered maximal
minors.  Let \(\mathbb P(V)\) be a real projective linear subspace
contained in the Pl\"ucker-embedded
\(\operatorname{Gr}(k,k+4)\).  If
\[
 S_0=\A(Z)\cap\mathbb P(V)
\]
is nonempty, then \(S_0\) is a compact convex polytope in the affine
Pl\"ucker chart of Lemma~\ref{lem:section-common-chart}.  The assertion
allows \(S_0\subseteq\partial \A(Z)\) and
\(\dim S_0<\dim\mathbb P(V)\).
\end{theorem}

\begin{proof}
Use the family \(\A_t\) of Lemma~\ref{lem:strict-external-expansion}.
The affine part
\[
 L=\{v\in V:\ell(v)=1\}
\]
is an affine space of dimension \(d=\dim\mathbb P(V)\), because
\(\mathbb P(V)\) meets \(\A_0\) and hence is not contained in
\(\ell=0\).  Every point of \(L\) is a Grassmannian point under the
Pl\"ucker identification.  Put \(S_t=\A_t\cap L\).

Choose \(x_*\in S_0\).  For every sufficiently small \(t>0\),
strict nesting gives \(x_*\in\operatorname{int}(\A_t)\) and
\(S_0\subseteq S_t\).  Restrict the physical forms
\(\beta_{S,Z_t}\) to \(L\); they are affine linear.  We claim that
\begin{equation}\label{eq:strict-section-halfspaces}
 S_t=\{x\in L:\beta_{S,Z_t}(x)\geq0
                         \text{ for every }S\in\mathcal S\}.
\end{equation}
The forward containment follows from
\eqref{eq:physical-positive-expansion}.  For the reverse containment,
let \(x\) satisfy all the displayed inequalities and consider
\[
 x(a)=(1-a)x_*+ax,\qquad 0\leq a\leq1.
\]
For \(a<1\) all physical forms are strictly positive at \(x(a)\).
The whole segment lies in the Grassmannian, because \(L\) is
contained in its Pl\"ucker image.  The set
\[
 T=\{a\in[0,1):x(a)\in \A_t\}
\]
contains \(0\) and is closed in \([0,1)\).  By
\eqref{eq:physical-boundary}, every feasible \(x(a)\), \(a<1\), is
an interior point of \(\A_t\); hence \(T\) is also open in
\([0,1)\).  Connectedness yields \(T=[0,1)\), and closedness of
\(\A_t\) yields \(x=x(1)\in \A_t\).  This proves
\eqref{eq:strict-section-halfspaces}.

The point \(x_*\) is an ambient interior point, so \(S_t\) is
full-dimensional in \(L\).  The uniform chart bound shows that it
is bounded.  Thus \(S_t\) is a \(d\)-dimensional polytope defined
by at most \(N=|\mathcal S|\) affine inequalities.

Exact containment
\(S_0\subseteq S_t\) supplies the lower Hausdorff convergence.
For the upper convergence, suppose \(t_j\to0^+\) and
\(x_j\in S_{t_j}\).  Uniform boundedness supplies a convergent
subsequence.  Its limit lies in \(L\), and Hausdorff continuity of
\(\A_t\) places that limit in \(\A_0\).  Therefore every such limit
lies in \(S_0\), which proves
\[
 S_t\longrightarrow S_0
 \quad\text{in Hausdorff distance}.
\]

If \(d=0\), the assertion is immediate. Assume \(d>0\).
A feasible point is a vertex exactly when its active constraint
normals span the dual of the translation space of \(L\).
Indeed, spanning normals isolate the point, whereas otherwise a
nonzero direction annihilating every active normal gives a feasible
segment through it. For such a point \(x\), choose that direction
\(w\). Boundedness makes its maximal feasible segment have endpoints
\(x+t_-w\) and \(x+t_+w\), with \(t_-<0<t_+\), and
\[
 x=\frac{t_+}{t_+-t_-}(x+t_-w)
   +\frac{-t_-}{t_+-t_-}(x+t_+w).
\]
Each endpoint gains an active normal nonzero on \(w\), hence
independent of the previously active normals. Iterating increases
the active-normal rank at every step and stops at vertices after
at most \(d\) steps. Thus every feasible point is a convex
combination of vertices.
Each vertex has \(d\) linearly independent active constraint normals.  For each
chosen \(d\)-subset of the \(N\) constraints, their affine
hyperplanes have at most one common point when their normals
are independent.  Hence every \(S_t\) has at most
\(\binom Nd\) vertices.  List its vertices and pad the list by
repetitions to this common length.  Along a subsequence \(t_j\to0\),
uniform boundedness makes every listed vertex converge, say
\(v_{a,j}\to v_a\).
For convex combinations one has
\[
 \left\|\sum_a\lambda_av_{a,j}-\sum_a\lambda_av_a\right\|
 \leq \max_a\|v_{a,j}-v_a\|,
 \qquad \lambda_a\geq0,\quad\sum_a\lambda_a=1.
\]
The same inequality in the other direction proves Hausdorff
convergence of the convex hulls.  Since
\(S_{t_j}=\operatorname{conv}\{v_{a,j}\}\), we obtain
\[
 S_0=\operatorname{conv}\{v_a\}.
\]
This proves the result even if the dimension drops.
\end{proof}

\begin{corollary}\label{rem:linear-section-scope}
Every nonempty section in Theorem~\ref{thm:complete-linear-sections}
is homeomorphic to a closed ball of its affine dimension.
\end{corollary}
\begin{proof}
Translate a relative interior point of the polytope to the origin
in its affine span.  If that span has positive dimension, write
the polytope as \(\{x:a_j\cdot x\leq b_j\}\), with every
\(b_j>0\).  For a unit vector \(u\), the radial endpoint is
\[
 R(u)u,\qquad
 R(u)=\left(\max_j\frac{\max\{0,a_j\cdot u\}}{b_j}\right)^{-1}.
\]
Boundedness and the interior-point condition make \(R\) positive,
continuous, and bounded on the unit sphere. The map
\(ru\mapsto rR(u)u\), \(0<r\leq1\), extended by zero at the origin, is
continuous there by boundedness of \(R\). Every ray meets the
polytope in exactly the interval \(\{tu:0\leq t\leq R(u)\}\),
so the map is bijective. Compactness makes it a homeomorphism.
A zero-dimensional section is a point.
\end{proof}

\subsection{Boundary points on pencils meeting the interior}

\begin{theorem}[A strict-completion criterion]\label{thm:strict-pencil}
Let $Z$ be strictly positive of size $n\times(k+4)$, and let
$Y_0\in\partial \A(Z)$. Suppose that there are a $(k-1)$-plane $B$
and an interior point $Y_*\in\Int \A(Z)$ such that
\[
 B\subset Y_0\cap Y_*.
\]
Then the germ of $\A(Z)$ at $Y_0$ is bi-Lipschitz homeomorphic to the
germ of $\mathbb R^{4k-1}\times[0,\infty)$ at its boundary.
A sufficient source condition is that $B=DZ\subset Y_0$, where
$D$ is a $(k-1)$-plane contained in some strictly positive
$k$-plane. In particular this holds if $D$ is strictly positive.
\end{theorem}

\begin{proof}
Use the common chart from Lemma~\ref{lem:section-common-chart},
and write its positive linear functional as
$\ell(Y)=\det(YP)$, with $ZP$ a positive $n\times k$ matrix.
The map $P$ is injective on $Y_*$, hence on $B$.
Fix an oriented frame $b$ of $B$. The space of $k$-planes
containing $B$ is the projective linear space
$\mathbb P(\mathbb R^{k+4}/B)\cong\mathbb P^4$ inside the
Pl\"ucker Grassmannian, by the linear map
$v\mapsto b_1\wedge\cdots\wedge b_{k-1}\wedge v$.
Its part in our chart is the affine four-space
\[
 \det\begin{pmatrix}bP\\vP\end{pmatrix}=1,
 \qquad v\in\mathbb R^{k+4}/B.
\]
Write $h_S=\beta_{S,Z}/\ell$ for the normalized physical form
on the target chart. Its restriction to this affine four-space
is affine linear. Theorem~\ref{thm:complete-linear-sections}
gives its intersection with $\A(Z)$ as a compact convex polytope.
Since it contains $Y_*$, it has nonempty relative interior.
Let $v_0,v_*$ be the
normalized representatives of $Y_0,Y_*$.
The segment $(1-t)v_0+tv_*$ lies in $\A(Z)$ for $0\leq t\leq1$.
Call $S$ active if $h_S(Y_0)=0$. For each active $S$, the
derivative along this segment is
\begin{equation}\label{eq:strict-pencil-direction}
 \frac{d}{dt}h_S((1-t)v_0+tv_*)\bigg|_{t=0}
 =h_S(v_*)>0.
\end{equation}
This produces one tangent vector to the ambient Grassmannian
which strictly increases all the active physical forms.

Choose smooth ambient coordinates
$(z,t)\in\mathbb R^{4k-1}\times\mathbb R$
centered at $Y_0$, with $\partial_t$ equal to the tangent vector
in \eqref{eq:strict-pencil-direction}. After shrinking the chart,
all inactive forms remain positive, and the implicit-function
theorem writes every active zero set as $t=g_S(z)$, with
$g_S(0)=0$. The derivative with respect to $t$ remains positive,
so its weak positive side is exactly $t\geq g_S(z)$.
Let $g(z)=\max_S g_S(z)$, the maximum over the active forms.

Choose a small convex ball $D$ about zero in the $z$ coordinates
and $\delta>0$ so that $|g_S(z)|<\delta/2$ on $D$ for every
active $S$. Inside $D\times(-\delta,\delta)$, all physical
forms are positive precisely on
\[
 W=\{(z,t):z\in D,\quad g(z)<t<\delta\}.
\]
This set is path connected: move vertically to $t=3\delta/4$,
move horizontally there, and move vertically down.
It contains points of $\A(Z)$ arbitrarily close to the origin,
provided by the strict part of the segment from $v_0$ to $v_*$.
The intersection $\A(Z)\cap W$ is closed in $W$ because $\A(Z)$ is
closed, and is open in $W$ because a point of $\A(Z)$ with no
vanishing physical form is interior by
\eqref{eq:physical-boundary}. Hence $\A(Z)\cap W=W$.
Taking relative closures gives
\[
 \A(Z)\cap\bigl(D\times(-\delta,\delta)\bigr)
 =\{(z,t):z\in D,\ -\delta<t<\delta,\ t\geq g(z)\}.
\]
The reverse containment in this equality also uses that every
point of $\A(Z)$ has nonnegative physical forms. Each $g_S$ is
smooth with bounded derivative on a smaller chart, so their
finite maximum $g$ is Lipschitz there. The map
\[
 (z,t)\longmapsto(z,t-g(z)),\qquad
 (z,s)\longmapsto(z,s+g(z))
\]
is a pair of inverse bi-Lipschitz maps and identifies the
displayed germ with a half-space germ.

For the source criterion, choose a positive $k$-plane $C_*$
containing $D$. Positive projection is injective on $C_*$,
so $Y_*=C_*Z$ contains the $(k-1)$-plane $DZ=B$.
Lemma~\ref{lem:positive-projection} puts this target in the
ambient interior of $\A(Z)$. If $D$ itself is positive, the
positive-flag construction in Section~\ref{sec:prelim} supplies
such a $C_*$. For $k=1$, every positive line contains
the zero plane.
\end{proof}

\begin{proposition}[A closed-ball bundle of strict pencils]
\label{prop:strict-pencil-bundle}
Keep the positive chart $\ell(Y)=\det(YP)$ above. Choose a nonzero
linear functional $\phi(v)=vPu$ with $u\in\mathbb R^k\setminus\{0\}$,
and put
\[
 \beta(Y)=Y\cap\ker\phi\qquad(Y\in \A(Z)).
\]
This is defined on all of $\A(Z)$. Let $\Omega$ be the set of
$(k-1)$-planes $B\subset\ker\phi$ which are contained in an
interior target. Then $\Omega$ is open in
$\Gr(k-1,\ker\phi)$, and
\[
 \beta:\beta^{-1}(\Omega)\longrightarrow\Omega
\]
is a locally trivial bundle of closed four-balls. The
trivializations identify the relative interiors of the fibers
with the open four-ball and the relative boundaries with its
boundary sphere.
\end{proposition}

\begin{proof}
Since $P|_Y$ is an isomorphism for every $Y\in \A(Z)$ and $u\ne0$,
the restriction of $\phi$ to $Y$ is nonzero. Thus $\beta(Y)$
has dimension $k-1$ everywhere, and the Grassmannian intersection
map is continuous. A plane $Y\in \A(Z)$ contains a specified
$B\subset\ker\phi$ if and only if $\beta(Y)=B$.

Fix $B_0\in\Omega$ and choose an interior completion
$Y_{*,0}$. Smooth local frames $b(B)$ of planes near $B_0$,
together with one fixed vector $v_*$ complementary to $B_0$
in $Y_{*,0}$, give $k$-planes
$Y_*(B)=\operatorname{span}(b(B),v_*)$ near $Y_{*,0}$.
They remain interior points after shrinking the base
neighborhood. This proves openness of $\Omega$ and gives a
smooth strict section.

The local coordinates can be made explicit. Change the basis of
$\mathbb R^k$ so that $u=e_k$, and split the target as
$\mathbb R^k\oplus\ker P$. In the global graph chart write
$Y=\row(I_k,X)$ with $X\in\Mat_{k\times4}(\mathbb R)$.
Then $\beta(Y)$ is spanned by the first $k-1$ rows, so its
parameter is the first $k-1$ rows of $X$; the last row of $X$
is the affine four-dimensional fiber coordinate. Compactness of
$\A(Z)$ bounds the whole matrix $X$ uniformly. Translate the smooth
strict section to the origin in this last row. By the proof of
\eqref{eq:strict-section-halfspaces}, the entire fiber is
\[
 K_B=\{x\in\mathbb R^4:
       c_S(B)+a_S(B)\cdot x\geq0\text{ for all }S\in\mathcal S\},
 \qquad c_S(B)>0.
\]
All coefficients vary continuously. On a small compact base
neighborhood, strictness gives a uniform inner ball. Compactness
of $\A(Z)$ in the fixed positive chart, and boundedness of the
chosen local affine coordinate changes, give a uniform outer
ball. In particular every $K_B$ is bounded and full-dimensional.

For a unit vector $\theta\in S^3$, define
\[
 \rho(B,\theta)=
 \max_{S\in\mathcal S}
      \frac{\max\{0,-a_S(B)\cdot\theta\}}{c_S(B)},
 \qquad R(B,\theta)=\rho(B,\theta)^{-1}.
\]
Boundedness implies $\rho(B,\theta)>0$, and the uniform inner
and outer balls bound it above and away from zero. The two
functions are therefore jointly continuous. Substituting
$x=t\theta$ into all inequalities shows exactly that
$t\theta\in K_B$ if and only if $0\leq t\leq R(B,\theta)$.
Consequently
\[
 (B,r\theta)\longmapsto(B,rR(B,\theta)\theta),\qquad 0\leq r\leq1,
\]
with the origin mapped to the strict section, is a continuous
family of homeomorphisms from the closed four-ball onto $K_B$.
Its inverse is given by the same radial formula with $R^{-1}$.
The uniform bounds prove continuity at the centers. This is the
claimed local trivialization, with the asserted boundary behavior.
\end{proof}

\begin{remark}
Given a hyperplane $B\subset Y_0$ in
Theorem~\ref{thm:strict-pencil}, one can choose $u\ne0$ annihilating
the $(k-1)$-plane $BP$. Then $B=Y_0\cap\ker\phi$, so the bundle
proposition applies in target coordinates near $Y_0$.
Its base has dimension $4(k-1)$ and its fiber has dimension four.
\end{remark}

\subsection{Contractibility and the boundary homotopy type for \texorpdfstring{$m=4$}{m=4}}

\begin{theorem}\label{thm:m4-topology}
For every strictly positive
\(Z\in\mathbb R^{n\times(k+4)}\), \(\A(Z)\) is contractible and is
a cellular compact subset of \(\operatorname{Gr}(k,k+4)\).
Its topological boundary satisfies
\[
 \partial \A(Z)\simeq S^{4k-1}.
\]
Here cellular means that \(\A(Z)\) is the intersection of a nested
sequence of embedded closed \(4k\)-balls, each lying in the
interior of its predecessor.
\end{theorem}

\begin{proof}
Put \(D=4k\).  The interior of every sufficiently
small \(\A_t\) is homeomorphic to \(\mathbb R^D\), by
\eqref{eq:elt-interior}.  We use the standard facts that compact
semialgebraic sets have finite triangulations, compact
semialgebraic pairs admit compatible triangulations, and such
sets are Euclidean neighborhood retracts.  The triangulation statement
is recalled in \cite[p.~52]{DK84}, and the required neighborhood
retractions are provided by \cite[Theorem~2.1]{DK84}.
These facts apply here because the amplituhedron is the image
of a compact semialgebraic set under the everywhere-defined
Grassmann map.  Its boundary is semialgebraic as well, for example
by \eqref{eq:physical-boundary}.

\emph{Cellularity.}
Let \(N\) be an arbitrary open neighborhood of \(\A_0\) in the
target Grassmannian.  Hausdorff continuity gives \(t>0\) with
\(\A_t\subseteq N\), while strict nesting gives
\(\A_0\subseteq\operatorname{int}(\A_t)\).
Choose a homeomorphism
\(h_t:\mathbb R^D\to\operatorname{int}(\A_t)\).
The compact set \(h_t^{-1}(\A_0)\) lies in an open Euclidean ball.
The image \(K\) of the corresponding larger closed ball is
an embedded closed \(D\)-ball with
\[
 \A_0\subseteq\operatorname{int}(K)\subseteq K\subseteq N.
\]
The interior here is the ambient interior, since \(h_t\) maps
onto an open subset of the target manifold.
Starting with one such ball, repeat the construction inside
its interior and inside the open metric \(2^{-j}\)-neighborhood
of \(\A_0\) at step \(j\).  The resulting nested balls have
intersection exactly \(\A_0\).

\emph{Contractibility.}
Choose a neighborhood retraction \(r:N\to \A_0\).  For sufficiently
small \(t>0\),
\[
 \A_0\subseteq\operatorname{int}(\A_t)\subseteq N.
\]
A contraction of \(\operatorname{int}(\A_t)\cong\mathbb R^D\),
restricted to \(\A_0\) and followed by \(r\), is a contraction
of \(\A_0\).  Its initial map is \(r|_{\A_0}=\operatorname{id}_{\A_0}\),
and its final map is constant.

\emph{Boundary homology.}
Write \(U=\operatorname{int}(\A_0)\) and \(B=\A_0\setminus U\).
The set \(U\) is dense in \(\A_0\), by
Lemma~\ref{lem:strict-external-expansion}, and \(B\) is nonempty:
otherwise the compact space \(\A_0=U\) would be homeomorphic to
the noncompact space \(\mathbb R^D\).
The quotient \(\A_0/B\) is the one-point compactification of \(U\).
Indeed, the complement of a neighborhood of the collapsed point
is exactly a closed compact subset of \(U\), and conversely
every compact subset of \(U\) is closed in \(\A_0\).
Consequently \(\A_0/B\cong S^D\).
Compatible triangulation makes \(B\subseteq \A_0\) a cofibration.
Thus
\[
 H_i(\A_0,B;\mathbb Z)\cong\widetilde H_i(\A_0/B;\mathbb Z).
\]
The long exact sequence of the pair and contractibility of
\(\A_0\) now give
\begin{equation}\label{eq:m4-boundary-homology}
 \widetilde H_i(B;\mathbb Z)=
 \begin{cases}
  \mathbb Z,&i=D-1,\\
  0,&i\ne D-1.
 \end{cases}
\end{equation}
In particular \(B\) is connected, and is path connected because
it is a finite-polyhedron space.

\emph{Simple connectivity.}
Choose an ambient neighborhood \(N_B\) of \(B\) with a retraction
\(r_B:N_B\to B\).  Fix a homeomorphism
\(h:\mathbb R^D\to U\).
The compact set \(\A_0\setminus N_B\) is contained in \(U\), so for
some \(R>0\) it is contained in \(h(B_R)\), where \(B_R\)
denotes the open Euclidean ball of radius \(R\).
The two sets
\[
 O_1=h(B_{R+1}),\qquad
 O_2=\A_0\setminus h(\overline B_R)
\]
are open in \(\A_0\) and cover \(\A_0\).
The first is contractible, and their intersection is
\[
 h(B_{R+1}\setminus\overline B_R)
 \cong S^{D-1}\times(R,R+1).
\]
This intersection is path connected and simply connected,
since \(D=4k\geq4\).
The connected set \(h(\mathbb R^D\setminus\overline B_R)\)
is dense in \(O_2\): it is \(U\cap O_2\), and \(U\) is dense
in \(\A_0\).  Hence \(O_2\) is connected.
It is locally path connected, being open in the finite-polyhedron
space \(\A_0\), and therefore is path connected.
The van Kampen theorem gives
\[
 \pi_1(\A_0)\cong\pi_1(O_2),
\]
because both \(\pi_1(O_1)\) and \(\pi_1(O_1\cap O_2)\) vanish.
Contractibility of \(\A_0\) implies \(\pi_1(O_2)=0\).
By construction \(B\subseteq O_2\subseteq N_B\).  Every loop
in \(B\) contracts in \(O_2\); composing its nullhomotopy with
\(r_B\) contracts it in \(B\).  Thus \(\pi_1(B)=0\).

\emph{Homotopy type.}
The space \(B\) has finite CW type.  Its simple connectivity and
\eqref{eq:m4-boundary-homology}, together with the Hurewicz
theorem applied to the first possibly nonzero homotopy group,
show that \(B\) is \((D-2)\)-connected and
\(\pi_{D-1}(B)\cong H_{D-1}(B;\mathbb Z)\cong\mathbb Z\).
A map \(S^{D-1}\to B\) representing a generator is an integral
homology equivalence.  The homological Whitehead theorem for
simply connected CW spaces makes it a homotopy equivalence.
\end{proof}

\subsection{Convex forgetful fibers and \texorpdfstring{$m=3$}{m=3}}

\begin{theorem}\label{thm:m3-contractibility}
Every \(\A_{n,k,3}(H)\), with \(H\) strictly positive, is contractible.
More precisely, if \(Z=[H,z]\) is a strictly positive
\(n\times(k+4)\) extension of \(H\), then forgetting the last
target coordinate gives a proper surjection
\[
 q:\A_{n,k,4}(Z)\longrightarrow \A_{n,k,3}(H)
\]
whose nonempty point fibers are compact convex polytopes.
The map \(q\) is a homotopy equivalence.
\end{theorem}

\begin{proof}
Choose a positive \(k\)-plane inside \(\operatorname{col}(H)\)
and a positive \(n\times k\) frame \(Q=HR\) for it.
For every \(C\in X\), formula \eqref{eq:section-chart-cb} gives
\(\det(CQ)>0\).  Consequently \(CH\) has rank \(k\).
The ambient target projection
\(\rho:\mathbb R^{k+4}\to\mathbb R^{k+3}\) therefore has rank
\(k\) on every plane in \(\A_{n,k,4}(Z)\), so \(q\) is
everywhere defined and continuous there.
It is surjective because the same source \(C\) lifts \(CH\)
to \(CZ\), and it is proper because its source is compact.

Fix \(\eta\in \A_{n,k,3}(H)\) and let
\(W=\rho^{-1}(\eta)\).  Then \(\dim W=k+1\), and
\[
 q^{-1}(\eta)=
 \A_{n,k,4}(Z)\cap\operatorname{Gr}(k,W).
\]
Every plane in the right-hand side projects with rank \(k\),
as already proved; hence its image really is \(\eta\).
Choose a nonzero \((k+1)\)-vector \(\omega\) on \(W\).
Contraction gives an isomorphism
\(W^*\to\bigwedge^kW\), \(\lambda\mapsto\iota_\lambda\omega\).
For \(\lambda\ne0\), a basis of \(\ker\lambda\) completed by
one vector of nonzero \(\lambda\)-value shows that this contraction
is a nonzero decomposable wedge spanning \(\ker\lambda\).
Thus every nonzero \(k\)-vector is decomposable, and the Pl\"ucker image of
\(\operatorname{Gr}(k,W)\) is exactly the projective linear
space \(\mathbb P(\bigwedge^kW)\).
Theorem~\ref{thm:complete-linear-sections} proves that the
fiber is a nonempty compact convex polytope, including when
the whole fiber lies in the upper boundary.

Both source and target of \(q\) are compact semialgebraic
Euclidean neighborhood retracts.
Each fiber, being a compact convex polytope, is contractible
and cell-like.  Lacher's theorem
\cite[Theorem~2 and Lemma~2.1]{Lacher68} states that a proper cell-like
map between Euclidean neighborhood retracts is a proper
homotopy equivalence.  Thus \(q\) is a homotopy equivalence.
Its source is contractible
by Theorem~\ref{thm:m4-topology}, so its target is contractible as well.

For an arbitrary positive \(H\), if \(n\geq k+4\),
the positive extension theorem \cite[Lemma~3.4]{BKFlag23} provides
a positive \((k+4)\)-plane containing \(\operatorname{col}(H)\).
Choose its last basis vector, and its sign, so that its frame
is \(Z=[H,z]\) with positive maximal minors.  The preceding
argument applies.
If \(n=k+3\), the matrix \(H\) is invertible, and the
amplituhedron is homeomorphic to
\(\operatorname{Gr}_{\geq0}(k,n)\), which is a closed ball
by Proposition~\ref{prop:spectral-model}.
\end{proof}

\section{Local linear bounds for Pl\"ucker forms}
\label{sec:plucker-estimates}

On the totally nonnegative Grassmannian, normalize the Pl\"ucker
coordinates by
\[
 p_I(C)=\frac{\Delta_I(C)}{\sum_J\Delta_J(C)},\qquad
 C\in X=\operatorname{Gr}_{\geq0}(k,n).
\]
The denominator is positive, and the coordinates \(p_I\) are
well-defined continuous functions on \(X\).
For a real-valued function \(N\), write
\(N^-=\max\{0,-N\}\).

\begin{theorem}[One-sided linear Pl\"ucker bound]
\label{thm:signed-plucker-bound}
Let
\[
 G(C)=\sum_I b_Ip_I(C),\qquad
 N(C)=\sum_I c_Ip_I(C),
 \qquad b_I\geq0,\quad c_I\in\mathbb R.
\]
Fix \(C_0\in X\).  Suppose that on some relative neighborhood
\(U\) of \(C_0\) in \(X\),
\begin{equation}\label{eq:signed-germ-hypothesis}
 G(C)=0\quad\Longrightarrow\quad N(C)\geq0.
\end{equation}
Then there are a smaller relative neighborhood \(V\) of \(C_0\)
and \(K<\infty\) such that
\[
 N^-(C)\leq K G(C)\qquad(C\in V).
\]
\end{theorem}

\begin{corollary}[Linear domination from zero-set inclusion]
\label{cor:positive-plucker-bound}
Let \(F=\sum_Ia_Ip_I\) and \(G=\sum_Ib_Ip_I\), where
\(a_I,b_I\geq0\).  If, near \(C_0\),
\[
 \{G=0\}\subseteq\{F=0\},
\]
then \(F\leq KG\) on a possibly smaller neighborhood of \(C_0\).
If the zero-set inclusion holds on all of \(X\), a single
constant \(K\) works on all of \(X\).
\end{corollary}

\begin{proof}
Take \(N=-F\) in Theorem~\ref{thm:signed-plucker-bound}.
For the global assertion, apply the local result at every point
of the compact space \(X\), choose a finite neighborhood cover,
and take the maximum of its constants.
\end{proof}

\subsection{A compact matching cover}

We use the following standard input from the planar-network
parametrization of the positive Grassmannian
\cite[Proposition~2.8 and Sections~4--5]{PSW09}.
Choose a fixed finite plane bipartite graph \(\Gamma\) for the
top positive cell.  Its boundary vertices have degree one.
Let \(E\), \(V_{\rm int}\), and \(B\) be its edges, internal
vertices, and boundary vertices, respectively.
An \emph{almost perfect matching} covers each internal vertex
exactly once and each boundary vertex at most once.
Write \(\mathcal M\) for the finite nonempty set of these matchings.
Each \(M\in\mathcal M\) has a boundary label \(\partial M\)
which is a \(k\)-subset of \([n]\).
With the usual boundary coloring, this label consists of the
matched black boundary vertices and the unmatched white boundary
vertices.  For positive edge weights \(w_e\), the matching formula
\begin{equation}\label{eq:ordinary-matching-formula}
 P_I(w)=
 \sum_{\substack{M\in\mathcal M\\\partial M=I}}
       \prod_{e\in M}w_e
\end{equation}
gives projective Pl\"ucker coordinates, and its image as \(w\)
varies over positive edge weights is exactly
\(\operatorname{Gr}_{>0}(k,n)\).
This precise product form is also recorded in
\cite[Section~2.6, equations (2.28)--(2.30)]{Karpman14}.

Add one independent variable \(s_b\) for each boundary vertex and
put
\begin{equation}\label{eq:enhanced-matching-monomial}
 m_M(x,s)=
       \prod_{e\in M}x_e
       \prod_{\substack{b\in B\\b\text{ unmatched in }M}}s_b,
 \qquad
 \widetilde P_I(x,s)=
       \sum_{\partial M=I}m_M(x,s).
\end{equation}
Every displayed monomial is squarefree: each of its edge and
slack variables occurs at most once.
For positive \(x,s\), define
\[
 w_e=\frac{x_e}
 {\prod_{\substack{b\in B\\ b\text{ incident to }e}}s_b}.
\]
Since a matching uses each boundary vertex at most once,
\begin{equation}\label{eq:slack-gauge-identity}
 \widetilde P_I(x,s)=
       \left(\prod_{b\in B}s_b\right)P_I(w).
\end{equation}
Thus the enhanced positive parametrization has the same
projective image as the ordinary one.  At any nonnegative
parameter point for which
\(D(x,s)=\sum_I\widetilde P_I(x,s)>0\), its normalized image
also belongs to \(X\): approximate the parameters by positive
parameters, use \eqref{eq:slack-gauge-identity}, and use
closedness of \(X\).

\begin{proposition}[Compact cube cover]\label{prop:compact-matching-cover}
The set
\[
 Q=\left\{(x,s)\in[0,1]^{E\sqcup B}:
                  \max_{M\in\mathcal M}m_M(x,s)=1\right\}
\]
is a finite union of closed coordinate cube faces.  On \(Q\),
\(D\geq1\), and
\[
 \Phi:Q\longrightarrow X,\qquad
 p_I(\Phi(x,s))=\frac{\widetilde P_I(x,s)}{D(x,s)}
\]
is a continuous surjection.  On every cube face the
\(\widetilde P_I\) are multiaffine polynomials with nonnegative
coefficients in the remaining free variables.
\end{proposition}

\begin{proof}
It remains to prove that the image contains the positive
Grassmannian.  Fix positive edge weights \(w_e\) and put
\(c_e=\log w_e\).  Consider the linear program
\begin{align}
 \text{maximize}\quad&\sum_{e\in E}c_ez_e,\label{eq:matching-primal}\\
 \text{subject to}\quad&
 z_e\geq0,\qquad
 \sum_{e\ni v}z_e=1\quad(v\in V_{\rm int}),\qquad
 \sum_{e\ni b}z_e\leq1\quad(b\in B).\nonumber
\end{align}
Its feasible polytope is nonempty because \(\mathcal M\ne\varnothing\).
It is bounded: every edge variable is at most one by either
of its endpoint constraints.

Negating the vertex rows in one bipartition turns the vertex-edge
incidence matrix into a matrix with one \(+1\) and one \(-1\)
in each edge column.
Every square subdeterminant of this matrix is \(0\), \(1\),
or \(-1\).  To see this, induct on the size: a column with at
most one nonzero entry permits expansion along that column;
if every column has two nonzero entries, the sum of the rows
is zero, so the determinant is zero.
Adjoining unit columns for the boundary slack variables
preserves this property, by the same determinant expansion.
At a vertex of \eqref{eq:matching-primal}, a nonsingular
constraint basis therefore has determinant \(1\) or \(-1\).
Cramer's rule and the integral right-hand side imply that
every vertex coordinate is integral.  Since \(0\leq z_e\leq1\),
each vertex is the incidence vector of an almost perfect
matching.  It follows that the optimal value is
\begin{equation}\label{eq:matching-L}
 L=\max_{M\in\mathcal M}\sum_{e\in M}c_e.
\end{equation}

The dual linear program is
\begin{align}
 \text{minimize}\quad&
 \sum_{v\in V_{\rm int}}u_v+\sum_{b\in B}u_b,
 \label{eq:matching-dual}\\
 \text{subject to}\quad&
 u_v+u_w\geq c_e\quad(e=vw),\qquad
 u_v\in\mathbb R\quad(v\in V_{\rm int}),\qquad
 u_b\geq0\quad(b\in B).\nonumber
\end{align}
Finite-dimensional linear programming duality supplies an
optimal dual vector with objective value \(L\).
Define
\[
 x_e=\exp(c_e-u_v-u_w)\quad(e=vw),\qquad
 s_b=\exp(-u_b).
\]
All these numbers belong to \((0,1]\).  For every matching \(M\),
each internal vertex occurs through exactly one matching edge,
and each boundary vertex occurs either through a matching edge
or through its slack variable.  Hence
\begin{align}
 m_M(x,s)
 &=\exp\left(
       \sum_{e\in M}c_e
       -\sum_{v\in V_{\rm int}}u_v-\sum_{b\in B}u_b
      \right)\nonumber\\
 &=\exp\left(\sum_{e\in M}c_e-L\right).
 \label{eq:matching-normalization-certificate}
\end{align}
Every such monomial is at most one, and an optimal matching
makes it exactly one.  Moreover,
\[
 \widetilde P_I(x,s)=e^{-L}P_I(w)
 \qquad\text{for every }I.
\]
Thus \((x,s)\in Q\) has precisely the prescribed projective
Pl\"ucker image.  This proves that \(\Phi(Q)\) contains
\(\operatorname{Gr}_{>0}(k,n)\).

The set \(Q\) is compact, and
\[
 D=\sum_{M\in\mathcal M}m_M\geq1
\]
there, so \(\Phi\) is continuous.  Its image lies in \(X\)
by positive approximation, and is closed by compactness.
Since the positive Grassmannian is dense in \(X\),
\(\Phi(Q)=X\).

Finally, a product of numbers in \([0,1]\) is one exactly
when every factor is one.  Therefore
\[
 Q=\bigcup_{M\in\mathcal M}Q_M,\qquad
 Q_M=\{(x,s)\in[0,1]^{E\sqcup B}:m_M(x,s)=1\}.
\]
Each \(Q_M\) is the coordinate cube face obtained by fixing
the variables occurring in \(m_M\) to one.
Restricting a multiaffine polynomial to such a face preserves
multiaffinity and nonnegativity of its coefficients.
\end{proof}

\subsection{A multiaffine estimate on a cube}

A polynomial is \emph{multiaffine} if it has degree at most one
in each variable.

\begin{lemma}\label{lem:multiaffine-one-sided}
Let \(f\) be a real multiaffine polynomial on \([0,1]^r\),
and let \(g\) be a multiaffine polynomial with nonnegative
coefficients.  Suppose that, in a relative neighborhood of
\(q_0\in[0,1]^r\),
\[
 g(q)=0\quad\Longrightarrow\quad f(q)\geq0.
\]
Then \(f^-\leq Kg\) in a possibly smaller relative neighborhood
of \(q_0\), for some finite \(K\).
\end{lemma}

\begin{proof}
Partition the variables as \(q=(z,y)\), where
\(z_1,\ldots,z_d\) are exactly those which vanish at \(q_0\),
and all the coordinates of \(y_0\) are positive.
Choose \(0<\delta\leq1\) and a compact product neighborhood
\(Y\) of \(y_0\) in \((0,1]^{r-d}\), such that
\[
 [0,\delta]^d\times Y
\]
lies inside the neighborhood where the hypothesis holds.
Every coordinate of \(y\in Y\) has a fixed positive lower
bound.  This also accommodates coordinates equal to one at
\(q_0\), for which a one-sided interval is used.
If there are no \(z\)-variables, the formulas below have
the single index \(A=\varnothing\).

Write the nonzero monomials of \(g\) as
\[
 g(z,y)=\sum_{\alpha\in\mathcal E}
       \gamma_\alpha z_{B_\alpha}y_{T_\alpha},
 \qquad
 \gamma_\alpha>0,\quad
 z_B=\prod_{i\in B}z_i,\quad
 y_T=\prod_{j\in T}y_j.
\]
The supports \(B_\alpha,T_\alpha\) are sets because \(g\)
is multiaffine.  For each \(\alpha\) put
\[
 \mu_\alpha=\min_{y\in Y}y_{T_\alpha}>0.
\]
Empty products have value one.

For \(A\subseteq[d]\), let \(\mathbf1_A\in\mathbb R^d\) have
coordinate one on \(A\) and zero elsewhere.
For fixed \(y\), repeated affine interpolation in the
\(z\)-variables is the exact identity
\begin{equation}\label{eq:exact-multiaffine-interpolation}
 f(z,y)=
 \sum_{A\subseteq[d]} f(\delta\mathbf1_A,y)\lambda_A(z),
 \qquad
 \lambda_A(z)=
 \prod_{i\in A}\frac{z_i}{\delta}
 \prod_{i\notin A}\left(1-\frac{z_i}{\delta}\right).
\end{equation}
The numbers \(\lambda_A\) are nonnegative and sum to one.
Call \(A\) covered if \(B_\alpha\subseteq A\) for at least
one \(\alpha\in\mathcal E\).  If \(A\) is not covered,
every monomial of \(g\) vanishes at
\((\delta\mathbf1_A,y)\), for every \(y\in Y\).
The hypothesis therefore implies
\[
 f(\delta\mathbf1_A,y)\geq0
 \quad\text{for all uncovered }A.
\]

For each covered \(A\), choose one index \(\alpha(A)\)
with \(B_{\alpha(A)}\subseteq A\), and put
\[
 M_A=\max_{y\in Y}
       f^-(\delta\mathbf1_A,y)<\infty.
\]
Every factor in the interpolation weight is at most one,
so
\begin{align*}
 \lambda_A(z)
 &\leq
       \delta^{-|B_{\alpha(A)}|}
       z_{B_{\alpha(A)}}\\
 &\leq
 \frac{\delta^{-|B_{\alpha(A)}|}}
      {\gamma_{\alpha(A)}\mu_{\alpha(A)}}\,g(z,y).
\end{align*}
Using \eqref{eq:exact-multiaffine-interpolation} and discarding
the nonnegative vertex contributions now gives
\[
 f^-(z,y)
 \leq
 \sum_{\substack{A\subseteq[d]\\A\ {\rm covered}}}
        M_A\lambda_A(z)
 \leq K g(z,y),
\]
with the explicit finite constant
\begin{equation}\label{eq:explicit-cube-constant}
 K=
 \sum_{\substack{A\subseteq[d]\\A\ {\rm covered}}}
 \frac{M_A\delta^{-|B_{\alpha(A)}|}}
      {\gamma_{\alpha(A)}\mu_{\alpha(A)}}.
\end{equation}
If \(g\) is identically zero on this cube, the sum is empty;
all vertex values of \(f\) are nonnegative, so interpolation
gives \(f\geq0\) and the conclusion holds with \(K=0\).
\end{proof}

\subsection{Descent across the entire compact fiber}

\begin{proof}[Proof of Theorem~\ref{thm:signed-plucker-bound}]
Use the compact cover \(\Phi:Q\to X\) from
Proposition~\ref{prop:compact-matching-cover}.
Fix a cube face \(Q_M\) and a point
\(q_0\in Q_M\cap\Phi^{-1}(C_0)\).
On this face define
\[
 f=\sum_Ic_I\widetilde P_I,\qquad
 g=\sum_Ib_I\widetilde P_I.
\]
The numerator \(f\) is multiaffine, with possibly signed
coefficients, whereas \(g\) is multiaffine with nonnegative
coefficients.  Their common denominator is \(D>0\).
Continuity of \(\Phi\) pulls
\eqref{eq:signed-germ-hypothesis} back to a relative
neighborhood of \(q_0\) in \(Q_M\), where
\[
 g=0\quad\Longrightarrow\quad f\geq0.
\]
Lemma~\ref{lem:multiaffine-one-sided} gives
\(f^-\leq K_{q_0,M}g\) on a smaller relative neighborhood.
Dividing by \(D\) gives
\[
 N^-\circ\Phi\leq K_{q_0,M}\,G\circ\Phi
\]
on that neighborhood.

The fiber
\[
 F_M=Q_M\cap\Phi^{-1}(C_0)
\]
is compact.  If it is nonempty, finitely many of the preceding
relative neighborhoods cover it.  Let \(O_M\subseteq Q_M\)
be their union and let \(K_M\) be the maximum of their
constants.  The compact set \(Q_M\setminus O_M\) has compact
image which does not contain \(C_0\).  Therefore
\[
 V_M=X\setminus\Phi(Q_M\setminus O_M)
\]
is a neighborhood of \(C_0\), and
\(\Phi^{-1}(V_M)\cap Q_M\subseteq O_M\).
If \(F_M\) is empty, take
\(V_M=X\setminus\Phi(Q_M)\), again a neighborhood of \(C_0\).

There are only finitely many faces.  Intersect their
neighborhoods \(V_M\), and take the maximum of the constants
for the nonempty fibers.  This gives a neighborhood \(V\)
and a finite constant \(K\).
Every \(C\in V\) has a lift in \(Q\), by surjectivity.
Every such lift belongs to a face whose estimate is valid.
Consequently \(N^-(C)\leq K G(C)\), as asserted.
\end{proof}

The compact-fiber argument gives an estimate over a target neighborhood.

\begin{corollary}[Uniform estimate over a target neighborhood]
\label{cor:target-neighborhood-plucker-bound}
Let \(\pi:X\to T\) be continuous, where \(T=\pi(X)\) is
Hausdorff, and fix \(y_0\in T\).
Let \(G,N\) be the forms in
Theorem~\ref{thm:signed-plucker-bound}.
Suppose that for every \(C_0\in\pi^{-1}(y_0)\) there is a
relative neighborhood of \(C_0\) on which
\(G=0\) implies \(N\geq0\).
Then some neighborhood \(W\) of \(y_0\) and one finite
constant \(K\) satisfy
\[
 N^-(C)\leq K G(C)\qquad(C\in\pi^{-1}(W)).
\]
The analogous assertion \(F\leq KG\) holds for two nonnegative
linear Pl\"ucker forms when their local zero-set inclusions
hold at every point of \(\pi^{-1}(y_0)\).
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:signed-plucker-bound} at every point
of the compact fiber \(\pi^{-1}(y_0)\).
Finitely many resulting open neighborhoods cover that fiber;
let \(O\) be their union and \(K\) the maximum of their
constants.  The compact set \(\pi(X\setminus O)\) is closed
in \(T\) and omits \(y_0\).  Take
\[
 W=T\setminus\pi(X\setminus O).
\]
Then \(\pi^{-1}(W)\subseteq O\), which proves the estimate
simultaneously for all sources over \(W\).
Take \(N=-F\) for the final assertion.
\end{proof}

\begin{remark}\label{rem:downstairs-zero-set}
In particular, a zero-set or sign condition stated on a
target neighborhood and valid for its entire source inverse
image satisfies the corollary's hypothesis.  If the forms
themselves descend to \(T\), the resulting bound descends as
well.
The estimates are invariant under replacing every Pl\"ucker
coordinate by the same strictly positive local normalization,
because that common factor cancels.
\end{remark}

\begin{example}[A quadratic numerator]
\label{rem:nonlinear-one-sided-failure}
On \([0,1]^3\), let
\[
 g(x,y,z)=xyz,\qquad
 f(x,y,z)=x^2+y^2+z^2-\frac32(xy+yz+zx).
\]
On \(z=0\), for example,
\[
 f(x,y,0)=(x-y)^2+\frac12xy\geq0,
\]
and the other coordinate planes are identical after permuting
the variables.  Thus \(f\geq0\) wherever \(g=0\).
Along \(x=y=z=t>0\), however,
\[
 f(t,t,t)=-\frac32t^2,\qquad
 \frac{f^-(t,t,t)}{g(t,t,t)}=\frac{3}{2t}\longrightarrow\infty.
\]
\end{example}

\subsection{Smooth functions vanishing on a Pl\"ucker zero set}

\begin{theorem}[Smooth vanishing estimate]
\label{thm:smooth-vanishing-bound}
Let $C_0\in X=\Gr_{\geq0}(k,n)$ and
$G=\sum_I b_Ip_I$ with $b_I\geq0$.  Let $F$ be a smooth real-valued
function on a neighborhood of $C_0$ in the real Grassmannian.
If $F=0$ on the germ of $\{C\in X:G(C)=0\}$ at $C_0$, then
there are a neighborhood $V$ of $C_0$ in $X$ and $K<\infty$
such that
\[
 |F(C)|\leq K G(C)\qquad(C\in V).
\]
With $G$ fixed, the conclusion is locally uniform for a smooth family
$F(C,t)$, with $t$ in an open Euclidean parameter domain, when the
vanishing hypothesis holds on the full product germ near $(C_0,t_0)$.
\end{theorem}

\begin{proof}
Use the compact matching cover $\Phi:Q\to X$ constructed in
Proposition~\ref{prop:compact-matching-cover}.  Fix a cube face
$Q_M$ and $q_0\in Q_M\cap\Phi^{-1}(C_0)$.  The matching
polynomials satisfy the Pl\"ucker relations identically: the
relations hold for all positive parameters, hence as polynomial
identities.  Their sum $D$ is nonzero near $q_0$.  Thus $\Phi$
extends smoothly near $q_0$ as a map to the real Grassmannian,
and $f=F\circ\Phi$ is smooth there.

As in the proof of Theorem~\ref{thm:signed-plucker-bound}, write
the free face coordinates as $(z,y)$, where $z_1,\ldots,z_s$
vanish at $q_0$ and every coordinate of $y$ is bounded away
from zero.  The numerator of $G\circ\Phi$ is a positive
squarefree sum
\[
 g(z,y)=\sum_{B\in\mathcal B}c_B(y)z_B,
 \qquad z_B=\prod_{i\in B}z_i,
 \qquad c_B(y)\geq c_*>0
\]
on a sufficiently small compact box.  If $g(q_0)>0$, the
estimate follows immediately from boundedness of $f$ and a
positive lower bound for $g$.  If $g$ vanishes identically on
the face, the hypothesis gives $f=0$ on a neighborhood of $q_0$
in that face.  We may therefore
assume that $\mathcal B$ is nonempty and all its members are
nonempty.  Shrink the box so that $0\leq z_i\leq\delta\leq1$
and the vanishing hypothesis holds on it.

Let $E_i$ be the evaluation operator setting $z_i$ equal to zero,
and let $I$ be the identity operator on functions. These commuting
operators give the anchored decomposition
\begin{equation}\label{eq:anchored-smooth-decomposition}
 f=\sum_{A\subseteq[s]}f_A,
 \qquad
 f_A=\prod_{i\in A}(I-E_i)\prod_{i\notin A}E_i f.
\end{equation}
Indeed, the sum is the expansion of
$\prod_i(E_i+(I-E_i))f=f$.
If no member $B\in\mathcal B$ is contained in $A$, then $g$
vanishes on the coordinate face where $z_i=0$ for $i\notin A$.
The hypothesis makes the restriction of $f$ to that face zero.
Every term used to form $f_A$ is a further restriction of that
same zero function, so $f_A=0$.

For each remaining $A$, choose $B(A)\in\mathcal B$ with
$B(A)\subseteq A$, and write
$\partial_A=\prod_{i\in A}\partial/\partial z_i$.
Repeated use of the fundamental theorem of
calculus gives
\[
 f_A(z,y)=z_A\int_{[0,1]^A}
  (\partial_A f)(u_A,0_{[s]\setminus A},y)
  \prod_{i\in A}dt_i,
 \qquad u_i=t_i z_i\ (i\in A).
\]
All the displayed mixed derivatives are bounded on the chosen
compact box; write $M_A$ for a bound for $|\partial_A f|$.
Since $0\leq z_i\leq1$,
\[
 |f_A(z,y)|\leq M_A z_A
     \leq M_A z_{B(A)}
     \leq \frac{M_A}{c_*}g(z,y).
\]
Summing \eqref{eq:anchored-smooth-decomposition} proves
$|f|\leq K_0g$ on the chosen box in the face, with constants depending
on derivatives
of order at most $s$. Since
$G\circ\Phi=g/D$ and $D$ has a uniform upper bound on $Q$,
this is the required local estimate on $Q_M$.

For each face, cover its compact fiber over $C_0$ by finitely
many such neighborhoods and take the maximum of their constants.
The image of the complementary compact set is closed and omits
$C_0$.  Intersect the resulting target neighborhoods over the
finitely many faces.  Every lift of every point of this smaller
neighborhood then satisfies the estimate, and surjectivity of
$\Phi$ gives the asserted inequality on $X$.

Additional smooth parameters can be included in the $y$ variables
for the derivative bounds, on a compact parameter neighborhood.
The same finite-cover argument applied to $\Phi$ times the
identity proves the uniform assertion.
\end{proof}

\section{Uniform lifting with a fixed lower plane}
\label{sec:fixed-lower}

Hoffman's theorem gives error bounds for fixed systems of linear
inequalities \cite{Hoffman52}. For the extension cones below,
positive projection gives a constant depending only on the external
matrix, uniformly over all nonnegative lower planes.

Let $Z$ be a positive $n\times d$ matrix and $0\leq p<d\leq n$.
For an oriented $B\in\Gr_{\geq0}(p,n)$, identify $\R^n/B$ with
$B^\perp$ using the Euclidean inner product.  If $b_1,\ldots,b_p$
is a positively oriented basis of $B$, put
\[
 K_B=\{x\in B^\perp:
       b_1\wedge\cdots\wedge b_p\wedge x\geq0\}.
\]
The inequality means that every ordered coordinate of the displayed
exterior vector is nonnegative.  It is independent of the chosen
positive basis.  The zero vector is included.  Let $P_{BZ}$ be
orthogonal projection onto the row space $BZ\subset\R^d$, and define
\[
 T_Bx=xZ(I-P_{BZ})\in(BZ)^\perp,
 \qquad F_B(y)=\{x\in K_B:T_Bx=y\}.
\]
All vectors in this section are row vectors when multiplied by $Z$.
For $p=0$ the empty wedge is $1$, $K_B=\R_{\geq0}^n$, and
$P_{BZ}=0$.

For nonempty compact subsets $K,L$ of a Euclidean space, write
\[
 d_H(K,L)=\max\left\{
   \sup_{x\in K}\operatorname{dist}(x,L),
   \sup_{y\in L}\operatorname{dist}(y,K)\right\}.
\]

\begin{theorem}[Uniform lifting in a fixed extension cone]
\label{thm:fixed-lower-lifting}
There is $a_Z>0$, depending only on $Z$, such that for every
$0\leq p<d$ and every $B\in\Gr_{\geq0}(p,n)$ the following hold.
Each feasible fiber $F_B(y)$ is compact.  Given feasible outputs
$y_0,y_1\in T_B(K_B)$ and any $x_0\in F_B(y_0)$, there is a path
$x:[0,1]\to K_B$ satisfying
\[
 x(0)=x_0,\qquad
 T_Bx(s)=(1-s)y_0+sy_1,
\]
whose Lipschitz constant is at most $a_Z^{-1}\|y_1-y_0\|$.
In particular,
\begin{equation}\label{eq:fixed-lower-hausdorff}
 d_H\bigl(F_B(y_0),F_B(y_1)\bigr)
 \leq a_Z^{-1}\|y_1-y_0\|.
\end{equation}
\end{theorem}

\subsection{Ordered rays of the extension cone}

\begin{lemma}[Ordered extension rays]
\label{lem:ordered-extension-rays}
For every $B\in\Gr_{\geq0}(p,n)$, the cone $K_B$ is simplicial
in its linear span.  Its linearly independent generating rays
can be ordered as $h_1,\ldots,h_q$ so that for every
$i_1<\cdots<i_s$ the matrix with ordered rows
\[
 [\,B;h_{i_1};\ldots;h_{i_s}\,]
\]
has rank $p+s$ and nonnegative maximal minors.  Here $B$ in
the matrix denotes any positively oriented frame of the plane.
At a degenerate plane it is possible that $q<n-p$.
\end{lemma}

\begin{proof}
For $p=0$ use the coordinate rays in their natural order.
Suppose $p>0$.  We use the Le-network parametrization of a
nonnegative Grassmann cell, in the form of
\cite[Definitions 4.6, 6.1, 6.3 and Theorem 6.5]{Post06}.
The input from that theorem is the following: each cell has a
unique Le diagram, positive edge weights modulo internal vertex
gauge parametrize its points bijectively, and boundary measurement
has nonnegative ordered maximal minors.  A boundary-measurement
entry has the sign $(-1)^a$ times its path sum, where $a$ is the
number of boundary sources strictly between its source and sink.
Pivot columns are the identity columns.
For the proof choose this boundary-measurement frame for $B$.
Changing to any other positive frame multiplies every extension
minor by one common positive determinant and changes no cone.

Rotate the usual diagram by $180$ degrees.  Paths now move up
and right, old source labels decrease from top to bottom, and
old nonpivot column labels increase from left to right.  A
filled box is a network vertex.  The Le rule forbids a zero
box having both a filled box to its right in the same row
and a filled box below it in the same column.  Choose the
positive network of $B$ and fix its edge gauge.

Call an old nonpivot column \emph{available} if placing a
filled box in a new full bottom row in that column violates
no Le rule.  More explicitly, a column is unavailable if an
old zero in that column has an old filled box to its right.
Old pivot columns are excluded.  Let $U$ be the set of
available columns.  Any subset of $U$ may be filled in the
new bottom row: a new forbidden pattern at an old zero is
exactly the obstruction just excluded, and a zero in the
bottom row has no filled box below it.  These exhaust the
possible new forbidden patterns.

Add an artificial pivot column $0$ before all old columns,
with its new source in the bottom row.  Normalize the new
horizontal chain to have weight $1$ on every segment, and
assign weight $t_u\geq0$ to its upward exit at $u\in U$.
This gauge is well defined: keep the old vertex gauge fixed
and determine the new vertex gauges successively along the
horizontal chain.  Every old source path stays in the old
network.  A new source path reaching an old boundary sink
leaves the bottom row at exactly one exit and never returns.
Consequently its old-coordinate response is linear in all
the exit weights at once.  In the quotient by $B$ write it,
with the positive extension orientation, as
\begin{equation}\label{eq:single-outlet-decomposition}
 [h(t)]=\sum_{u\in U}t_u[h_u].
\end{equation}
The identity entry in the artificial pivot column is the
length-zero pivot path; it is not an additional boundary sink.

To check the orientation and completeness, use the augmented
matrix
\[
 \widetilde B(h)=
 \begin{pmatrix}0&B\\(-1)^p&h\end{pmatrix}.
\]
For every old $p$-set $I$ and old $(p+1)$-set $J$, expansion
in the artificial column gives
\begin{equation}\label{eq:augmented-extension-minors}
 \Delta_{\{0\}\cup I}(\widetilde B(h))=\Delta_I(B),
 \qquad
 \Delta_J(\widetilde B(h))=\det[B;h]_J.
\end{equation}
Thus the bottom-row network with nonnegative exit weights
produces elements of $K_B$.  Zero exit weights follow by
continuity from positive weights.

Conversely, let $[h]\ne0$ belong to the cone.  Equations
\eqref{eq:augmented-extension-minors} show that
$\widetilde B(h)$ is a nonnegative $(p+1)$-plane.
Column $0$ is not a loop, since some $\Delta_I(B)>0$, and
is not a coloop, since some $\det[B;h]_J>0$.
Its lexicographically first basis contains $0$, so in its
rotated Le diagram this source is the bottom source.
Contracting column $0$ deletes that bottom row and the
artificial column.  The remaining network measures $B$:
in a path family for a minor containing $0$, the pivot
path at $0$ is fixed and the other paths stay in the upper
network.  This also follows directly from the first identity
in \eqref{eq:augmented-extension-minors}.

Uniqueness in the Le parametrization therefore identifies the
upper diagram with that of $B$ and its positive weights,
modulo gauge, with the fixed weights of $B$.  Its bottom
exits must lie in $U$.  After fixing the upper gauge, normalize
the bottom horizontal segments to $1$ as above.  The remaining
exit weights are positive; give unused columns weight zero.
This proves \eqref{eq:single-outlet-decomposition} for every
element of the cone.  The zero element is obtained by making
all exit weights zero.

The classes $[h_u]$ are independent.  Indeed, a relation
$\sum_ua_u[h_u]=0$ would make two different strictly positive
exit lists $t$ and $t+\epsilon a$ give the same augmented
Grassmannian point for sufficiently small nonzero $\epsilon$.
Their fixed upper gauge and unit bottom horizontal weights
leave no gauge freedom.  This contradicts injectivity of the
positive parametrization for that Le diagram.  Hence $K_B$
is the simplicial cone generated by these classes.

It remains to verify the simultaneous signs.  Order $U$ by
increasing old column label and select $u_1<\cdots<u_s$.
Add $s$ full bottom rows.  Their artificial source labels
$c_1<\cdots<c_s$ all precede the old labels; from top to
bottom the new sources are $c_s,\ldots,c_1$.
In the $i$th new row counted from the top put just one
filled box, at $u_i$, with the unit exit weights of the
single-outlet construction.

This is a Le diagram.  The condition at old zero boxes is
the availability of the selected columns.  At a zero in a
new row with outlet $u_i$, a filled box to its right requires
the zero to be left of $u_i$.  All lower outlets lie to the
right of $u_i$, so none is below that zero.  A path from a
new source goes to its single outlet and then upward.  It
passes above the other new rows to the right of their outlets,
where their horizontal segments have already ended.  It thus
acquires no extra branch, and its old-coordinate response is
the same single-outlet response as before.

Let $g_u$ be that response when the one artificial source
is listed first.  Moving its row after the $p$ old rows
gives $h_u=(-1)^p g_u$.  In the simultaneous network, the
source $c_j$ has $s-j$ additional artificial sources between
it and every old sink.  Its old-coordinate row is therefore
\[
 (-1)^{s-j}g_{u_{s+1-j}}
   =(-1)^{s-j+p}h_{u_{s+1-j}}.
\]
The old-column part of the boundary matrix is, in its row order,
\[
 \begin{pmatrix}
 (-1)^{s-1+p}h_{u_s}\\
 (-1)^{s-2+p}h_{u_{s-1}}\\
 \vdots\\
 (-1)^p h_{u_1}\\ B
 \end{pmatrix}.
\]
Moving $B$ to the front contributes $(-1)^{ps}$, reversing
the $s$ new rows contributes $(-1)^{s(s-1)/2}$, and their
displayed scalings contribute $(-1)^{ps+s(s-1)/2}$.  The
total sign is $(-1)^{2ps+s(s-1)}=1$.  Every maximal minor
of $[B;h_{u_1};\ldots;h_{u_s}]$ is consequently nonnegative.
Independence of the classes proves its rank is $p+s$.
Replacing any representative by its orthogonal projection
to $B^\perp$ only adds old rows, and preserves all these
maximal minors.
\end{proof}

\subsection{A uniform quotient bound and full path lifting}

For $1\leq r\leq d$, the set of pairs
\[
 \{(W,w):W\in\Gr_{\geq0}(r,n),\ w\in W,\ \|w\|=1\}
\]
is compact.  Positive projection, Lemma~\ref{lem:positive-projection},
is injective on every such $W$.  Hence the following number is
strictly positive:
\begin{equation}\label{eq:uniform-positive-transversality}
 a_Z=\min_{1\leq r\leq d}
 \min_{\substack{W\in\Gr_{\geq0}(r,n)\\w\in W,\ \|w\|=1}}
 \|wZ\|>0.
\end{equation}
If a nonnegative subspace $S$ of dimension at most $d$ contains
$B$, then every $x\in S\cap B^\perp$ satisfies
\begin{equation}\label{eq:uniform-quotient-transversality}
 \|T_Bx\|=\inf_{b\in B}\|(x+b)Z\|
 \geq a_Z\inf_{b\in B}\|x+b\|=a_Z\|x\|.
\end{equation}
For $x\ne0$ in $K_B$, take $S=B+\R x$, which is nonnegative
of dimension $p+1\leq d$.  Thus each fiber is bounded by
$\|x\|\leq a_Z^{-1}\|y\|$; it is closed, and hence compact.

\begin{proof}[Proof of Theorem~\ref{thm:fixed-lower-lifting}]
Only the lifting assertion remains.  Put $e=y_1-y_0$ and
$L=a_Z^{-1}\|e\|$.  If $e=0$, the constant path suffices.
Suppose a partial lift has reached $x\in F_B(y_0+se)$ at
time $s<1$.  Choose any $x_1\in F_B(y_1)$.  The vector
$(x_1-x)/(1-s)$ is in the tangent cone of $K_B$ at $x$
and maps to $e$ under $T_B$.

Use the ordered rays of Lemma~\ref{lem:ordered-extension-rays}
and write $x=\sum_i\alpha_i h_i$, $\alpha_i\geq0$.  Its
tangent cone is generated by all $h_i$, together with $-h_i$
for the indices for which $\alpha_i>0$.  A finite nonnegative
combination of their images equals $e$.  Eliminate linear
dependences from such a combination until the used images
are independent: for a dependence among the used generators,
subtract a suitable multiple from the positive coefficient
list until one coefficient first becomes zero, preserving
the other coefficients and the represented vector.  Repeating
terminates with at most $d-p$ generators, since the output
space has dimension $d-p$.

Let $v$ be the same combination of the signed source rays.
Then $T_Bv=e$ and $v$ is a tangent direction at $x$.
Opposite images from the same ray cannot both occur in an
independent list.  Thus $v$ lies in the span of at most $d-p$
distinct ray classes.  Their simultaneous span with $B$ is
nonnegative by Lemma~\ref{lem:ordered-extension-rays} and has
dimension at most $d$.  Equation
\eqref{eq:uniform-quotient-transversality} gives
\[
 \|v\|\leq a_Z^{-1}\|T_Bv\|=L.
\]
In ray coordinates the only possibly negative components of
$v$ are at indices with $\alpha_i>0$.  Hence $x+tv\in K_B$
for all sufficiently small $t\geq0$.  This extends the partial
lift by an affine segment with the same Lipschitz bound.

Let $s_*$ be the supremum of times on which an $L$-Lipschitz lift starting at
$x_0$ exists.  Choose such paths on intervals tending to
$[0,s_*]$ and extend them constantly to that interval.
They are uniformly $L$-Lipschitz and bounded by $\|x_0\|+L$.
Arzel\`a--Ascoli gives a uniformly convergent subsequence.
Its limit stays in the closed cone and has the prescribed
output at every time below $s_*$, and then at $s_*$ by
continuity.  If $s_*<1$, the preceding affine extension
contradicts its definition.  Thus $s_*=1$.

The endpoint is within $L$ of the prescribed $x_0$.  Taking
the supremum over $x_0\in F_B(y_0)$ proves one directed
Hausdorff estimate; reversing $y_0,y_1$ proves the other.
This proves \eqref{eq:fixed-lower-hausdorff}.
\end{proof}

For a linear functional $\ell$ and a nonempty compact set $F$, put
\[
 \operatorname{osc}_F\ell=\sup_{x\in F}\ell(x)-\inf_{x\in F}\ell(x).
\]
The norm $\|\ell\|$ is its Euclidean dual norm.

\begin{corollary}[Oscillation on two fibers]
\label{cor:fixed-lower-oscillation}
For a linear functional $\ell$ on $B^\perp$ and two feasible
outputs for the same $B$,
\[
 \operatorname{osc}_{F_B(y_1)}\ell
 \leq \operatorname{osc}_{F_B(y_0)}\ell
       +2\|\ell\|a_Z^{-1}\|y_1-y_0\|.
\]
\end{corollary}

\begin{proof}
Approximate each of two points of $F_B(y_1)$ by a point of
$F_B(y_0)$ using \eqref{eq:fixed-lower-hausdorff}, and apply
the triangle inequality to their functional difference.
\end{proof}

\begin{example}[A change in the extension cone]
Let $B_t=\R(1,0,t)\subset\R^3$.  The three ordered extension
minors of a row $h$ are
\[
 h_2,\qquad h_3-th_1,\qquad -th_2.
\]
For $t>0$ their nonnegativity forces $h_2=0$.
At $t=0$ the row $e_2$ is an allowed extension.
It is orthogonal to every $B_t$ and cannot be approached by
the extension cones at positive $t$.  Thus varying the lower
plane can introduce new rays.
\end{example}

\subsection{Boundary fibers and their width}

Keep the lower plane $B$ fixed, and put
$E_B=(BZ)^\perp$, $\mathcal C_B=T_B(K_B)$, and $D=d-p$.
The boundary and distance in the next statement are taken in $E_B$,
even when $\mathcal C_B$ has smaller dimension.
For a nonempty compact set $K$, its diameter is
$\operatorname{diam}K=\sup_{x,x'\in K}\|x-x'\|$.

\begin{corollary}[Boundary uniqueness and a width estimate]
\label{cor:fixed-lower-width}
Every $y\in\partial\mathcal C_B$ has exactly one lift in $K_B$.
For every $y\in\mathcal C_B$,
\begin{equation}\label{eq:fixed-lower-width}
 \operatorname{diam}F_B(y)
 \leq 2a_Z^{-1}\operatorname{dist}(y,\partial\mathcal C_B).
\end{equation}
Consequently, if $0\ne\lambda\in E_B^*$ is nonnegative on
$\mathcal C_B$, then
\[
 \operatorname{diam}F_B(y)\,\|\lambda\|
 \leq 2a_Z^{-1}\lambda(y).
\]
\end{corollary}

\begin{proof}
Let $h_1,\ldots,h_q$ be the distinct ordered rays in
Lemma~\ref{lem:ordered-extension-rays}.  The images of any
$s\leq D$ of these rays are independent: their span with $B$
is nonnegative of dimension $p+s\leq d$, and
\eqref{eq:uniform-quotient-transversality} is injective on
its intersection with $B^\perp$.  Thus if $q\leq D$, the
map is injective on $\operatorname{span}K_B$ and every fiber
is a singleton.  This includes $q=0$.

Suppose $q>D$.  The cone $\mathcal C_B$ is full dimensional
and closed.  Indeed, if $y_j\to y$ and $x_j\in F_B(y_j)$,
then $\|x_j\|\leq a_Z^{-1}\|y_j\|$ gives a convergent
subsequence with limit in $F_B(y)$.  The cone is pointed:
opposite images of two nonzero cone vectors would make
their nonzero sum a cone vector in $\ker T_B$, contrary to
the same bound.  At a boundary point $y_b$ choose a nonzero
supporting functional $\mu\geq0$ on $\mathcal C_B$ with
$\mu(y_b)=0$.  A representation
$y_b=\sum_i\alpha_iT_Bh_i$, $\alpha_i\geq0$, can use only
ray images in $\ker\mu$.  There are at most $D-1$ such
images, since any $D$ are independent.  They are themselves
independent, so the coefficients, and hence the lift, are
unique.

The cone has nonempty boundary.  Take a boundary point $y_b$
nearest to $y$ and write $F_B(y_b)=\{x_b\}$.  By
\eqref{eq:fixed-lower-hausdorff}, every $x\in F_B(y)$ satisfies
$\|x-x_b\|\leq a_Z^{-1}\|y-y_b\|$.  The triangle
inequality gives \eqref{eq:fixed-lower-width}.  For a
lower-dimensional cone the right side is zero and the
singleton assertion already proves this estimate.  Finally,
let $v_\lambda\in E_B$ be the vector with
$\lambda(x)=\langle v_\lambda,x\rangle$. Starting at $y$ and
moving in direction $-v_\lambda/\|v_\lambda\|$, one reaches
$\ker\lambda$ after distance
$\lambda(y)/\|\lambda\|$.  This segment meets
$\partial\mathcal C_B$ by that time, because the cone is
contained in $\{\lambda\geq0\}$.  Substitute the resulting
distance bound in \eqref{eq:fixed-lower-width}.
\end{proof}

\subsection{A uniformly Lipschitz logarithmic center}

Choose one nonzero generator on each ordered ray and fix
weights $\nu_1,\ldots,\nu_q>0$.  In orthonormal column
coordinates write $R\alpha=\sum_i\alpha_i h_i$ and
$F=T_BR:\R^q\to L$, where
$L=\operatorname{span}\mathcal C_B$. The columns of the matrix
$F$ in these bases are denoted $F_i$. Write
$\operatorname{relint}\mathcal C_B$ for the interior of
$\mathcal C_B$ in $L$. The preceding independence argument gives
$f=\dim L=\min(q,D)$.

\begin{theorem}[A fixed-plane center section]
\label{thm:fixed-lower-center}
For $y\in\operatorname{relint}\mathcal C_B$ let
\begin{equation}\label{eq:fixed-lower-logcenter}
 \alpha(y)=\underset{F\alpha=y,\ \alpha_i>0}{\arg\min}
             \left(-\sum_{i=1}^q\nu_i\log\alpha_i\right).
\end{equation}
For $q>0$ this minimizer exists and is unique.  The section
$s_{B,\nu}(y)=R\alpha(y)$ extends uniquely to the closed
cone, satisfies $s_{B,\nu}(y)\in F_B(y)$, and obeys
\begin{equation}\label{eq:fixed-lower-center-lipschitz}
 \|s_{B,\nu}(y_1)-s_{B,\nu}(y_0)\|
 \leq a_Z^{-1}\|y_1-y_0\|.
\end{equation}
For $q=0$ the same assertion holds with $s_{B,\nu}(0)=0$.
Both the plane and the weights are fixed when outputs are
compared; the constant is independent of these choices.
\end{theorem}

\begin{proof}
Assume $q>0$, so $f>0$. For $I\subseteq[q]$ with $|I|=f$,
let $F_I$ consist of the columns indexed by $I$, in increasing
order. Every such submatrix is invertible.
Let $E_I:\R^f\to\R^q$ insert coordinates
at the indices of $I$ in their increasing order.  For an
arbitrary positive diagonal $W=\operatorname{diag}(w_i)$ put
\[
 M=FWF^T,\qquad
 \omega_I=\frac{\det(F_I)^2\prod_{i\in I}w_i}{\det M}.
\]
Cauchy--Binet gives $\omega_I>0$ and $\sum_I\omega_I=1$.
The determinantal basis-average formula of Ben-Tal and Teboulle
\cite{BenTalTeboulle90} takes the form
\begin{equation}\label{eq:fixed-lower-basis-average}
 WF^TM^{-1}=\sum_{|I|=f}\omega_I E_I F_I^{-1}.
\end{equation}
To verify it, differentiate
$\det M=\sum_I\det(F_I)^2\prod_{i\in I}w_i$ with respect
to the entries of $F$, keeping $W$ fixed.  The two gradient
matrices are respectively
\[
 2\det M\,M^{-1}FW,
 \qquad
 2\sum_I\det(F_I)^2\Bigl(\prod_{i\in I}w_i\Bigr)
          F_I^{-T}E_I^T.
\]
Transposing and dividing by $2\det M$ proves
\eqref{eq:fixed-lower-basis-average}.

For $e\in L$, the vector $x=RE_I F_I^{-1}e$ lies in the
span of the selected $f$ rays, has $T_Bx=e$, and belongs
to a nonnegative span with $B$ of dimension $p+f\leq d$.
Equation~\eqref{eq:uniform-quotient-transversality} therefore
gives $\|RE_I F_I^{-1}e\|\leq a_Z^{-1}\|e\|$.
Taking the convex average in
\eqref{eq:fixed-lower-basis-average} yields
\begin{equation}\label{eq:fixed-lower-weighted-inverse}
 \|RWF^T(FWF^T)^{-1}\|_{\mathrm{op}}\leq a_Z^{-1}.
\end{equation}

For $y\in\operatorname{relint}\mathcal C_B$, there is a
strictly positive feasible coefficient vector.  Indeed,
for small $\epsilon>0$ the vector
$y-\epsilon\sum_i F_i$ is still in $\mathcal C_B$; add
$\epsilon$ to every coefficient of a nonnegative
representation of that vector.  The closed coefficient
fiber is compact, since $R$ is injective and $F_B(y)$ is
compact.  On it the objective in
\eqref{eq:fixed-lower-logcenter} tends to $+\infty$ whenever
a coefficient tends to zero: the other coefficients remain
bounded.  Hence an interior minimizer exists.  Its strictly
positive Hessian makes it unique.

The multiplier equations are
$F\alpha=y$ and $F^T\lambda=(\nu_i/\alpha_i)_i$.
Their Jacobian is invertible: if
$Hv+F^T\eta=0$ and $Fv=0$, where
$H=\operatorname{diag}(\nu_i/\alpha_i^2)$, then
$v^THv=0$, so $v=0$, and full row rank gives $\eta=0$.
The implicit function theorem thus makes $\alpha(y)$ smooth
on the relative interior.  Holding $B,F,\nu$ fixed and putting
$W=H^{-1}$, differentiation gives
\[
 F^T\,d\lambda=-W^{-1}d\alpha,\qquad
 F\,d\alpha=dy,\qquad
 d\alpha=WF^T(FWF^T)^{-1}dy.
\]
By \eqref{eq:fixed-lower-weighted-inverse},
$\|ds_{B,\nu}\|_{\mathrm{op}}\leq a_Z^{-1}$.
Integrating on a segment in the convex relative interior
proves \eqref{eq:fixed-lower-center-lipschitz} there.
The relative interior is dense in the cone, so the Lipschitz
map has a unique extension to its closure.  The defining
equalities and inequalities pass to limits, giving
$s_{B,\nu}(y)\in F_B(y)$ and the same Lipschitz bound.
\end{proof}

In particular,
$H_t(x)=(1-t)x+t\,s_{B,\nu}(T_Bx)$ is a continuous strong
deformation retraction of $K_B$ onto the image of the section.
It preserves every output, because each segment lies in its
convex fiber.

\appendix
\section{A rational certificate}\label{sec:certificate}

We specialize the construction in Section~\ref{sec:corank3} to
$(n,k,m)=(9,2,4)$. The tables list all $84$ maximal minors on each
side of alternating duality and every nonzero entry of the second
and sixth additive compounds. In the tables, a string such as $125$ denotes the
increasing subset $\{1,2,5\}$; every index lies in $[9]$, so this
notation is unambiguous.

\subsection{The polygon and its cyclic operator}

Take the rows of $R$ to be
\[
 r_i=(1,i,i^2+\tfrac1{10}\mathbf1_{\{i=5\}}),\qquad 1\leq i\leq9.
\]
Here $\mathbf1_{\{i=5\}}$ equals one for $i=5$ and zero otherwise.
The centroid and the matrix acting on the three-plane are
\[
 p=(1,5,\tfrac{2851}{90}),\qquad
 \Lambda=\begin{pmatrix}1&5&2851/90\\0&0&0\\0&0&0\end{pmatrix}.
\]
Use cyclic subscripts and put
\[
 E_i=\det(r_i,r_{i+1},p),\quad
 T_i=\det(r_{i-1},r_i,r_{i+1}),\quad
 a_i=E_i/T_i,\quad b_i=E_{i-1}/T_i,\quad c_i=1-a_i-b_i.
\]
The following table gives all the entries of $Q$: its only nonzero
entries are $Q_{i,i-1}=a_i$, $Q_{ii}=c_i$, and $Q_{i,i+1}=b_i$,
with indices interpreted modulo nine. The positive diagonal
symmetrizer is $D=\operatorname{diag}(d_1,\ldots,d_9)$, where
$d_i^2=E_{i-1}E_i/T_i$.

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrrrrrr}
\toprule
$i$ & $E_i$ & $T_i$ & $a_i$ & $b_i$ & $c_i$ & $d_i^2$\\
\midrule
\endfirsthead
\toprule
$i$ & $E_i$ & $T_i$ & $a_i$ & $b_i$ & $c_i$ & $d_i^2$\\
\midrule
\endhead
\midrule\multicolumn{7}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$1$ & $\frac{1681}{90}$ & $56$ & $\frac{1681}{5040}$ & $\frac{839}{630}$ & $- \frac{479}{720}$ & $\frac{1410359}{56700}$\\
$2$ & $\frac{1141}{90}$ & $2$ & $\frac{1141}{180}$ & $\frac{1681}{180}$ & $- \frac{1321}{90}$ & $\frac{1918021}{16200}$\\
$3$ & $\frac{781}{90}$ & $2$ & $\frac{781}{180}$ & $\frac{1141}{180}$ & $- \frac{871}{90}$ & $\frac{891121}{16200}$\\
$4$ & $\frac{296}{45}$ & $\frac{21}{10}$ & $\frac{592}{189}$ & $\frac{781}{189}$ & $- \frac{1184}{189}$ & $\frac{231176}{8505}$\\
$5$ & $\frac{296}{45}$ & $\frac{9}{5}$ & $\frac{296}{81}$ & $\frac{296}{81}$ & $- \frac{511}{81}$ & $\frac{87616}{3645}$\\
$6$ & $\frac{781}{90}$ & $\frac{21}{10}$ & $\frac{781}{189}$ & $\frac{592}{189}$ & $- \frac{1184}{189}$ & $\frac{231176}{8505}$\\
$7$ & $\frac{1141}{90}$ & $2$ & $\frac{1141}{180}$ & $\frac{781}{180}$ & $- \frac{871}{90}$ & $\frac{891121}{16200}$\\
$8$ & $\frac{1681}{90}$ & $2$ & $\frac{1681}{180}$ & $\frac{1141}{180}$ & $- \frac{1321}{90}$ & $\frac{1918021}{16200}$\\
$9$ & $\frac{3356}{45}$ & $56$ & $\frac{839}{630}$ & $\frac{1681}{5040}$ & $- \frac{479}{720}$ & $\frac{1410359}{56700}$\\
\end{longtable}
\endgroup

For each of the nine rows the identities
\[
 a_i+b_i+c_i=1,\quad
 a_i(i-1)_{\rm cyc}+c_i i+b_i(i+1)_{\rm cyc}=5,
\]
and
\[
 a_i\,y_{i-1}+c_i\,y_i+b_i\,y_{i+1}=2851/90
 \quad\left(y_i=i^2+\tfrac1{10}\mathbf1_{\{i=5\}}\right)
\]
give $QR=R\Lambda$. Here $(0)_{\rm cyc}=9$ and
$(10)_{\rm cyc}=1$. Symmetry of $D^{-1}QD$ follows entry by entry
from the nine positive common values
$b_i d_{i+1}^2=a_{i+1}d_i^2$ in the next table.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrr}
\toprule
$i$ & $i+1\pmod9$ & $b_i d_{i+1}^2=a_{i+1}d_i^2$\\
\midrule
\endfirsthead
\toprule
$i$ & $i+1\pmod9$ & $b_i d_{i+1}^2=a_{i+1}d_i^2$\\
\midrule
\endhead
\midrule\multicolumn{3}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$1$ & $2$ & $\frac{229888517}{1458000}$\\
$2$ & $3$ & $\frac{1497974401}{2916000}$\\
$3$ & $4$ & $\frac{9420422}{54675}$\\
$4$ & $5$ & $\frac{68428096}{688905}$\\
$5$ & $6$ & $\frac{68428096}{688905}$\\
$6$ & $7$ & $\frac{9420422}{54675}$\\
$7$ & $8$ & $\frac{1497974401}{2916000}$\\
$8$ & $9$ & $\frac{229888517}{1458000}$\\
$9$ & $1$ & $\frac{2370813479}{285768000}$\\
\end{longtable}
\endgroup

\subsection{The positive external matrix}

With $A_9=\operatorname{diag}(1,-1,1,-1,1,-1,1,-1,1)$ as in
\eqref{eq:alternating-dual}, put $K=A_9R$ and
$J=(-A_9QA_9)^{\mathsf T}$. Thus $J_{ii}=-c_i$;
for $i=1,\ldots,8$,
\[
 J_{i,i+1}=a_{i+1},\qquad J_{i+1,i}=b_i,
\]
while $J_{1,9}=-b_9$ and $J_{9,1}=-a_1$.
Every other entry is zero. These formulas and the preceding table
specify all $81$ entries of $J$.
Choose the following external matrix:

\[Z=\begin{pmatrix}
1 & - \frac{61}{20} & 6 & -10 & 15 & -21 \\
3 & - \frac{81}{10} & 15 & -24 & 35 & -48 \\
3 & - \frac{121}{20} & 10 & -15 & 21 & -28 \\
1 & 0 & 0 & 0 & 0 & 0 \\
0 & 1 & 0 & 0 & 0 & 0 \\
0 & 0 & 1 & 0 & 0 & 0 \\
0 & 0 & 0 & 1 & 0 & 0 \\
0 & 0 & 0 & 0 & 1 & 0 \\
0 & 0 & 0 & 0 & 0 & 1
\end{pmatrix}.\]

The last six rows form the identity matrix. Direct substitution of
the first three rows gives $K^{\mathsf T}Z=0$. In fact the three
relations, applied to any column $z$, are
\[
 \sum_{i=1}^9(-1)^{i-1}z_i=0,\qquad
 \sum_{i=1}^9(-1)^{i-1}i z_i=0,\qquad
 \sum_{i=1}^9(-1)^{i-1}y_i z_i=0.
\]
The identity $QR=R\Lambda$ gives
$J^{\mathsf T}K=-K\Lambda$, so $J$ preserves $\ker K^{\mathsf T}$.
The induced target generator is the following complete $6\times6$
matrix:

{\small\[ B=\begin{pmatrix}
\frac{95563}{3780} & - \frac{1124149}{32400} & \frac{1141}{18} & - \frac{1141}{12} & \frac{7987}{60} & - \frac{7987}{45} \\
\frac{781}{189} & \frac{511}{81} & \frac{781}{189} & 0 & 0 & 0 \\
0 & \frac{296}{81} & \frac{1184}{189} & \frac{1141}{180} & 0 & 0 \\
0 & 0 & \frac{592}{189} & \frac{871}{90} & \frac{1681}{180} & 0 \\
0 & 0 & 0 & \frac{781}{180} & \frac{1321}{90} & \frac{839}{630} \\
- \frac{1681}{5040} & \frac{102541}{100800} & - \frac{1681}{840} & \frac{1681}{504} & \frac{6733}{5040} & \frac{2761}{360}
\end{pmatrix}.\]}

Indeed, its rows are exactly rows $4,\ldots,9$ of $JZ$.
Since both $JZ$ and $ZB$ lie in $\ker K^{\mathsf T}$, and restriction
to these six rows is an isomorphism on that kernel, this verifies
$JZ=ZB$, including the first three rows.

The next table lists every ordered three-minor of $R$ and every
ordered six-minor of $Z$. The complementary-minor identity is
\[
 \Delta_{I^c}(Z)=\tfrac12\Delta_I(R),\qquad |I|=3.
\]
The common factor is fixed by
$\Delta_{123}(R)=2$ and $\Delta_{456789}(Z)=1$.
Every number in the two value columns is strictly positive.

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrrrrrrr}
\toprule
$I$ & $\Delta_I(R)$ & $I^c$ & $\Delta_{I^c}(Z)$ & $I$ & $\Delta_I(R)$ & $I^c$ & $\Delta_{I^c}(Z)$\\
\midrule
\endfirsthead
\toprule
$I$ & $\Delta_I(R)$ & $I^c$ & $\Delta_{I^c}(Z)$ & $I$ & $\Delta_I(R)$ & $I^c$ & $\Delta_{I^c}(Z)$\\
\midrule
\endhead
\midrule\multicolumn{8}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$123$ & $2$ & $456789$ & $1$ & $259$ & $\frac{833}{10}$ & $134678$ & $\frac{833}{20}$\\
$124$ & $6$ & $356789$ & $3$ & $267$ & $20$ & $134589$ & $10$\\
$125$ & $\frac{121}{10}$ & $346789$ & $\frac{121}{20}$ & $268$ & $48$ & $134579$ & $24$\\
$126$ & $20$ & $345789$ & $10$ & $269$ & $84$ & $134578$ & $42$\\
$127$ & $30$ & $345689$ & $15$ & $278$ & $30$ & $134569$ & $15$\\
$128$ & $42$ & $345679$ & $21$ & $279$ & $70$ & $134568$ & $35$\\
$129$ & $56$ & $345678$ & $28$ & $289$ & $42$ & $134567$ & $21$\\
$134$ & $6$ & $256789$ & $3$ & $345$ & $\frac{21}{10}$ & $126789$ & $\frac{21}{20}$\\
$135$ & $\frac{81}{5}$ & $246789$ & $\frac{81}{10}$ & $346$ & $6$ & $125789$ & $3$\\
$136$ & $30$ & $245789$ & $15$ & $347$ & $12$ & $125689$ & $6$\\
$137$ & $48$ & $245689$ & $24$ & $348$ & $20$ & $125679$ & $10$\\
$138$ & $70$ & $245679$ & $35$ & $349$ & $30$ & $125678$ & $15$\\
$139$ & $96$ & $245678$ & $48$ & $356$ & $\frac{57}{10}$ & $124789$ & $\frac{57}{20}$\\
$145$ & $\frac{123}{10}$ & $236789$ & $\frac{123}{20}$ & $357$ & $\frac{78}{5}$ & $124689$ & $\frac{39}{5}$\\
$146$ & $30$ & $235789$ & $15$ & $358$ & $\frac{59}{2}$ & $124679$ & $\frac{59}{4}$\\
$147$ & $54$ & $235689$ & $27$ & $359$ & $\frac{237}{5}$ & $124678$ & $\frac{237}{10}$\\
$148$ & $84$ & $235679$ & $42$ & $367$ & $12$ & $124589$ & $6$\\
$149$ & $120$ & $235678$ & $60$ & $368$ & $30$ & $124579$ & $15$\\
$156$ & $\frac{39}{2}$ & $234789$ & $\frac{39}{4}$ & $369$ & $54$ & $124578$ & $27$\\
$157$ & $\frac{237}{5}$ & $234689$ & $\frac{237}{10}$ & $378$ & $20$ & $124569$ & $10$\\
$158$ & $\frac{833}{10}$ & $234679$ & $\frac{833}{20}$ & $379$ & $48$ & $124568$ & $24$\\
$159$ & $\frac{636}{5}$ & $234678$ & $\frac{318}{5}$ & $389$ & $30$ & $124567$ & $15$\\
$167$ & $30$ & $234589$ & $15$ & $456$ & $\frac{9}{5}$ & $123789$ & $\frac{9}{10}$\\
$168$ & $70$ & $234579$ & $35$ & $457$ & $\frac{57}{10}$ & $123689$ & $\frac{57}{20}$\\
$169$ & $120$ & $234578$ & $60$ & $458$ & $\frac{58}{5}$ & $123679$ & $\frac{29}{5}$\\
$178$ & $42$ & $234569$ & $21$ & $459$ & $\frac{39}{2}$ & $123678$ & $\frac{39}{4}$\\
$179$ & $96$ & $234568$ & $48$ & $467$ & $6$ & $123589$ & $3$\\
$189$ & $56$ & $234567$ & $28$ & $468$ & $16$ & $123579$ & $8$\\
$234$ & $2$ & $156789$ & $1$ & $469$ & $30$ & $123578$ & $15$\\
$235$ & $\frac{61}{10}$ & $146789$ & $\frac{61}{20}$ & $478$ & $12$ & $123569$ & $6$\\
$236$ & $12$ & $145789$ & $6$ & $479$ & $30$ & $123568$ & $15$\\
$237$ & $20$ & $145689$ & $10$ & $489$ & $20$ & $123567$ & $10$\\
$238$ & $30$ & $145679$ & $15$ & $567$ & $\frac{21}{10}$ & $123489$ & $\frac{21}{20}$\\
$239$ & $42$ & $145678$ & $21$ & $568$ & $\frac{31}{5}$ & $123479$ & $\frac{31}{10}$\\
$245$ & $\frac{31}{5}$ & $136789$ & $\frac{31}{10}$ & $569$ & $\frac{123}{10}$ & $123478$ & $\frac{123}{20}$\\
$246$ & $16$ & $135789$ & $8$ & $578$ & $\frac{61}{10}$ & $123469$ & $\frac{61}{20}$\\
$247$ & $30$ & $135689$ & $15$ & $579$ & $\frac{81}{5}$ & $123468$ & $\frac{81}{10}$\\
$248$ & $48$ & $135679$ & $24$ & $589$ & $\frac{121}{10}$ & $123467$ & $\frac{121}{20}$\\
$249$ & $70$ & $135678$ & $35$ & $678$ & $2$ & $123459$ & $1$\\
$256$ & $\frac{58}{5}$ & $134789$ & $\frac{29}{5}$ & $679$ & $6$ & $123458$ & $3$\\
$257$ & $\frac{59}{2}$ & $134689$ & $\frac{59}{4}$ & $689$ & $6$ & $123457$ & $3$\\
$258$ & $\frac{267}{5}$ & $134679$ & $\frac{267}{10}$ & $789$ & $2$ & $123456$ & $1$\\
\end{longtable}
\endgroup

\subsection{The exact characteristic polynomial}

Set
\begin{align*}
 u(\lambda)&=1714608000\lambda^3+54214045200\lambda^2
             +439610388120\lambda+761261481119,\\
 v(\lambda)&=3857868000\lambda^3+147603934800\lambda^2
             +1694718832950\lambda+5671255592081,\\
 M&=6614731335744000000.
\end{align*}

Reflection of the indices $i\mapsto10-i$ commutes with $Q$.
Use the basis $e_i+e_{10-i}$, $1\leq i\leq4$, followed by $e_5$
on the symmetric subspace, and $e_i-e_{10-i}$, $1\leq i\leq4$,
on the antisymmetric subspace. In these bases the two restrictions
are the following tridiagonal matrices:

{\small\[ Q_+=\begin{pmatrix}
- \frac{209}{630} & \frac{839}{630} & 0 & 0 & 0 \\
\frac{1141}{180} & - \frac{1321}{90} & \frac{1681}{180} & 0 & 0 \\
0 & \frac{781}{180} & - \frac{871}{90} & \frac{1141}{180} & 0 \\
0 & 0 & \frac{592}{189} & - \frac{1184}{189} & \frac{781}{189} \\
0 & 0 & 0 & \frac{592}{81} & - \frac{511}{81}
\end{pmatrix}.\]}

{\small\[ Q_-=\begin{pmatrix}
- \frac{839}{840} & \frac{839}{630} & 0 & 0 \\
\frac{1141}{180} & - \frac{1321}{90} & \frac{1681}{180} & 0 \\
0 & \frac{781}{180} & - \frac{871}{90} & \frac{1141}{180} \\
0 & 0 & \frac{592}{189} & - \frac{1184}{189}
\end{pmatrix}.\]}

Write $D_j^\pm(\lambda)$ for the determinant of the leading
$j\times j$ block of $\lambda I-Q_\pm$, with $D_0^\pm=1$.
Expansion in the final row gives the exact recurrence
\[
 D_j^\pm=(\lambda-(Q_\pm)_{jj})D_{j-1}^\pm
 -(Q_\pm)_{j-1,j}(Q_\pm)_{j,j-1}D_{j-2}^\pm.
\]
The initial values and all intermediate numerators are as follows.
Each displayed multiplier is the denominator of the monic
continuant on its left.

\[630D_{1}^{+}(\lambda)=630\lambda+209.\]

\[113400D_{2}^{+}(\lambda)=113400\lambda^{2}+1702080\lambda-405121.\]

\begin{align*}20412000D_{3}^{+}(\lambda)={}&20412000\lambda^{3}+503917200\lambda^{2}\\&+2064999150\lambda-980108731.\end{align*}

\begin{align*}3857868000D_{4}^{+}(\lambda)={}&3857868000\lambda^{4}+119408158800\lambda^{3}\\&+910324279350\lambda^{2}+1110011061681\lambda-886800845392.\end{align*}

\[840D_{1}^{-}(\lambda)=840\lambda+839.\]

\[226800D_{2}^{-}(\lambda)=226800\lambda^{2}+3555450\lambda+1410359.\]

\begin{align*}81648000D_{3}^{-}(\lambda)={}&81648000\lambda^{3}+2070133200\lambda^{2}\\&+9586507320\lambda+1609219619.\end{align*}

The final recurrence steps give
\[
 D_5^+(\lambda)=\frac{\lambda(\lambda-1)v(\lambda)}{3857868000},
 \qquad
 D_4^-(\lambda)=\frac{\lambda u(\lambda)}{1714608000}.
\]
Multiplying these two determinants and using
$3857868000\cdot1714608000=M$ proves the following identity.

The characteristic polynomial is
\[
 \det(\lambda I-Q)=\frac{\lambda^2(\lambda-1)u(\lambda)v(\lambda)}{M}.
\]
The degree-six product is
\begin{align*}
 u(\lambda)v(\lambda)={}&6614731335744000000\lambda^6\\
 &+462233517567192000000\lambda^5\\
 &+12603943710467514720000\lambda^4\\
 &+169426612992178137456000\lambda^3\\
 &+1164842900942095347656400\lambda^2\\
 &+3783267040814228948548770\lambda\\
 &+4317308431831993347418639.
\end{align*}
Multiplying by $\lambda^2(\lambda-1)$ gives the expanded form
\begin{align*}
 M\det(\lambda I-Q)={}&6614731335744000000\lambda^{9}\\
 &+455618786231448000000\lambda^{8}\\
 &+12141710192900322720000\lambda^{7}\\
 &+156822669281710622736000\lambda^{6}\\
 &+995416287949917210200400\lambda^{5}\\
 &+2618424139872133600892370\lambda^{4}\\
 &+534041391017764398869869\lambda^{3}\\
 &-4317308431831993347418639\lambda^{2}.
\end{align*}
The coefficients of $\lambda$ and of the constant term are zero.
All seven coefficients of $u(\lambda)v(\lambda)$ are positive.
Since $Q$ is similar to the
real symmetric matrix $D^{-1}QD$, all its eigenvalues are real.
The degree-six factor has neither a positive nor a zero root.
Thus the spectrum consists of $1$, two zeros, and six strictly
negative real eigenvalues.

\subsection{Every compound-matrix entry}

For $r=2,6$, index $J^{[r]}$ by increasing $r$-subsets in
lexicographic order. Its diagonal is
\[
 (J^{[r]})_{I,I}=-\sum_{i\in I}c_i.
\]
If $I=(H\setminus\{j\})\cup\{i\}$, $i\notin H$, its off-diagonal
entry is
\[
 (J^{[r]})_{I,H}
   =(-1)^{|H\cap(\min(i,j),\max(i,j))|}J_{ij}.
\]
All other entries are zero. For ordinary neighboring moves the
exponent is zero. For the cyclic move it is $r-1$, which is odd;
this cancels the negative corner sign. The following tables expand
these formulas completely: every diagonal entry and every positive
off-diagonal entry appears, and all unlisted entries are zero.

\subsubsection*{The 2nd compound: diagonal entries}

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrrrrr}
\toprule
$I$ & $(J^{[2]})_{I,I}$ & $I$ & $(J^{[2]})_{I,I}$ & $I$ & $(J^{[2]})_{I,I}$\\
\midrule
\endfirsthead
\toprule
$I$ & $(J^{[2]})_{I,I}$ & $I$ & $(J^{[2]})_{I,I}$ & $I$ & $(J^{[2]})_{I,I}$\\
\midrule
\endhead
\midrule\multicolumn{6}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$12$ & $\frac{11047}{720}$ & $13$ & $\frac{7447}{720}$ & $14$ & $\frac{104779}{15120}$\\
$15$ & $\frac{45191}{6480}$ & $16$ & $\frac{104779}{15120}$ & $17$ & $\frac{7447}{720}$\\
$18$ & $\frac{11047}{720}$ & $19$ & $\frac{479}{360}$ & $23$ & $\frac{1096}{45}$\\
$24$ & $\frac{39581}{1890}$ & $25$ & $\frac{16999}{810}$ & $26$ & $\frac{39581}{1890}$\\
$27$ & $\frac{1096}{45}$ & $28$ & $\frac{1321}{45}$ & $29$ & $\frac{11047}{720}$\\
$34$ & $\frac{30131}{1890}$ & $35$ & $\frac{12949}{810}$ & $36$ & $\frac{30131}{1890}$\\
$37$ & $\frac{871}{45}$ & $38$ & $\frac{1096}{45}$ & $39$ & $\frac{7447}{720}$\\
$45$ & $\frac{7129}{567}$ & $46$ & $\frac{2368}{189}$ & $47$ & $\frac{30131}{1890}$\\
$48$ & $\frac{39581}{1890}$ & $49$ & $\frac{104779}{15120}$ & $56$ & $\frac{7129}{567}$\\
$57$ & $\frac{12949}{810}$ & $58$ & $\frac{16999}{810}$ & $59$ & $\frac{45191}{6480}$\\
$67$ & $\frac{30131}{1890}$ & $68$ & $\frac{39581}{1890}$ & $69$ & $\frac{104779}{15120}$\\
$78$ & $\frac{1096}{45}$ & $79$ & $\frac{7447}{720}$ & $89$ & $\frac{11047}{720}$\\
\end{longtable}
\endgroup

\subsubsection*{The 2nd compound: all 126 positive off-diagonal entries}

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrrrrr}
\toprule
$I$ & $H$ & $(J^{[2]})_{I,H}$ & $I$ & $H$ & $(J^{[2]})_{I,H}$\\
\midrule
\endfirsthead
\toprule
$I$ & $H$ & $(J^{[2]})_{I,H}$ & $I$ & $H$ & $(J^{[2]})_{I,H}$\\
\midrule
\endhead
\midrule\multicolumn{6}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$12$ & $13$ & $\frac{781}{180}$ & $12$ & $29$ & $\frac{1681}{5040}$\\
$13$ & $12$ & $\frac{1681}{180}$ & $13$ & $14$ & $\frac{592}{189}$\\
$13$ & $23$ & $\frac{1141}{180}$ & $13$ & $39$ & $\frac{1681}{5040}$\\
$14$ & $13$ & $\frac{1141}{180}$ & $14$ & $15$ & $\frac{296}{81}$\\
$14$ & $24$ & $\frac{1141}{180}$ & $14$ & $49$ & $\frac{1681}{5040}$\\
$15$ & $14$ & $\frac{781}{189}$ & $15$ & $16$ & $\frac{781}{189}$\\
$15$ & $25$ & $\frac{1141}{180}$ & $15$ & $59$ & $\frac{1681}{5040}$\\
$16$ & $15$ & $\frac{296}{81}$ & $16$ & $17$ & $\frac{1141}{180}$\\
$16$ & $26$ & $\frac{1141}{180}$ & $16$ & $69$ & $\frac{1681}{5040}$\\
$17$ & $16$ & $\frac{592}{189}$ & $17$ & $18$ & $\frac{1681}{180}$\\
$17$ & $27$ & $\frac{1141}{180}$ & $17$ & $79$ & $\frac{1681}{5040}$\\
$18$ & $17$ & $\frac{781}{180}$ & $18$ & $19$ & $\frac{839}{630}$\\
$18$ & $28$ & $\frac{1141}{180}$ & $18$ & $89$ & $\frac{1681}{5040}$\\
$19$ & $18$ & $\frac{1141}{180}$ & $19$ & $29$ & $\frac{1141}{180}$\\
$23$ & $13$ & $\frac{839}{630}$ & $23$ & $24$ & $\frac{592}{189}$\\
$24$ & $14$ & $\frac{839}{630}$ & $24$ & $23$ & $\frac{1141}{180}$\\
$24$ & $25$ & $\frac{296}{81}$ & $24$ & $34$ & $\frac{781}{180}$\\
$25$ & $15$ & $\frac{839}{630}$ & $25$ & $24$ & $\frac{781}{189}$\\
$25$ & $26$ & $\frac{781}{189}$ & $25$ & $35$ & $\frac{781}{180}$\\
$26$ & $16$ & $\frac{839}{630}$ & $26$ & $25$ & $\frac{296}{81}$\\
$26$ & $27$ & $\frac{1141}{180}$ & $26$ & $36$ & $\frac{781}{180}$\\
$27$ & $17$ & $\frac{839}{630}$ & $27$ & $26$ & $\frac{592}{189}$\\
$27$ & $28$ & $\frac{1681}{180}$ & $27$ & $37$ & $\frac{781}{180}$\\
$28$ & $18$ & $\frac{839}{630}$ & $28$ & $27$ & $\frac{781}{180}$\\
$28$ & $29$ & $\frac{839}{630}$ & $28$ & $38$ & $\frac{781}{180}$\\
$29$ & $12$ & $\frac{1681}{5040}$ & $29$ & $19$ & $\frac{839}{630}$\\
$29$ & $28$ & $\frac{1141}{180}$ & $29$ & $39$ & $\frac{781}{180}$\\
$34$ & $24$ & $\frac{1681}{180}$ & $34$ & $35$ & $\frac{296}{81}$\\
$35$ & $25$ & $\frac{1681}{180}$ & $35$ & $34$ & $\frac{781}{189}$\\
$35$ & $36$ & $\frac{781}{189}$ & $35$ & $45$ & $\frac{592}{189}$\\
$36$ & $26$ & $\frac{1681}{180}$ & $36$ & $35$ & $\frac{296}{81}$\\
$36$ & $37$ & $\frac{1141}{180}$ & $36$ & $46$ & $\frac{592}{189}$\\
$37$ & $27$ & $\frac{1681}{180}$ & $37$ & $36$ & $\frac{592}{189}$\\
$37$ & $38$ & $\frac{1681}{180}$ & $37$ & $47$ & $\frac{592}{189}$\\
$38$ & $28$ & $\frac{1681}{180}$ & $38$ & $37$ & $\frac{781}{180}$\\
$38$ & $39$ & $\frac{839}{630}$ & $38$ & $48$ & $\frac{592}{189}$\\
$39$ & $13$ & $\frac{1681}{5040}$ & $39$ & $29$ & $\frac{1681}{180}$\\
$39$ & $38$ & $\frac{1141}{180}$ & $39$ & $49$ & $\frac{592}{189}$\\
$45$ & $35$ & $\frac{1141}{180}$ & $45$ & $46$ & $\frac{781}{189}$\\
$46$ & $36$ & $\frac{1141}{180}$ & $46$ & $45$ & $\frac{296}{81}$\\
$46$ & $47$ & $\frac{1141}{180}$ & $46$ & $56$ & $\frac{296}{81}$\\
$47$ & $37$ & $\frac{1141}{180}$ & $47$ & $46$ & $\frac{592}{189}$\\
$47$ & $48$ & $\frac{1681}{180}$ & $47$ & $57$ & $\frac{296}{81}$\\
$48$ & $38$ & $\frac{1141}{180}$ & $48$ & $47$ & $\frac{781}{180}$\\
$48$ & $49$ & $\frac{839}{630}$ & $48$ & $58$ & $\frac{296}{81}$\\
$49$ & $14$ & $\frac{1681}{5040}$ & $49$ & $39$ & $\frac{1141}{180}$\\
$49$ & $48$ & $\frac{1141}{180}$ & $49$ & $59$ & $\frac{296}{81}$\\
$56$ & $46$ & $\frac{781}{189}$ & $56$ & $57$ & $\frac{1141}{180}$\\
$57$ & $47$ & $\frac{781}{189}$ & $57$ & $56$ & $\frac{592}{189}$\\
$57$ & $58$ & $\frac{1681}{180}$ & $57$ & $67$ & $\frac{781}{189}$\\
$58$ & $48$ & $\frac{781}{189}$ & $58$ & $57$ & $\frac{781}{180}$\\
$58$ & $59$ & $\frac{839}{630}$ & $58$ & $68$ & $\frac{781}{189}$\\
$59$ & $15$ & $\frac{1681}{5040}$ & $59$ & $49$ & $\frac{781}{189}$\\
$59$ & $58$ & $\frac{1141}{180}$ & $59$ & $69$ & $\frac{781}{189}$\\
$67$ & $57$ & $\frac{296}{81}$ & $67$ & $68$ & $\frac{1681}{180}$\\
$68$ & $58$ & $\frac{296}{81}$ & $68$ & $67$ & $\frac{781}{180}$\\
$68$ & $69$ & $\frac{839}{630}$ & $68$ & $78$ & $\frac{1141}{180}$\\
$69$ & $16$ & $\frac{1681}{5040}$ & $69$ & $59$ & $\frac{296}{81}$\\
$69$ & $68$ & $\frac{1141}{180}$ & $69$ & $79$ & $\frac{1141}{180}$\\
$78$ & $68$ & $\frac{592}{189}$ & $78$ & $79$ & $\frac{839}{630}$\\
$79$ & $17$ & $\frac{1681}{5040}$ & $79$ & $69$ & $\frac{592}{189}$\\
$79$ & $78$ & $\frac{1141}{180}$ & $79$ & $89$ & $\frac{1681}{180}$\\
$89$ & $18$ & $\frac{1681}{5040}$ & $89$ & $79$ & $\frac{781}{180}$\\
\end{longtable}
\endgroup

\subsubsection*{The 6th compound: diagonal entries}

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrrrrr}
\toprule
$I$ & $(J^{[6]})_{I,I}$ & $I$ & $(J^{[6]})_{I,I}$ & $I$ & $(J^{[6]})_{I,I}$\\
\midrule
\endfirsthead
\toprule
$I$ & $(J^{[6]})_{I,I}$ & $I$ & $(J^{[6]})_{I,I}$ & $I$ & $(J^{[6]})_{I,I}$\\
\midrule
\endhead
\midrule\multicolumn{6}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$123456$ & $\frac{397885}{9072}$ & $123457$ & $\frac{2144249}{45360}$ & $123458$ & $\frac{2371049}{45360}$\\
$123459$ & $\frac{867721}{22680}$ & $123467$ & $\frac{714083}{15120}$ & $123468$ & $\frac{789683}{15120}$\\
$123469$ & $\frac{288907}{7560}$ & $123478$ & $\frac{841291}{15120}$ & $123479$ & $\frac{314711}{7560}$\\
$123489$ & $\frac{352511}{7560}$ & $123567$ & $\frac{2144249}{45360}$ & $123568$ & $\frac{2371049}{45360}$\\
$123569$ & $\frac{867721}{22680}$ & $123578$ & $\frac{360839}{6480}$ & $123579$ & $\frac{135019}{3240}$\\
$123589$ & $\frac{151219}{3240}$ & $123678$ & $\frac{841291}{15120}$ & $123679$ & $\frac{314711}{7560}$\\
$123689$ & $\frac{352511}{7560}$ & $123789$ & $\frac{1201}{24}$ & $124567$ & $\frac{397885}{9072}$\\
$124568$ & $\frac{443245}{9072}$ & $124569$ & $\frac{790309}{22680}$ & $124578$ & $\frac{2371049}{45360}$\\
$124579$ & $\frac{867721}{22680}$ & $124589$ & $\frac{981121}{22680}$ & $124678$ & $\frac{789683}{15120}$\\
$124679$ & $\frac{288907}{7560}$ & $124689$ & $\frac{326707}{7560}$ & $124789$ & $\frac{352511}{7560}$\\
$125678$ & $\frac{2371049}{45360}$ & $125679$ & $\frac{867721}{22680}$ & $125689$ & $\frac{981121}{22680}$\\
$125789$ & $\frac{151219}{3240}$ & $126789$ & $\frac{352511}{7560}$ & $134567$ & $\frac{352525}{9072}$\\
$134568$ & $\frac{397885}{9072}$ & $134569$ & $\frac{676909}{22680}$ & $134578$ & $\frac{2144249}{45360}$\\
$134579$ & $\frac{754321}{22680}$ & $134589$ & $\frac{867721}{22680}$ & $134678$ & $\frac{714083}{15120}$\\
$134679$ & $\frac{251107}{7560}$ & $134689$ & $\frac{288907}{7560}$ & $134789$ & $\frac{314711}{7560}$\\
$135678$ & $\frac{2144249}{45360}$ & $135679$ & $\frac{754321}{22680}$ & $135689$ & $\frac{867721}{22680}$\\
$135789$ & $\frac{135019}{3240}$ & $136789$ & $\frac{314711}{7560}$ & $145678$ & $\frac{397885}{9072}$\\
$145679$ & $\frac{676909}{22680}$ & $145689$ & $\frac{790309}{22680}$ & $145789$ & $\frac{867721}{22680}$\\
$146789$ & $\frac{288907}{7560}$ & $156789$ & $\frac{867721}{22680}$ & $234567$ & $\frac{299779}{5670}$\\
$234568$ & $\frac{328129}{5670}$ & $234569$ & $\frac{397885}{9072}$ & $234578$ & $\frac{173741}{2835}$\\
$234579$ & $\frac{2144249}{45360}$ & $234589$ & $\frac{2371049}{45360}$ & $234678$ & $\frac{57872}{945}$\\
$234679$ & $\frac{714083}{15120}$ & $234689$ & $\frac{789683}{15120}$ & $234789$ & $\frac{841291}{15120}$\\
$235678$ & $\frac{173741}{2835}$ & $235679$ & $\frac{2144249}{45360}$ & $235689$ & $\frac{2371049}{45360}$\\
$235789$ & $\frac{360839}{6480}$ & $236789$ & $\frac{841291}{15120}$ & $245678$ & $\frac{328129}{5670}$\\
$245679$ & $\frac{397885}{9072}$ & $245689$ & $\frac{443245}{9072}$ & $245789$ & $\frac{2371049}{45360}$\\
$246789$ & $\frac{789683}{15120}$ & $256789$ & $\frac{2371049}{45360}$ & $345678$ & $\frac{299779}{5670}$\\
$345679$ & $\frac{352525}{9072}$ & $345689$ & $\frac{397885}{9072}$ & $345789$ & $\frac{2144249}{45360}$\\
$346789$ & $\frac{714083}{15120}$ & $356789$ & $\frac{2144249}{45360}$ & $456789$ & $\frac{397885}{9072}$\\
\end{longtable}
\endgroup

\subsubsection*{The 6th compound: all 378 positive off-diagonal entries}

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.7}
\begin{longtable}{rrrrrr}
\toprule
$I$ & $H$ & $(J^{[6]})_{I,H}$ & $I$ & $H$ & $(J^{[6]})_{I,H}$\\
\midrule
\endfirsthead
\toprule
$I$ & $H$ & $(J^{[6]})_{I,H}$ & $I$ & $H$ & $(J^{[6]})_{I,H}$\\
\midrule
\endhead
\midrule\multicolumn{6}{r}{\emph{Continued on the next page.}}\\\endfoot
\bottomrule\endlastfoot
$123456$ & $123457$ & $\frac{1141}{180}$ & $123456$ & $234569$ & $\frac{1681}{5040}$\\
$123457$ & $123456$ & $\frac{592}{189}$ & $123457$ & $123458$ & $\frac{1681}{180}$\\
$123457$ & $123467$ & $\frac{781}{189}$ & $123457$ & $234579$ & $\frac{1681}{5040}$\\
$123458$ & $123457$ & $\frac{781}{180}$ & $123458$ & $123459$ & $\frac{839}{630}$\\
$123458$ & $123468$ & $\frac{781}{189}$ & $123458$ & $234589$ & $\frac{1681}{5040}$\\
$123459$ & $123458$ & $\frac{1141}{180}$ & $123459$ & $123469$ & $\frac{781}{189}$\\
$123467$ & $123457$ & $\frac{296}{81}$ & $123467$ & $123468$ & $\frac{1681}{180}$\\
$123467$ & $123567$ & $\frac{296}{81}$ & $123467$ & $234679$ & $\frac{1681}{5040}$\\
$123468$ & $123458$ & $\frac{296}{81}$ & $123468$ & $123467$ & $\frac{781}{180}$\\
$123468$ & $123469$ & $\frac{839}{630}$ & $123468$ & $123478$ & $\frac{1141}{180}$\\
$123468$ & $123568$ & $\frac{296}{81}$ & $123468$ & $234689$ & $\frac{1681}{5040}$\\
$123469$ & $123459$ & $\frac{296}{81}$ & $123469$ & $123468$ & $\frac{1141}{180}$\\
$123469$ & $123479$ & $\frac{1141}{180}$ & $123469$ & $123569$ & $\frac{296}{81}$\\
$123478$ & $123468$ & $\frac{592}{189}$ & $123478$ & $123479$ & $\frac{839}{630}$\\
$123478$ & $123578$ & $\frac{296}{81}$ & $123478$ & $234789$ & $\frac{1681}{5040}$\\
$123479$ & $123469$ & $\frac{592}{189}$ & $123479$ & $123478$ & $\frac{1141}{180}$\\
$123479$ & $123489$ & $\frac{1681}{180}$ & $123479$ & $123579$ & $\frac{296}{81}$\\
$123489$ & $123479$ & $\frac{781}{180}$ & $123489$ & $123589$ & $\frac{296}{81}$\\
$123567$ & $123467$ & $\frac{781}{189}$ & $123567$ & $123568$ & $\frac{1681}{180}$\\
$123567$ & $124567$ & $\frac{592}{189}$ & $123567$ & $235679$ & $\frac{1681}{5040}$\\
$123568$ & $123468$ & $\frac{781}{189}$ & $123568$ & $123567$ & $\frac{781}{180}$\\
$123568$ & $123569$ & $\frac{839}{630}$ & $123568$ & $123578$ & $\frac{1141}{180}$\\
$123568$ & $124568$ & $\frac{592}{189}$ & $123568$ & $235689$ & $\frac{1681}{5040}$\\
$123569$ & $123469$ & $\frac{781}{189}$ & $123569$ & $123568$ & $\frac{1141}{180}$\\
$123569$ & $123579$ & $\frac{1141}{180}$ & $123569$ & $124569$ & $\frac{592}{189}$\\
$123578$ & $123478$ & $\frac{781}{189}$ & $123578$ & $123568$ & $\frac{592}{189}$\\
$123578$ & $123579$ & $\frac{839}{630}$ & $123578$ & $123678$ & $\frac{781}{189}$\\
$123578$ & $124578$ & $\frac{592}{189}$ & $123578$ & $235789$ & $\frac{1681}{5040}$\\
$123579$ & $123479$ & $\frac{781}{189}$ & $123579$ & $123569$ & $\frac{592}{189}$\\
$123579$ & $123578$ & $\frac{1141}{180}$ & $123579$ & $123589$ & $\frac{1681}{180}$\\
$123579$ & $123679$ & $\frac{781}{189}$ & $123579$ & $124579$ & $\frac{592}{189}$\\
$123589$ & $123489$ & $\frac{781}{189}$ & $123589$ & $123579$ & $\frac{781}{180}$\\
$123589$ & $123689$ & $\frac{781}{189}$ & $123589$ & $124589$ & $\frac{592}{189}$\\
$123678$ & $123578$ & $\frac{296}{81}$ & $123678$ & $123679$ & $\frac{839}{630}$\\
$123678$ & $124678$ & $\frac{592}{189}$ & $123678$ & $236789$ & $\frac{1681}{5040}$\\
$123679$ & $123579$ & $\frac{296}{81}$ & $123679$ & $123678$ & $\frac{1141}{180}$\\
$123679$ & $123689$ & $\frac{1681}{180}$ & $123679$ & $124679$ & $\frac{592}{189}$\\
$123689$ & $123589$ & $\frac{296}{81}$ & $123689$ & $123679$ & $\frac{781}{180}$\\
$123689$ & $123789$ & $\frac{1141}{180}$ & $123689$ & $124689$ & $\frac{592}{189}$\\
$123789$ & $123689$ & $\frac{592}{189}$ & $123789$ & $124789$ & $\frac{592}{189}$\\
$124567$ & $123567$ & $\frac{1141}{180}$ & $124567$ & $124568$ & $\frac{1681}{180}$\\
$124567$ & $134567$ & $\frac{781}{180}$ & $124567$ & $245679$ & $\frac{1681}{5040}$\\
$124568$ & $123568$ & $\frac{1141}{180}$ & $124568$ & $124567$ & $\frac{781}{180}$\\
$124568$ & $124569$ & $\frac{839}{630}$ & $124568$ & $124578$ & $\frac{1141}{180}$\\
$124568$ & $134568$ & $\frac{781}{180}$ & $124568$ & $245689$ & $\frac{1681}{5040}$\\
$124569$ & $123569$ & $\frac{1141}{180}$ & $124569$ & $124568$ & $\frac{1141}{180}$\\
$124569$ & $124579$ & $\frac{1141}{180}$ & $124569$ & $134569$ & $\frac{781}{180}$\\
$124578$ & $123578$ & $\frac{1141}{180}$ & $124578$ & $124568$ & $\frac{592}{189}$\\
$124578$ & $124579$ & $\frac{839}{630}$ & $124578$ & $124678$ & $\frac{781}{189}$\\
$124578$ & $134578$ & $\frac{781}{180}$ & $124578$ & $245789$ & $\frac{1681}{5040}$\\
$124579$ & $123579$ & $\frac{1141}{180}$ & $124579$ & $124569$ & $\frac{592}{189}$\\
$124579$ & $124578$ & $\frac{1141}{180}$ & $124579$ & $124589$ & $\frac{1681}{180}$\\
$124579$ & $124679$ & $\frac{781}{189}$ & $124579$ & $134579$ & $\frac{781}{180}$\\
$124589$ & $123589$ & $\frac{1141}{180}$ & $124589$ & $124579$ & $\frac{781}{180}$\\
$124589$ & $124689$ & $\frac{781}{189}$ & $124589$ & $134589$ & $\frac{781}{180}$\\
$124678$ & $123678$ & $\frac{1141}{180}$ & $124678$ & $124578$ & $\frac{296}{81}$\\
$124678$ & $124679$ & $\frac{839}{630}$ & $124678$ & $125678$ & $\frac{296}{81}$\\
$124678$ & $134678$ & $\frac{781}{180}$ & $124678$ & $246789$ & $\frac{1681}{5040}$\\
$124679$ & $123679$ & $\frac{1141}{180}$ & $124679$ & $124579$ & $\frac{296}{81}$\\
$124679$ & $124678$ & $\frac{1141}{180}$ & $124679$ & $124689$ & $\frac{1681}{180}$\\
$124679$ & $125679$ & $\frac{296}{81}$ & $124679$ & $134679$ & $\frac{781}{180}$\\
$124689$ & $123689$ & $\frac{1141}{180}$ & $124689$ & $124589$ & $\frac{296}{81}$\\
$124689$ & $124679$ & $\frac{781}{180}$ & $124689$ & $124789$ & $\frac{1141}{180}$\\
$124689$ & $125689$ & $\frac{296}{81}$ & $124689$ & $134689$ & $\frac{781}{180}$\\
$124789$ & $123789$ & $\frac{1141}{180}$ & $124789$ & $124689$ & $\frac{592}{189}$\\
$124789$ & $125789$ & $\frac{296}{81}$ & $124789$ & $134789$ & $\frac{781}{180}$\\
$125678$ & $124678$ & $\frac{781}{189}$ & $125678$ & $125679$ & $\frac{839}{630}$\\
$125678$ & $135678$ & $\frac{781}{180}$ & $125678$ & $256789$ & $\frac{1681}{5040}$\\
$125679$ & $124679$ & $\frac{781}{189}$ & $125679$ & $125678$ & $\frac{1141}{180}$\\
$125679$ & $125689$ & $\frac{1681}{180}$ & $125679$ & $135679$ & $\frac{781}{180}$\\
$125689$ & $124689$ & $\frac{781}{189}$ & $125689$ & $125679$ & $\frac{781}{180}$\\
$125689$ & $125789$ & $\frac{1141}{180}$ & $125689$ & $135689$ & $\frac{781}{180}$\\
$125789$ & $124789$ & $\frac{781}{189}$ & $125789$ & $125689$ & $\frac{592}{189}$\\
$125789$ & $126789$ & $\frac{781}{189}$ & $125789$ & $135789$ & $\frac{781}{180}$\\
$126789$ & $125789$ & $\frac{296}{81}$ & $126789$ & $136789$ & $\frac{781}{180}$\\
$134567$ & $124567$ & $\frac{1681}{180}$ & $134567$ & $134568$ & $\frac{1681}{180}$\\
$134567$ & $234567$ & $\frac{1141}{180}$ & $134567$ & $345679$ & $\frac{1681}{5040}$\\
$134568$ & $124568$ & $\frac{1681}{180}$ & $134568$ & $134567$ & $\frac{781}{180}$\\
$134568$ & $134569$ & $\frac{839}{630}$ & $134568$ & $134578$ & $\frac{1141}{180}$\\
$134568$ & $234568$ & $\frac{1141}{180}$ & $134568$ & $345689$ & $\frac{1681}{5040}$\\
$134569$ & $124569$ & $\frac{1681}{180}$ & $134569$ & $134568$ & $\frac{1141}{180}$\\
$134569$ & $134579$ & $\frac{1141}{180}$ & $134569$ & $234569$ & $\frac{1141}{180}$\\
$134578$ & $124578$ & $\frac{1681}{180}$ & $134578$ & $134568$ & $\frac{592}{189}$\\
$134578$ & $134579$ & $\frac{839}{630}$ & $134578$ & $134678$ & $\frac{781}{189}$\\
$134578$ & $234578$ & $\frac{1141}{180}$ & $134578$ & $345789$ & $\frac{1681}{5040}$\\
$134579$ & $124579$ & $\frac{1681}{180}$ & $134579$ & $134569$ & $\frac{592}{189}$\\
$134579$ & $134578$ & $\frac{1141}{180}$ & $134579$ & $134589$ & $\frac{1681}{180}$\\
$134579$ & $134679$ & $\frac{781}{189}$ & $134579$ & $234579$ & $\frac{1141}{180}$\\
$134589$ & $124589$ & $\frac{1681}{180}$ & $134589$ & $134579$ & $\frac{781}{180}$\\
$134589$ & $134689$ & $\frac{781}{189}$ & $134589$ & $234589$ & $\frac{1141}{180}$\\
$134678$ & $124678$ & $\frac{1681}{180}$ & $134678$ & $134578$ & $\frac{296}{81}$\\
$134678$ & $134679$ & $\frac{839}{630}$ & $134678$ & $135678$ & $\frac{296}{81}$\\
$134678$ & $234678$ & $\frac{1141}{180}$ & $134678$ & $346789$ & $\frac{1681}{5040}$\\
$134679$ & $124679$ & $\frac{1681}{180}$ & $134679$ & $134579$ & $\frac{296}{81}$\\
$134679$ & $134678$ & $\frac{1141}{180}$ & $134679$ & $134689$ & $\frac{1681}{180}$\\
$134679$ & $135679$ & $\frac{296}{81}$ & $134679$ & $234679$ & $\frac{1141}{180}$\\
$134689$ & $124689$ & $\frac{1681}{180}$ & $134689$ & $134589$ & $\frac{296}{81}$\\
$134689$ & $134679$ & $\frac{781}{180}$ & $134689$ & $134789$ & $\frac{1141}{180}$\\
$134689$ & $135689$ & $\frac{296}{81}$ & $134689$ & $234689$ & $\frac{1141}{180}$\\
$134789$ & $124789$ & $\frac{1681}{180}$ & $134789$ & $134689$ & $\frac{592}{189}$\\
$134789$ & $135789$ & $\frac{296}{81}$ & $134789$ & $234789$ & $\frac{1141}{180}$\\
$135678$ & $125678$ & $\frac{1681}{180}$ & $135678$ & $134678$ & $\frac{781}{189}$\\
$135678$ & $135679$ & $\frac{839}{630}$ & $135678$ & $145678$ & $\frac{592}{189}$\\
$135678$ & $235678$ & $\frac{1141}{180}$ & $135678$ & $356789$ & $\frac{1681}{5040}$\\
$135679$ & $125679$ & $\frac{1681}{180}$ & $135679$ & $134679$ & $\frac{781}{189}$\\
$135679$ & $135678$ & $\frac{1141}{180}$ & $135679$ & $135689$ & $\frac{1681}{180}$\\
$135679$ & $145679$ & $\frac{592}{189}$ & $135679$ & $235679$ & $\frac{1141}{180}$\\
$135689$ & $125689$ & $\frac{1681}{180}$ & $135689$ & $134689$ & $\frac{781}{189}$\\
$135689$ & $135679$ & $\frac{781}{180}$ & $135689$ & $135789$ & $\frac{1141}{180}$\\
$135689$ & $145689$ & $\frac{592}{189}$ & $135689$ & $235689$ & $\frac{1141}{180}$\\
$135789$ & $125789$ & $\frac{1681}{180}$ & $135789$ & $134789$ & $\frac{781}{189}$\\
$135789$ & $135689$ & $\frac{592}{189}$ & $135789$ & $136789$ & $\frac{781}{189}$\\
$135789$ & $145789$ & $\frac{592}{189}$ & $135789$ & $235789$ & $\frac{1141}{180}$\\
$136789$ & $126789$ & $\frac{1681}{180}$ & $136789$ & $135789$ & $\frac{296}{81}$\\
$136789$ & $146789$ & $\frac{592}{189}$ & $136789$ & $236789$ & $\frac{1141}{180}$\\
$145678$ & $135678$ & $\frac{1141}{180}$ & $145678$ & $145679$ & $\frac{839}{630}$\\
$145678$ & $245678$ & $\frac{1141}{180}$ & $145678$ & $456789$ & $\frac{1681}{5040}$\\
$145679$ & $135679$ & $\frac{1141}{180}$ & $145679$ & $145678$ & $\frac{1141}{180}$\\
$145679$ & $145689$ & $\frac{1681}{180}$ & $145679$ & $245679$ & $\frac{1141}{180}$\\
$145689$ & $135689$ & $\frac{1141}{180}$ & $145689$ & $145679$ & $\frac{781}{180}$\\
$145689$ & $145789$ & $\frac{1141}{180}$ & $145689$ & $245689$ & $\frac{1141}{180}$\\
$145789$ & $135789$ & $\frac{1141}{180}$ & $145789$ & $145689$ & $\frac{592}{189}$\\
$145789$ & $146789$ & $\frac{781}{189}$ & $145789$ & $245789$ & $\frac{1141}{180}$\\
$146789$ & $136789$ & $\frac{1141}{180}$ & $146789$ & $145789$ & $\frac{296}{81}$\\
$146789$ & $156789$ & $\frac{296}{81}$ & $146789$ & $246789$ & $\frac{1141}{180}$\\
$156789$ & $146789$ & $\frac{781}{189}$ & $156789$ & $256789$ & $\frac{1141}{180}$\\
$234567$ & $134567$ & $\frac{839}{630}$ & $234567$ & $234568$ & $\frac{1681}{180}$\\
$234568$ & $134568$ & $\frac{839}{630}$ & $234568$ & $234567$ & $\frac{781}{180}$\\
$234568$ & $234569$ & $\frac{839}{630}$ & $234568$ & $234578$ & $\frac{1141}{180}$\\
$234569$ & $123456$ & $\frac{1681}{5040}$ & $234569$ & $134569$ & $\frac{839}{630}$\\
$234569$ & $234568$ & $\frac{1141}{180}$ & $234569$ & $234579$ & $\frac{1141}{180}$\\
$234578$ & $134578$ & $\frac{839}{630}$ & $234578$ & $234568$ & $\frac{592}{189}$\\
$234578$ & $234579$ & $\frac{839}{630}$ & $234578$ & $234678$ & $\frac{781}{189}$\\
$234579$ & $123457$ & $\frac{1681}{5040}$ & $234579$ & $134579$ & $\frac{839}{630}$\\
$234579$ & $234569$ & $\frac{592}{189}$ & $234579$ & $234578$ & $\frac{1141}{180}$\\
$234579$ & $234589$ & $\frac{1681}{180}$ & $234579$ & $234679$ & $\frac{781}{189}$\\
$234589$ & $123458$ & $\frac{1681}{5040}$ & $234589$ & $134589$ & $\frac{839}{630}$\\
$234589$ & $234579$ & $\frac{781}{180}$ & $234589$ & $234689$ & $\frac{781}{189}$\\
$234678$ & $134678$ & $\frac{839}{630}$ & $234678$ & $234578$ & $\frac{296}{81}$\\
$234678$ & $234679$ & $\frac{839}{630}$ & $234678$ & $235678$ & $\frac{296}{81}$\\
$234679$ & $123467$ & $\frac{1681}{5040}$ & $234679$ & $134679$ & $\frac{839}{630}$\\
$234679$ & $234579$ & $\frac{296}{81}$ & $234679$ & $234678$ & $\frac{1141}{180}$\\
$234679$ & $234689$ & $\frac{1681}{180}$ & $234679$ & $235679$ & $\frac{296}{81}$\\
$234689$ & $123468$ & $\frac{1681}{5040}$ & $234689$ & $134689$ & $\frac{839}{630}$\\
$234689$ & $234589$ & $\frac{296}{81}$ & $234689$ & $234679$ & $\frac{781}{180}$\\
$234689$ & $234789$ & $\frac{1141}{180}$ & $234689$ & $235689$ & $\frac{296}{81}$\\
$234789$ & $123478$ & $\frac{1681}{5040}$ & $234789$ & $134789$ & $\frac{839}{630}$\\
$234789$ & $234689$ & $\frac{592}{189}$ & $234789$ & $235789$ & $\frac{296}{81}$\\
$235678$ & $135678$ & $\frac{839}{630}$ & $235678$ & $234678$ & $\frac{781}{189}$\\
$235678$ & $235679$ & $\frac{839}{630}$ & $235678$ & $245678$ & $\frac{592}{189}$\\
$235679$ & $123567$ & $\frac{1681}{5040}$ & $235679$ & $135679$ & $\frac{839}{630}$\\
$235679$ & $234679$ & $\frac{781}{189}$ & $235679$ & $235678$ & $\frac{1141}{180}$\\
$235679$ & $235689$ & $\frac{1681}{180}$ & $235679$ & $245679$ & $\frac{592}{189}$\\
$235689$ & $123568$ & $\frac{1681}{5040}$ & $235689$ & $135689$ & $\frac{839}{630}$\\
$235689$ & $234689$ & $\frac{781}{189}$ & $235689$ & $235679$ & $\frac{781}{180}$\\
$235689$ & $235789$ & $\frac{1141}{180}$ & $235689$ & $245689$ & $\frac{592}{189}$\\
$235789$ & $123578$ & $\frac{1681}{5040}$ & $235789$ & $135789$ & $\frac{839}{630}$\\
$235789$ & $234789$ & $\frac{781}{189}$ & $235789$ & $235689$ & $\frac{592}{189}$\\
$235789$ & $236789$ & $\frac{781}{189}$ & $235789$ & $245789$ & $\frac{592}{189}$\\
$236789$ & $123678$ & $\frac{1681}{5040}$ & $236789$ & $136789$ & $\frac{839}{630}$\\
$236789$ & $235789$ & $\frac{296}{81}$ & $236789$ & $246789$ & $\frac{592}{189}$\\
$245678$ & $145678$ & $\frac{839}{630}$ & $245678$ & $235678$ & $\frac{1141}{180}$\\
$245678$ & $245679$ & $\frac{839}{630}$ & $245678$ & $345678$ & $\frac{781}{180}$\\
$245679$ & $124567$ & $\frac{1681}{5040}$ & $245679$ & $145679$ & $\frac{839}{630}$\\
$245679$ & $235679$ & $\frac{1141}{180}$ & $245679$ & $245678$ & $\frac{1141}{180}$\\
$245679$ & $245689$ & $\frac{1681}{180}$ & $245679$ & $345679$ & $\frac{781}{180}$\\
$245689$ & $124568$ & $\frac{1681}{5040}$ & $245689$ & $145689$ & $\frac{839}{630}$\\
$245689$ & $235689$ & $\frac{1141}{180}$ & $245689$ & $245679$ & $\frac{781}{180}$\\
$245689$ & $245789$ & $\frac{1141}{180}$ & $245689$ & $345689$ & $\frac{781}{180}$\\
$245789$ & $124578$ & $\frac{1681}{5040}$ & $245789$ & $145789$ & $\frac{839}{630}$\\
$245789$ & $235789$ & $\frac{1141}{180}$ & $245789$ & $245689$ & $\frac{592}{189}$\\
$245789$ & $246789$ & $\frac{781}{189}$ & $245789$ & $345789$ & $\frac{781}{180}$\\
$246789$ & $124678$ & $\frac{1681}{5040}$ & $246789$ & $146789$ & $\frac{839}{630}$\\
$246789$ & $236789$ & $\frac{1141}{180}$ & $246789$ & $245789$ & $\frac{296}{81}$\\
$246789$ & $256789$ & $\frac{296}{81}$ & $246789$ & $346789$ & $\frac{781}{180}$\\
$256789$ & $125678$ & $\frac{1681}{5040}$ & $256789$ & $156789$ & $\frac{839}{630}$\\
$256789$ & $246789$ & $\frac{781}{189}$ & $256789$ & $356789$ & $\frac{781}{180}$\\
$345678$ & $245678$ & $\frac{1681}{180}$ & $345678$ & $345679$ & $\frac{839}{630}$\\
$345679$ & $134567$ & $\frac{1681}{5040}$ & $345679$ & $245679$ & $\frac{1681}{180}$\\
$345679$ & $345678$ & $\frac{1141}{180}$ & $345679$ & $345689$ & $\frac{1681}{180}$\\
$345689$ & $134568$ & $\frac{1681}{5040}$ & $345689$ & $245689$ & $\frac{1681}{180}$\\
$345689$ & $345679$ & $\frac{781}{180}$ & $345689$ & $345789$ & $\frac{1141}{180}$\\
$345789$ & $134578$ & $\frac{1681}{5040}$ & $345789$ & $245789$ & $\frac{1681}{180}$\\
$345789$ & $345689$ & $\frac{592}{189}$ & $345789$ & $346789$ & $\frac{781}{189}$\\
$346789$ & $134678$ & $\frac{1681}{5040}$ & $346789$ & $246789$ & $\frac{1681}{180}$\\
$346789$ & $345789$ & $\frac{296}{81}$ & $346789$ & $356789$ & $\frac{296}{81}$\\
$356789$ & $135678$ & $\frac{1681}{5040}$ & $356789$ & $256789$ & $\frac{1681}{180}$\\
$356789$ & $346789$ & $\frac{781}{189}$ & $356789$ & $456789$ & $\frac{592}{189}$\\
$456789$ & $145678$ & $\frac{1681}{5040}$ & $456789$ & $356789$ & $\frac{1141}{180}$\\
\end{longtable}
\endgroup

For $r=2$ the dimension is $36$, and for $r=6$ it is $84$.
Every subset can be moved to $\{1,\ldots,r\}$ by the following
explicit path in the positive support: if it is not already this
subset, choose the least occupied index $j>1$ whose predecessor
$j-1$ is unoccupied, and replace $j$ by $j-1$. The sum of the
occupied indices decreases at each step, so the process ends.
Every reverse move also has a positive entry. This proves
irreducibility of both compounds and completes the exact
positivity certificate.


\begin{thebibliography}{99}

\bibitem{AT14}
N. Arkani-Hamed and J. Trnka,
\emph{The amplituhedron},
J. High Energy Phys. \textbf{2014} (2014), no.~10, 030.
\href{https://arxiv.org/abs/1312.2007}{arXiv:1312.2007}.

\bibitem{BH19}
H. Bao and X. He,
\emph{The $m=2$ amplituhedron},
preprint (2019).
\href{https://arxiv.org/abs/1909.06015v2}{arXiv:1909.06015v2}.

\bibitem{BenTalTeboulle90}
A. Ben-Tal and M. Teboulle,
\emph{A geometric property of the least squares solution of linear equations},
Linear Algebra Appl. \textbf{139} (1990), 165--170.
\href{https://doi.org/10.1016/0024-3795(90)90395-S}{doi:10.1016/0024-3795(90)90395-S}.

\bibitem{BGPZ19}
P. V. M. Blagojevi\'c, P. Galashin, N. Pali\'c, and G. M. Ziegler,
\emph{Some more amplituhedra are contractible},
Selecta Math. (N.S.) \textbf{25} (2019), Paper No.~8.
\href{https://doi.org/10.1007/s00029-019-0462-2}{doi:10.1007/s00029-019-0462-2}.
Numbered references use
\href{https://arxiv.org/abs/1806.00827v2}{arXiv:1806.00827v2}.

\bibitem{BK23}
A. M. Bloch and S. N. Karp,
\emph{Gradient flows, adjoint orbits, and the topology of totally
nonnegative flag varieties},
Comm. Math. Phys. \textbf{398} (2023), no.~3, 1213--1289.
\href{https://arxiv.org/abs/2109.04558}{arXiv:2109.04558}.

\bibitem{BKFlag23}
A. M. Bloch and S. N. Karp,
\emph{On two notions of total positivity for partial flag varieties},
Adv. Math. \textbf{414} (2023), 108855.
\href{https://arxiv.org/abs/2206.05806}{arXiv:2206.05806}.

\bibitem{Bonin24}
J. E. Bonin,
\emph{A characterization of positroids, with applications to amalgams
and excluded minors},
European J. Combin. \textbf{122} (2024), 104040.
\href{https://doi.org/10.1016/j.ejc.2024.104040}{doi:10.1016/j.ejc.2024.104040}.
Numbered references use
\href{https://arxiv.org/abs/2306.06694v4}{arXiv:2306.06694v4}.

\bibitem{DK84}
H. Delfs and M. Knebusch,
\emph{Separation, retractions and homotopy extension in semialgebraic spaces},
Pacific J. Math. \textbf{114} (1984), no.~1, 47--71.
\href{https://doi.org/10.2140/pjm.1984.114.47}{doi:10.2140/pjm.1984.114.47}.

\bibitem{ELT25}
C. Even-Zohar, T. Lakrec, and R. J. Tessler,
\emph{The amplituhedron BCFW triangulation},
Invent. Math. \textbf{239} (2025), 1009--1138.
\href{https://doi.org/10.1007/s00222-025-01316-1}{doi:10.1007/s00222-025-01316-1}.

\bibitem{GKL22}
P. Galashin, S. N. Karp, and T. Lam,
\emph{The totally nonnegative Grassmannian is a ball},
Adv. Math. \textbf{397} (2022), 108123.
\href{https://arxiv.org/abs/1707.02010}{arXiv:1707.02010}.

\bibitem{GKLReg22}
P. Galashin, S. N. Karp, and T. Lam,
\emph{Regularity theorem for totally nonnegative flag varieties},
J. Amer. Math. Soc. \textbf{35} (2022), no.~2, 513--579.
\href{https://doi.org/10.1090/jams/983}{doi:10.1090/jams/983}.
\href{https://arxiv.org/abs/1904.00527}{arXiv:1904.00527}.

\bibitem{Hoffman52}
A. J. Hoffman,
\emph{On approximate solutions of systems of linear inequalities},
J. Res. Nat. Bur. Standards \textbf{49} (1952), no.~4, 263--265.
\href{https://doi.org/10.6028/jres.049.027}{doi:10.6028/jres.049.027}.

\bibitem{KW19}
S. N. Karp and L. K. Williams,
\emph{The $m=1$ amplituhedron and cyclic hyperplane arrangements},
Int. Math. Res. Not. IMRN \textbf{2019} (2019), no.~5, 1401--1462.
\href{https://doi.org/10.1093/imrn/rnx140}{doi:10.1093/imrn/rnx140}.
\href{https://arxiv.org/abs/1608.08288v2}{arXiv:1608.08288v2}.

\bibitem{Karpman14}
R. Karpman,
\emph{Bridge graphs and Deodhar parametrizations for positroid varieties},
J. Combin. Theory Ser. A \textbf{142} (2016), 113--146.
\href{https://doi.org/10.1016/j.jcta.2016.03.005}{doi:10.1016/j.jcta.2016.03.005}.
Numbered references use
\href{https://arxiv.org/abs/1411.2997v1}{arXiv:1411.2997v1}.

\bibitem{KPS26}
J. Koefler, D. Pavlov, and R. Sinn,
\emph{The $m=2$ amplituhedron is a positive geometry},
preprint (2026).
\href{https://arxiv.org/abs/2610.27903v2}{arXiv:2610.27903v2}.

\bibitem{Lacher68}
R. C. Lacher,
\emph{Cell-like mappings of ANR's},
Bull. Amer. Math. Soc. \textbf{74} (1968), 933--935.

\bibitem{Lam16}
T. Lam,
\emph{Totally nonnegative Grassmannian and Grassmann polytopes},
in \emph{Current Developments in Mathematics 2014},
International Press, Somerville, MA, 2016, pp.~51--152.
Numbered references use
\href{https://arxiv.org/abs/1506.00603v1}{arXiv:1506.00603v1}.

\bibitem{Lam24}
T. Lam,
\emph{On the face stratification of the $m=2$ amplituhedron},
Combin. Theory \textbf{5} (2025), no.~4, Paper No.~3, 17 pp.
\href{https://doi.org/10.5070/C65465669}{doi:10.5070/C65465669}.
Numbered references use
\href{https://arxiv.org/abs/2403.06948v3}{arXiv:2403.06948v3},
unless the published numbering is specified.

\bibitem{Luk22}
T. \L{}ukowski,
\emph{On the boundaries of the $m=2$ amplituhedron},
Ann. Inst. Henri Poincar\'e D \textbf{9} (2022), no.~3, 525--541.
\href{https://doi.org/10.4171/AIHPD/124}{doi:10.4171/AIHPD/124}.

\bibitem{Mather}
J. Mather,
\emph{Notes on topological stability},
Harvard University lecture notes (1970);
published in Bull. Amer. Math. Soc. (N.S.) \textbf{49} (2012), no.~4,
475--506. Numbered references use the
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/matherj.pdf}{1970 notes}.
\href{https://doi.org/10.1090/S0273-0979-2012-01383-6}{doi:10.1090/S0273-0979-2012-01383-6}.

\bibitem{MP25}
E. Mazzucchelli and E. Pratt,
\emph{Exterior cyclic polytopes and convexity of amplituhedra},
preprint (2025).
\href{https://arxiv.org/abs/2507.17620}{arXiv:2507.17620}.

\bibitem{PSBW23}
M. Parisi, M. Sherman-Bennett, and L. K. Williams,
\emph{The $m=2$ amplituhedron and the hypersimplex: signs, clusters,
tilings, Eulerian numbers},
Comm. Amer. Math. Soc. \textbf{3} (2023), 329--399.
\href{https://doi.org/10.1090/cams/23}{doi:10.1090/cams/23}.
\href{https://arxiv.org/abs/2104.08254v6}{arXiv:2104.08254v6}.

\bibitem{Post06}
A. Postnikov,
\emph{Total positivity, Grassmannians, and networks},
preprint (2006).
\href{https://arxiv.org/abs/math/0609764}{arXiv:math/0609764}.

\bibitem{PSW09}
A. Postnikov, D. Speyer, and L. Williams,
\emph{Matching polytopes, toric geometry, and the totally non-negative
Grassmannian},
J. Algebraic Combin. \textbf{30} (2009), no.~2, 173--191.
\href{https://doi.org/10.1007/s10801-008-0160-1}{doi:10.1007/s10801-008-0160-1}.

\bibitem{RW10}
K. Rietsch and L. Williams,
\emph{Discrete Morse theory for totally non-negative flag varieties},
Adv. Math. \textbf{223} (2010), no.~6, 1855--1884.
\href{https://arxiv.org/abs/0810.4314}{arXiv:0810.4314}.

\end{thebibliography}
\end{document}